\documentclass[11pt]{amsart}

\usepackage[margin=2.5cm]{geometry}
\usepackage[english]{babel}

\usepackage{amsmath}
\usepackage{mathtools}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage[all,cmtip]{xy}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}

\makeatletter
\def\subsection{\@startsection{subsection}{2}%
  \z@{.5\linespacing\@plus.7\linespacing}{.5\linespacing}%
  {\normalfont\bfseries}}
\makeatother

\definecolor{primary}{RGB}{20, 50, 100}
\definecolor{secondary}{RGB}{0, 100, 120}

\hypersetup{
    colorlinks=true,
    linkcolor=primary,
    citecolor=secondary,
    urlcolor=secondary,
    pdftitle={Arity-Four Leibniz Monoidal Categories: Models, Coherence, and Degree-Three Quotient Computations},
    pdfauthor={Yuri Ximenes Lecca and Willian Goulart Gomes Velasco}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Obs}{\mathrm{Obs}}

\begin{document}

\title[Arity-four Leibniz monoidal categories]{Arity-Four Leibniz Monoidal Categories: Models, Coherence, and Degree-Three Quotient Computations}

\author{Yuri Ximenes Lecca}
\thanks{Formerly publishing as Yuri Ximenes Martins.}
\address{Lemma Group, Brazil}
\email{ximenesyuri@gmx.ie}

\author{Willian Goulart Gomes Velasco}
\address{UTFPR, Curitiba, Brazil}
\email{willianvelasco@utfpr.edu.br}


\begin{abstract}
We study arity-four Jacobiator-truncated Leibniz monoidal categories, a subtraction-free vertical categorification of Leibniz monoids. It occurs in three types, Type I, Type II, and Type III, corresponding respectively to the three equivalent formulations: the positive Loday--Leibniz identity, the adjoint commutator identity, and the factorization of the adjoint map through derivations. They impose progressively stronger arity-four coherence on the Jacobiator.
We make four contributions. First, a strict Type I counterexample shows that arity-four Jacobiator coherence does not imply all-arity coherence; the obstruction already appears between arities four and five. Second, applying the standard 2-term Leibniz L-infinity coherence theorem, we prove that a skeletal linear Type III model with normalized k-multilinear 3-cochain omega satisfying $d^3$ omega $=0$ is fully coherent in every arity: it is a 2-term Leibniz L-infinity algebra with only $l_3$ as higher operation, and $d^3$ omega $=0$ as the only higher coherence condition. Third, strictification to a semistrict model with identity symmetry is impossible in general; the underlying symmetric monoidal category strictifies to a permutative category with possibly nontrivial symmetry, while strictification of the bracket distributors and Jacobiator remains open. Fourth, for fixed skeletal data $(M,A,r,l)$ we compute the positive quotient $Q^3_{pos}=Z^3_{pos}/B^3_{pos}$, identify $P$ with the Loday--Pirashvili differential $d^3$ as a formula, and compare its tri-additive subquotient with $HL^3$. Explicit nonzero-bracket and mixed bracket--operator computations give dim $Q^3_{pos}=240$ and 85, against dim $H^3_{add}=1$. The general nonlinear Type III case, the non-normalized groupoid, and the non-skeletal case remain open.
\end{abstract}

\maketitle

\section{Introduction}

Categorification is the process of replacing set-theoretic concepts with category-theoretic analogues: sets are replaced by categories, functions by functors, and equations between functions by natural isomorphisms satisfying higher coherence conditions \cite{BaezDolan1998, CraneFrenkel1994}. Here we use \emph{vertical categorification}: the algebraic structure is first formulated diagrammatically in $\mathbf{Set}$ and then internalized in the \(2\)-category $\mathbf{Cat}$, with equations replaced by coherent natural isomorphisms. A monoid becomes a monoidal category, and a commutative monoid becomes a braided or symmetric monoidal category \cite{JoyalStreet1993}.

The standard vertical categorification of a Lie algebra is a Lie \(2\)-algebra in the sense of Baez and Crans \cite{BaezCrans2004} (see also \cite{Roytenberg2007, ShengLiu2013}), which lives in a \(2\)-vector space and therefore requires weak additive inverses on objects; equivalently, the underlying category is a categorical \(2\)-group (or Picard groupoid) \cite{BaezLauda2004, KapranovVoevodsky1994}. In many natural symmetric monoidal categories, however, objects have no additive inverses: categories of modules under direct sum, positive cones of Grothendieck rigs, and categories of internal crossed modules over commutative monoids are conical. To categorify Lie-type brackets in such categories, one replaces Lie rings by their subtraction-free shadow: \emph{Leibniz monoids}. A Leibniz monoid is a commutative monoid $(M,+,0)$ with a bi-additive bracket satisfying the positive left Loday--Leibniz identity (also called the left Leibniz identity) \cite{Loday1993}
\begin{equation}\label{eq:positive-jacobi}
[x,[y,z]] = [[x,y],z] + [y,[x,z]].
\end{equation}
In $\mathbf{CMon}$, the identity~\eqref{eq:positive-jacobi} is equivalent to the positive commutator relation
\[
\mathrm{ad}_x\circ \mathrm{ad}_y=\mathrm{ad}_{[x,y]}+\mathrm{ad}_y\circ \mathrm{ad}_x
\]
in $\mathbf{End}_+(M)$, and to the factorization of $\mathrm{ad}\colon M\to\mathbf{End}_+(M)$ through the additive submonoid of derivations $\mathbf{Der}(M)$ (Proposition~\ref{prop:three-jacobi}). Once internalized in $\mathbf{Cat}$, these three formulations yield, respectively, the Type I, Type II, and Type III conditions, which impose progressively stronger coherence conditions on the Jacobiator
\[
\mathcal{J}_{X,Y,Z}\colon [X,[Y,Z]]\xrightarrow{\sim}[[X,Y],Z]\oplus[Y,[X,Z]]
\]
with respect to the additivity distributors $\delta^L,\delta^R$ in the three variables $Z,Y,X$. This bifurcation is the subject of the present paper.

\subsection{Summary of main results}
\begin{enumerate}[label=(\arabic*)]
    \item \textbf{Failure of Type I all-arity coherence.} We construct a strict Type I skeletal model over the two-element join-semilattice with automorphism group \(\mathbb F_2\) whose arity-four Jacobiator coherence holds but whose arity-five reduction diagrams have unequal composites. Thus the original arity-four Type I axiom is not sufficient for full coherence. The construction is in Subsection~\ref{subsec:type-I-counterexample}.

    \item \textbf{Linear Type III coherence (standard \(L_\infty\) input).} For \(k\)-vector spaces \(M,A\), a Leibniz algebra \(M\), a Leibniz \(M\)-module \(A\), and a normalized \(k\)-multilinear \(3\)-cocycle \(\omega\in C^3_{\mathrm{lin}}(M,A)\) with \(d^3\omega=0\), the skeletal Type III model \(\mathcal C_{(M,A,\omega)}\) is fully coherent in every arity. The proof uses the standard equivalence between skeletal Leibniz \(2\)-algebras and \(2\)-term \(L_\infty\)-algebras: there are only \(l_2\) and \(l_3\), and \(d^3\omega=0\) is the only coherence condition. The finite Type III examples over \(\mathbb F_p\) are covered.

    \item \textbf{Strictification obstruction and corrected strictification.} We show that a weak Leibniz monoidal category need not be strongly symmetric monoidally equivalent to one whose symmetry is the identity; the groupoid of finite sets and bijections with zero bracket gives a counterexample. The valid general result is Mac Lane strictification of the underlying symmetric monoidal category to a permutative category, retaining a possibly nontrivial symmetry. Strictification of the bracket distributors and Jacobiator is not claimed.

    \item \textbf{Degree-three quotient for skeletal models.} For fixed \((M,A,r,\ell)\) we define the positive quotient \(Q^3_{\mathrm{pos}}=Z^3_{\mathrm{pos}}/B^3_{\mathrm{pos}}\), identify \(P\) with \(d^3\) as a formula, and describe the tri-additive subquotient via \(HL^3\). We prove that \(P=d^3\) on all normalized cochains and that the tri-additive subquotient is the usual additive Loday--Pirashvili group, while the full nonlinear quotient can be strictly larger. Finite computations give \(\dim Q^3_{\mathrm{pos}}=240\) and \(85\) against \(\dim H^3_{\mathrm{add}}=1\). These results are a computation for a fixed subgroupoid, not a classification of all models.
\end{enumerate}
\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Status \\
\midrule
Type I all-arity coherence & false in general (Subsection~\ref{subsec:type-I-counterexample}) \\
Type II arity-five coherence & proved for Type II objects in the strict convention (Subsection~\ref{subsec:type-II-arity-five}) \\
Full pure Type II coherence & open; unrestricted all-model version false (Example~\ref{ex:type-II-x-additivity}) \\
Linear Type III all-arity coherence & proved via standard \(L_\infty\) input (Subsection~\ref{subsec:type-III-coherence}) \\
Nonlinear Type III coherence & open \\
Identity-symmetry strictification & false in general (Section~\ref{sec:strictification}) \\
Underlying permutative strictification & proved (Section~\ref{sec:strictification}) \\
Strictification of bracket data & open \\
Degree-three quotient \(Q^3_{\mathrm{pos}}\) & computed for fixed data/subgroupoid \\
\bottomrule
\end{tabular}
\caption{Scope of the main claims.}
\label{tab:scope-main}
\end{table}

\subsection{Why nonlinear cochains?}

In a vertical categorification internal to \(\mathbf{Cat}\), the components of a natural transformation need not be additive in the object variables. A skeletal Jacobiator is therefore an arbitrary normalized function \(\omega\colon M^3\to A\), not necessarily a linear cochain. The tri-additive locus is the part seen by the Loday--Pirashvili complex; the positive quotient retains the remaining nonlinear information.

\subsection{Scope}

The paper is deliberately restricted to arity-four Jacobiator-truncated objects and to the normalized skeletal groupoid. The Type I arity-four condition does not imply all-arity coherence, as the counterexample in Subsection~\ref{subsec:type-I-counterexample} shows. Type II removes the first arity-five obstruction but does not imply full all-arity coherence; the unrestricted all-model formulation fails (Example~\ref{ex:type-II-x-additivity}). Full coherence holds for skeletal linear Type III models by the standard 2-term \(L_\infty\) theorem; Type I fails in general, and transfer to nonlinear Type III models remains open. General strictification to identity symmetry is impossible. The weak hierarchy, a description of non-normalized morphisms, and a general non-skeletal theory are not claimed. The Lie-monoid refinement, with its symmetry involution, is left for future work. The word ``positive'' refers to the subtraction-free origin of the arity-four condition, not to positivity in the coefficient group \(A\).

\subsection{Comparison with existing work}

On the tri-additive locus the positive operator is the standard Loday--Pirashvili differential in the left Leibniz convention. The classification of tri-additive skeletal Type I structures recovers the standard classification of skeletal zero-differential Leibniz \(2\)-algebras of Sheng--Liu \cite{ShengLiu2013} in the additive case, for fixed underlying data; it is not a classification of general \(2\)-term sh (strongly homotopy) Leibniz algebras. The skeletal linear Type III coherence theorem is an application of the standard equivalence between skeletal Leibniz \(2\)-algebras and \(2\)-term \(L_\infty\)-algebras; the new content is its explicit identification with the present skeletal models and the finite examples. The main new contributions are the Type I arity-four counterexample, the strictification obstruction, the nonlinear positive quotient and its comparison with \(HL^3\), and the strictification criterion, a formal corollary of the quotient computation.

\subsection{Truncated versus linear cohomology}

The quotient \(Q^3_{\mathrm{pos}}\) is the degree-three group of the truncated complex \(C^2_{\mathrm{bil}}\xrightarrow{d_+}C^3_{\mathrm{norm}}\xrightarrow{P}C^4_{\mathrm{norm}}\). It is not a functorial cohomology theory on the full normalized groupoid: \(P\) is not a differential on all normalized cochains, and \(d_+\) is restricted to bi-additive \(2\)-cochains. Its tri-additive subquotient is the usual normalized Loday--Pirashvili group \(HL^3\), as made precise in Theorem~\ref{thm:loday-comparison}.

\subsection{Roadmap}

Section~\ref{sec:leibniz-monoids} develops the set-theoretic base of Leibniz monoids. Section~\ref{sec:vertical-cat} introduces arity-four Leibniz monoidal categories, the Type I--III hierarchy, and its strict \(2\)-categorical structure. Section~\ref{sec:coherence} proves the Type I counterexample, establishes the Type II arity-five comparison in the strict convention and its limits, and proves the linear Type III coherence theorem. Section~\ref{sec:strictification} establishes the obstruction to identity-symmetry strictification and the corrected strictification of the underlying symmetric monoidal category. Section~\ref{sec:positive-cohomology} develops strict invariance and the positive degree-three quotient, while Section~\ref{sec:skeletal-consequences} describes the groupoid of skeletal models and its consequences. The non-skeletal case is left for future work. Section~\ref{sec:conclusion} lists open problems.

\subsection{Notation}

Throughout, \(M\) is a Leibniz monoid, \(A\) an abelian group, and \(r,\ell\colon M\to\mathrm{End}_{\mathbf{Ab}}(A)\) are the operator maps of the skeletal model. We denote by \(\mathcal C_{(M,A,\omega)}\) the skeletal category of Definition~\ref{def:skeletal-model}. The symbols \(\oplus,\mathbf 0,\alpha^\oplus,\delta^L,\delta^R,\nu^L,\nu^R,\mathcal J\) denote the monoidal, additivity-distributor, annihilator, and Jacobiator data of Section~\ref{sec:vertical-cat}. To avoid ambiguity between the three units, we write \(0_M\) for the monoid unit in \(M\), \(0_A\) for the identity automorphism in \(A\), and \(\mathbf 0\) for the monoidal unit object; when no confusion can arise, the subscripts are suppressed. Thus expressions such as \(\phi^\oplus=0_A\), \(\delta^L=0_A\), or \(\psi=0_A\) mean that the corresponding comparison cell is the identity element of \(A\). For \(f_0\in\mathrm{Aut}(M)\) and a cochain \(\omega\colon M^3\to A\), we write \((f_0^*\omega)(x,y,z):=\omega(f_0x,f_0y,f_0z)\); the inverse pullback \((f_0^{-1})^*\) is defined analogously. For a group action we write \(X/G\) for the orbit set, not for a group quotient. We write \(HL^3\) for the normalized additive Loday--Pirashvili group; the normalization convention is stated precisely in Section~\ref{sec:positive-cohomology}.

\subsection{Convention on \(r\) and \(\ell\)}

We write \(r\) for the right action and \(\ell\) for the left action, so that
\[
r_y(a)=[a,y]\quad(a\in A,\ y\in M),
\qquad
\ell_x(a)=[x,a]\quad(x\in M,\ a\in A).
\]
This convention is used throughout; it removes the usual left/right ambiguity for Leibniz bimodules.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}p{4.4cm}p{8.6cm}@{}}
\toprule
Symbol & Meaning \\
\midrule
\(M,A\) & Leibniz monoid and abelian group of automorphisms \\
\(r,\ell\) & right and left operator maps \(M\to\mathrm{End}_{\mathbf{Ab}}(A)\) \\
\(\mathcal C_{(M,A,\omega)}\) & skeletal pre-Leibniz monoidal category \\
\(\alpha^\oplus,\delta^L,\delta^R\) & associator and additivity distributors \\
\(\nu^L,\nu^R,\mathcal J\) & annihilators and Jacobiator \\
\(C^2_{\mathrm{bil}},Z^3_{\mathrm{pos}}\) & bi-additive \(2\)-cochains and positive \(3\)-cochains \\
\(B^3_{\mathrm{pos}},Q^3_{\mathrm{pos}}\) & positive coboundaries and monoidally strict quotient \\
\(\mathbf{Leib}_{\mathrm K}\) & strict 2-category of arity-four Jacobiator-truncated Leibniz monoidal categories of Type \(\mathrm{K}\) \\
\(\mathrm{Aut}_{r,\ell}(M,A)\) & operator stabilizer of the skeletal model \\
\(f\star\omega\) & operator-stabilizer action \(f_1\circ(f_0^{-1})^*\omega\) \\
\(HL^3\) & normalized Loday--Pirashvili cohomology (comparison only) \\
\(d^2,d^3\) & Loday--Pirashvili differentials (comparison only) \\
\bottomrule
\end{tabular}
\caption{Recurrent notation.}
\label{tab:notation}
\end{table}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Cell & Source & Target \\
\midrule
\(\alpha^\oplus_{X,Y,Z}\) & \((X\oplus Y)\oplus Z\) & \(X\oplus(Y\oplus Z)\) \\
\(\delta^L_{X,Y,Z}\) & \([X\oplus Y,Z]\) & \([X,Z]\oplus[Y,Z]\) \\
\(\delta^R_{X,Y,Z}\) & \([X,Y\oplus Z]\) & \([X,Y]\oplus[X,Z]\) \\
\(\nu^L_Z,\nu^R_X\) & \([\mathbf 0,Z],\,[X,\mathbf 0]\) & \(\mathbf 0\) \\
\(\mathcal J_{X,Y,Z}\) & \([X,[Y,Z]]\) & \([[X,Y],Z]\oplus[Y,[X,Z]]\) \\
\bottomrule
\end{tabular}
\caption{Coherence cells of a Leibniz monoidal category.}
\label{tab:coherence}
\end{table}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Term & Meaning in this paper \\
\midrule
arity-four Jacobiator-truncated & associator, unitors, symmetry, distributors, annihilators are identities; \\
 & the Jacobiator may be nontrivial and satisfies the arity-four coherence \\
strict \(1\)-morphism & a \(1\)-morphism with \(\phi^\oplus=\mathrm{id}\), \(\phi^0=\mathrm{id}\), and \(\psi=\mathrm{id}\) \\
strict object & an object with \(\mathcal J=\mathrm{id}\) \\
\bottomrule
\end{tabular}
\caption{Terminology for strictness.}
\label{tab:strictness}
\end{table}

\subsection{Two uses of ``positive''}

The word \emph{positive} is used in two related but distinct senses. The \emph{positive Loday--Leibniz identity} is the subtraction-free form \eqref{eq:positive-jacobi} of the Leibniz identity. The \emph{positive cochain data} are the normalized cochains and the operator \(P\) defined by the arity-four coherence in the skeletal model, whose degree-three quotient is denoted \(Q^3_{\mathrm{pos}}\). The two uses are related by the derivation of the cocycle condition, but they are not synonymous. To minimize confusion, ``positive quotient'' is used only as the name of \(Q^3_{\mathrm{pos}}\); it expresses no positivity or order condition, and the quotient is an ordinary abelian group. The classical additive object is always called the Loday--Pirashvili group \(HL^3\), never the positive quotient.

\section{The Set-Theoretic Base: Leibniz Monoids}\label{sec:leibniz-monoids}

We recall the basic definitions and the three equivalent formulations that are categorified below.

Let $(\mathbf{CMon}, \otimes_{\mathbb{N}}, \mathbb{N})$ denote the symmetric monoidal category of commutative monoids. Given commutative monoids $M_1, M_2, N$, a map $\phi \colon M_1 \times M_2 \to N$ is \emph{bi-additive} (a bi-homomorphism of commutative monoids) if for all $x, x' \in M_1$ and $y, y' \in M_2$:
\begin{align}
\phi(x + x', y) &= \phi(x, y) + \phi(x', y), & \phi(0, y) &= 0, \label{eq:biadd-1}\\
\phi(x, y + y') &= \phi(x, y) + \phi(x, y'), & \phi(x, 0) &= 0. \label{eq:biadd-2}
\end{align}
By the universal property of the tensor product in $\mathbf{CMon}$, bi-additive maps $M_1 \times M_2 \to N$ correspond bijectively to monoid homomorphisms $M_1 \otimes_{\mathbb{N}} M_2 \to N$.

\begin{definition}[Pre-Leibniz Monoids]\label{def:pre-lie-monoid}
A \emph{pre-Leibniz monoid} (or \emph{pre-Loday monoid}) is a triple $(M, +, 0, [\cdot,\cdot])$ consisting of:
\begin{enumerate}[label=(\arabic*)]
    \item A commutative monoid $(M, +, 0)$;
    \item A bi-additive binary operation $[\cdot,\cdot] \colon M \times M \to M$, called the \emph{bracket}.
\end{enumerate}
\end{definition}

\begin{definition}[Leibniz Monoid]\label{def:leibniz-monoid}
A \emph{Leibniz monoid} is a pre-Leibniz monoid $(M, +, 0, [\cdot,\cdot])$ satisfying the \emph{positive Jacobi identity} (left Loday--Leibniz equation):
\begin{equation}\label{eq:leibniz-monoid-jacobi}
[x, [y, z]] = [[x, y], z] + [y, [x, z]], \quad \forall x, y, z \in M.
\end{equation}
A \emph{morphism of Leibniz monoids} $f \colon M \to M'$ is a monoid homomorphism $f \colon (M, +, 0) \to (M', +', 0')$ such that $f([x,y]) = [f(x), f(y)]'$ for all $x,y \in M$. We denote by $\mathbf{LeibMon}$ the category of Leibniz monoids.
\end{definition}

To prepare for vertical categorification, we reformulate Equation~\eqref{eq:leibniz-monoid-jacobi} in terms of endomorphism monoids internal to $\mathbf{CMon}$. Given a commutative monoid $(M, +, 0)$, let $\mathbf{End}_+(M) = \mathrm{Hom}_{\mathbf{CMon}}(M, M)$ be the set of monoid endomorphisms of $M$. Under pointwise addition $(f + g)(x) := f(x) + g(x)$ and the zero map $0(x) := 0$, $(\mathbf{End}_+(M), +, 0, \circ, \mathrm{id}_M)$ is a \emph{semiring} (an $\mathbb{N}$-algebra).

\begin{definition}[Monoid Derivations]\label{def:monoid-derivations}
Let $(M, +, 0, [\cdot,\cdot])$ be a pre-Leibniz monoid. An additive endomorphism $D \in \mathbf{End}_+(M)$ is called a \emph{derivation} of $M$ if for all $y, z \in M$:
\begin{equation}\label{eq:monoid-derivation}
D([y, z]) = [D(y), z] + [y, D(z)].
\end{equation}
We denote by $\mathbf{Der}(M) \subseteq \mathbf{End}_+(M)$ the subset of derivations of $M$.
\end{definition}

\begin{lemma}[Positive Commutators of Derivations]\label{lem:der-submonoid}
For any pre-Leibniz monoid $M$, $\mathbf{Der}(M)$ is a commutative additive submonoid of $(\mathbf{End}_+(M), +, 0)$. Furthermore, while the composition $D_1 \circ D_2 \in \mathbf{End}_+(M)$ of two derivations $D_1, D_2 \in \mathbf{Der}(M)$ is not necessarily itself a derivation, it satisfies the 4-term second-order Leibniz expansion:
\begin{equation}\label{eq:d1d2-expand}
(D_1 \circ D_2)([y,z]) = [(D_1 \circ D_2)(y), z] + [D_2(y), D_1(z)] + [D_1(y), D_2(z)] + [y, (D_1 \circ D_2)(z)].
\end{equation}
Consequently, if $D_1, D_2 \in \mathbf{Der}(M)$ and $D \in \mathbf{End}_+(M)$ satisfies the positive commutator relation $D_1 \circ D_2 = D + D_2 \circ D_1$ in $\mathbf{End}_+(M)$, then expanding $(D_1 \circ D_2)([y,z])$ in two ways yields
\begin{equation}\label{eq:der-commutator-balance}
D([y,z]) + \mathcal{R}_{D_2, D_1}(y, z) = \big([D(y), z] + [y, D(z)]\big) + \mathcal{R}_{D_2, D_1}(y, z),
\end{equation}
where $\mathcal{R}_{D_2, D_1}(y, z) := [(D_2 \circ D_1)(y), z] + [D_1(y), D_2(z)] + [D_2(y), D_1(z)] + [y, (D_2 \circ D_1)(z)]$ is the 4-term second-order Leibniz expansion of $(D_2 \circ D_1)([y,z])$ (with $D_1$ and $D_2$ interchanged relative to~\eqref{eq:d1d2-expand}). In particular, $D \in \mathbf{Der}(M)$ whenever $(M, +, 0)$ is cancellative ($a + c = b + c \implies a = b$).
\end{lemma}
\begin{proof}
Clearly $0([y,z]) = 0 = [0(y),z] + [y,0(z)]$. If $D_1, D_2 \in \mathbf{Der}(M)$, then by bi-additivity of $[\cdot,\cdot]$ and commutativity of $+$:
\begin{align*}
(D_1 + D_2)([y,z]) &= D_1([y,z]) + D_2([y,z]) \\
&= \big([D_1(y), z] + [y, D_1(z)]\big) + \big([D_2(y), z] + [y, D_2(z)]\big) \\
&= \big([D_1(y), z] + [D_2(y), z]\big) + \big([y, D_1(z)] + [y, D_2(z)]\big) \\
&= [(D_1 + D_2)(y), z] + [y, (D_1 + D_2)(z)].
\end{align*}
Thus $\mathbf{Der}(M)$ is closed under $+$ and $0$. Since addition in $\mathbf{End}_+(M)$ is pointwise and commutative, $\mathbf{Der}(M)$ is a commutative additive submonoid.

Next, for $D_1, D_2 \in \mathbf{Der}(M)$, expanding $D_1(D_2([y,z])) = D_1([D_2(y), z] + [y, D_2(z)])$ via the derivation property of $D_1$ immediately gives~\eqref{eq:d1d2-expand} in the exact summand order $([(D_1\circ D_2)(y),z], [D_2(y),D_1(z)], [D_1(y),D_2(z)], [y,(D_1\circ D_2)(z)])$. Swapping the roles of $D_1$ and $D_2$ gives $(D_2 \circ D_1)([y,z]) = \mathcal{R}_{D_2, D_1}(y, z)$. Substituting $D_1 \circ D_2 = D + D_2 \circ D_1$ into the left-hand side of~\eqref{eq:d1d2-expand} gives the left-hand side of~\eqref{eq:der-commutator-balance}, while substituting $(D_1 \circ D_2)(y) = D(y) + (D_2 \circ D_1)(y)$ and $(D_1 \circ D_2)(z) = D(z) + (D_2 \circ D_1)(z)$ into the right-hand side of~\eqref{eq:d1d2-expand} by bi-additivity of $[\cdot,\cdot]$ and commutativity of $+$ gives the right-hand side of~\eqref{eq:der-commutator-balance}. Canceling $\mathcal{R}_{D_2, D_1}(y, z)$ when $M$ is cancellative yields $D \in \mathbf{Der}(M)$.
\end{proof}

Given a pre-Leibniz monoid $M$, the bi-additivity of $[\cdot,\cdot] \colon M \times M \to M$ ensures that the curried \emph{adjoint map}
\begin{equation}\label{eq:adjoint-map}
\mathrm{ad} \colon M \longrightarrow \mathbf{End}_+(M), \quad x \longmapsto \mathrm{ad}_x := [x, -]
\end{equation}
is a well-defined homomorphism of commutative monoids: $\mathrm{ad}_{x+y} = \mathrm{ad}_x + \mathrm{ad}_y$ and $\mathrm{ad}_0 = 0$.

\begin{proposition}[Three Equivalent Formulations of a Leibniz Monoid]\label{prop:three-jacobi}
Let $(M, +, 0, [\cdot,\cdot])$ be a pre-Leibniz monoid. The following three conditions are equivalent:
\begin{enumerate}[label=\textbf{(\Alph*)}, wide, labelindent=0pt]
    \item \textbf{(Diagrammatic / Polynomial Identity):} The morphisms in $\mathbf{CMon}$ given by $L, R_1, R_2 \colon M^{\otimes 3} \to M$, where $L(x \otimes y \otimes z) = [x, [y, z]]$, $R_1(x \otimes y \otimes z) = [[x, y], z]$, and $R_2(x \otimes y \otimes z) = [y, [x, z]]$, satisfy the diagram equality:
    \begin{equation}\label{eq:type-I-set}
    [\cdot, [\cdot, \cdot]] = [[\cdot, \cdot], \cdot] + [\cdot, [\cdot, \cdot]] \circ (\sigma_{12} \otimes \mathrm{id}_M),
    \end{equation}
    where $\sigma_{12}(x \otimes y \otimes z) = y \otimes x \otimes z$ is the symmetric braiding on $M^{\otimes 3}$.
    \item \textbf{(Adjoint Commutator Identity in $\mathbf{End}_+(M)$):} For every pair $x, y \in M$, the endomorphisms $\mathrm{ad}_x, \mathrm{ad}_y \in \mathbf{End}_+(M)$ satisfy the positive commutator relation:
    \begin{equation}\label{eq:type-II-set}
    \mathrm{ad}_x \circ \mathrm{ad}_y = \mathrm{ad}_{[x,y]} + \mathrm{ad}_y \circ \mathrm{ad}_x, \quad \forall x, y \in M.
    \end{equation}
    \item \textbf{(Factorization Through Derivations):} The adjoint monoid homomorphism $\mathrm{ad} \colon M \to \mathbf{End}_+(M)$ factors through the inclusion $\iota \colon \mathbf{Der}(M) \hookrightarrow \mathbf{End}_+(M)$; equivalently, $\mathrm{ad}_x \in \mathbf{Der}(M)$ for every $x \in M$. Diagrammatically,
    \[
    \xymatrix@R=1.8em@C=3em{
    M \ar[rr]^{\mathrm{ad}} \ar[dr]_{\exists\,\widetilde{\mathrm{ad}}} & & \mathbf{End}_+(M) \\
    & \mathbf{Der}(M) \ar[ur]_{\iota} &
    }
    \]
\end{enumerate}
\end{proposition}
\begin{proof}
Evaluating~\eqref{eq:type-I-set} on a generator $x \otimes y \otimes z \in M^{\otimes 3}$ gives $[x, [y, z]] = [[x, y], z] + [y, [x, z]]$. Rewriting this in terms of $\mathrm{ad}_x(w) = [x,w]$ yields
\[
(\mathrm{ad}_x \circ \mathrm{ad}_y)(z) = \mathrm{ad}_{[x,y]}(z) + (\mathrm{ad}_y \circ \mathrm{ad}_x)(z),
\]
which holds for all $z \in M$ if and only if~\eqref{eq:type-II-set} holds in $\mathbf{End}_+(M)$, proving $\text{(A)} \iff \text{(B)}$. On the other hand, holding $x \in M$ fixed and viewing $\mathrm{ad}_x$ as an element of $\mathbf{End}_+(M)$, the equation $[x, [y, z]] = [[x, y], z] + [y, [x, z]]$ is identically $\mathrm{ad}_x([y, z]) = [\mathrm{ad}_x(y), z] + [y, \mathrm{ad}_x(z)]$, which states precisely that $\mathrm{ad}_x \in \mathbf{Der}(M)$ for all $x \in M$. Thus $\text{(A)} \iff \text{(C)}$, and all three conditions are equivalent.
\end{proof}

\section{Arity-Four Leibniz Monoidal Categories}\label{sec:vertical-cat}

We now execute the second step of vertical categorification: internalizing Proposition~\ref{prop:three-jacobi} and Definition~\ref{def:pre-lie-monoid} in the 2-category $\mathbf{Cat}$.
\begin{itemize}
    \item The commutative monoid $(M, +, 0)$ is replaced by a \textbf{symmetric monoidal category} $(\mathcal{C}, \oplus, \mathbf{0}, \alpha^\oplus, \lambda^\oplus, \rho^\oplus, \sigma^\oplus)$, where $\alpha^\oplus_{A,B,C} \colon (A \oplus B) \oplus C \xrightarrow{\sim} A \oplus (B \oplus C)$, $\lambda^\oplus_A \colon \mathbf{0} \oplus A \xrightarrow{\sim} A$, $\rho^\oplus_A \colon A \oplus \mathbf{0} \xrightarrow{\sim} A$, and $\sigma^\oplus_{A,B} \colon A \oplus B \xrightarrow{\sim} B \oplus A$.
    \item The bi-additive bracket $[\cdot,\cdot] \colon M \times M \to M$ is replaced by a \textbf{bi-monoidal (distributive) functor} $[-,-] \colon \mathcal{C} \times \mathcal{C} \to \mathcal{C}$.
    \item The equalities of Proposition~\ref{prop:three-jacobi} are replaced by coherent natural isomorphisms.
\end{itemize}
\subsection{Parenthesization conventions for iterated direct sums}\label{subsec:parenthesization}

Because the bracket $[-,-]$ is non-associative, we cannot suppress the associator $\alpha^\oplus$ casually when multi-summand objects are substituted into iterated brackets; we therefore specify the exact binary tree parenthesizations of multi-summand objects. We use Mac Lane's and Joyal--Street's coherence theorem \cite[Ch.~XI]{MacLane1998,JoyalStreet1993} only for the symmetric monoidal structure $(\mathcal{C}, \oplus, \alpha^\oplus, \sigma^\oplus)$. Throughout this paper, for any $n$-tuple of objects $(A_1, \dots, A_n)$ in $(\mathcal{C}, \oplus, \mathbf{0})$:
\begin{enumerate}[label=(\roman*)]
    \item For 4-summand objects, we adopt the \textbf{balanced binary parenthesization}
    \[
    (A_1 \oplus A_2) \oplus (A_3 \oplus A_4),
    \]
    and denote by $\mu^{(4)}_{A_1,A_2,A_3,A_4} \colon (A_1 \oplus A_2) \oplus (A_3 \oplus A_4) \xrightarrow{\sim} (A_1 \oplus A_3) \oplus (A_2 \oplus A_4)$ the unique canonical middle-four interchange isomorphism in $(\mathcal{C}, \oplus, \alpha^\oplus, \sigma^\oplus)$, given explicitly by:
    \begin{equation}\label{eq:middle-four-explicit}
    \begin{aligned}
    \mu^{(4)}_{A_1,A_2,A_3,A_4} &:= (\alpha^\oplus_{A_1,A_3,A_2 \oplus A_4})^{-1} \circ \Big(\mathrm{id}_{A_1} \oplus \big(\alpha^\oplus_{A_3,A_2,A_4} \circ (\sigma^\oplus_{A_2,A_3} \oplus \mathrm{id}_{A_4}) \\
    &\qquad \circ (\alpha^\oplus_{A_2,A_3,A_4})^{-1}\big)\Big) \circ \alpha^\oplus_{A_1,A_2,A_3 \oplus A_4}.
    \end{aligned}
    \end{equation}
    \item For 6-summand objects arising from multi-step arity-four bracket reductions, each reduction path naturally produces a specific parenthesized binary tree of 6 objects (see~\eqref{eq:tree-inner} and~\eqref{eq:tree-outer} below). Given any two parenthesized binary trees $\mathcal{T}_1(A_{\pi(1)}, \dots, A_{\pi(6)})$ and $\mathcal{T}_2(A_1, \dots, A_6)$ on the same 6 objects up to a permutation $\pi \in S_6$, Mac Lane's and Joyal--Street's coherence theorem for symmetric monoidal categories \cite{JoyalStreet1993} guarantees that there is a \textbf{unique} canonical isomorphism in $(\mathcal{C}, \oplus, \alpha^\oplus, \sigma^\oplus)$ built from $\alpha^\oplus, (\alpha^\oplus)^{-1}$, and $\sigma^\oplus$ implementing the tree re-association and the permutation $\pi$.
\end{enumerate}

\subsection{Pre-Leibniz Monoidal Categories}

\paragraph{Arity-four Jacobiator-truncated convention.}
Throughout, unless explicitly stated otherwise, a \emph{Leibniz monoidal category} means an \emph{arity-four Jacobiator-truncated} one: the associator, unitors, symmetry, additivity distributors, and annihilators are identities, the Jacobiator is a natural isomorphism, and the only imposed Jacobiator coherence is the arity-four identity together with its unit restrictions. Weak Leibniz monoidal categories, with nontrivial associators and distributors, are discussed in Section~\ref{sec:strictification}. The Type I arity-four condition alone does not imply all-arity coherence. The skeletal linear Type III coherence theorem and its scope are discussed in Subsection~\ref{subsec:type-III-coherence}; general identity-symmetry strictification is impossible.

\begin{definition}[Pre-Leibniz Monoidal Category]\label{def:pre-lie-monoidal-cat}
A \emph{pre-Leibniz monoidal category} is a tuple $(\mathcal{C}, \oplus, \mathbf{0}, [-,-], \delta^L, \delta^R, \nu^L, \nu^R)$ consisting of:
\begin{enumerate}[label=(\arabic*)]
    \item A symmetric monoidal category $(\mathcal{C}, \oplus, \mathbf{0}, \alpha^\oplus, \lambda^\oplus, \rho^\oplus, \sigma^\oplus)$;
    \item A functor $[-,-] \colon \mathcal{C} \times \mathcal{C} \to \mathcal{C}$, called the \emph{categorical Leibniz bracket};
    \item Natural isomorphisms (the \emph{left and right additivity distributors} and \emph{annihilators}) for all $X, Y, Z \in \mathrm{Ob}(\mathcal{C})$:
    \begin{align}
    \delta^L_{X,Y,Z} &\colon [X \oplus Y, Z] \xrightarrow{\;\sim\;} [X, Z] \oplus [Y, Z], & \nu^L_Z &\colon [\mathbf{0}, Z] \xrightarrow{\;\sim\;} \mathbf{0}, \label{eq:dist-L}\\
    \delta^R_{X,Y,Z} &\colon [X, Y \oplus Z] \xrightarrow{\;\sim\;} [X, Y] \oplus [X, Z], & \nu^R_X &\colon [X, \mathbf{0}] \xrightarrow{\;\sim\;} \mathbf{0}, \label{eq:dist-R}
    \end{align}
    satisfying the following coherence conditions:
    \begin{enumerate}[label=(\alph*)]
        \item For each fixed object $X \in \mathrm{Ob}(\mathcal{C})$, the pairs $([X, -], \allowbreak \delta^R_{X,-,-}, \allowbreak \nu^R_X)$ and $([-, X], \allowbreak \delta^L_{-,-,X}, \allowbreak \nu^L_X)$ are strong symmetric monoidal endofunctors of $(\mathcal{C}, \oplus, \mathbf{0}, \alpha^\oplus, \lambda^\oplus, \rho^\oplus, \sigma^\oplus)$ (i.e., $\delta^R_{X,-,-}$ and $\delta^L_{-,-,X}$ satisfy the standard monoidal functor hexagon with $\alpha^\oplus$, triangles with $\lambda^\oplus, \rho^\oplus$ and $\nu^R_X, \nu^L_X$, and symmetry square with $\sigma^\oplus$);
        \item Writing $c_{\mathbf{0}} \colon \mathcal{C} \to \mathcal{C}$ for the constant zero endofunctor ($c_{\mathbf{0}}(X) = \mathbf{0}$, $c_{\mathbf{0}}(f) = \mathrm{id}_{\mathbf{0}}$), the natural isomorphisms $\nu^L \colon ([\mathbf{0}, -], \delta^R_{\mathbf{0},-,-}, \nu^R_{\mathbf{0}}) \stackrel{\sim}{\Rightarrow} (c_{\mathbf{0}}, (\lambda^\oplus_{\mathbf{0}})^{-1}, \mathrm{id}_{\mathbf{0}})$ and $\nu^R \colon ([-, \mathbf{0}], \delta^L_{-,-,\mathbf{0}}, \nu^L_{\mathbf{0}}) \stackrel{\sim}{\Rightarrow} (c_{\mathbf{0}}, (\lambda^\oplus_{\mathbf{0}})^{-1}, \mathrm{id}_{\mathbf{0}})$ are monoidal natural transformations, meaning that on $[\mathbf{0}, \mathbf{0}]$ the left and right annihilators coincide ($\nu^L_{\mathbf{0}} = \nu^R_{\mathbf{0}} \colon [\mathbf{0}, \mathbf{0}] \xrightarrow{\sim} \mathbf{0}$) and for all $X, Y \in \mathrm{Ob}(\mathcal{C})$:
        \[
        \xymatrix@R=2.2em@C=2.6em{
        [\mathbf{0},X\oplus Y] \ar[r]^{\delta^R_{\mathbf{0},X,Y}} \ar[d]_{\nu^L_{X\oplus Y}}
        & [\mathbf{0},X]\oplus[\mathbf{0},Y] \ar[d]^{\nu^L_X\oplus\nu^L_Y}\\
        \mathbf{0} & \mathbf{0}\oplus\mathbf{0} \ar[l]_{\lambda^\oplus_{\mathbf{0}}}
        }
        \qquad
        \xymatrix@R=2.2em@C=2.6em{
        [X\oplus Y,\mathbf{0}] \ar[r]^{\delta^L_{X,Y,\mathbf{0}}} \ar[d]_{\nu^R_{X\oplus Y}}
        & [X,\mathbf{0}]\oplus[Y,\mathbf{0}] \ar[d]^{\nu^R_X\oplus\nu^R_Y}\\
        \mathbf{0} & \mathbf{0}\oplus\mathbf{0} \ar[l]_{\lambda^\oplus_{\mathbf{0}}}
        };
        \]
        \item $\delta^L$ and $\delta^R$ commute coherently on $[W \oplus X, Y \oplus Z]$ via the four-term additivity interchange law in $(\mathcal{C}, \oplus, \alpha^\oplus, \sigma^\oplus)$. Writing
        \[
        \mathcal A:=([W,Y]\oplus[X,Y])\oplus([W,Z]\oplus[X,Z]),
        \qquad
        \mathcal B:=([W,Y]\oplus[W,Z])\oplus([X,Y]\oplus[X,Z]),
        \]
        the law is the rectangular diagram
        \begin{equation}\label{eq:laplaza-interchange}
        \xymatrix@R=3em@C=2.6em{
        [W\oplus X,Y\oplus Z] \ar[rr]^{\delta^L_{W,X,Y\oplus Z}} \ar[d]_{\delta^R_{W\oplus X,Y,Z}}
        & & [W,Y\oplus Z]\oplus[X,Y\oplus Z] \ar[d]^{\delta^R_{W,Y,Z}\oplus\delta^R_{X,Y,Z}}\\
        [W\oplus X,Y]\oplus[W\oplus X,Z] \ar[r]_{\delta^L_{W,X,Y}\oplus\delta^L_{W,X,Z}}
        & \mathcal A \ar[r]_{\mu^{(4)}} & \mathcal B
        }
        \end{equation}
    \end{enumerate}
\end{enumerate}
\end{definition}

\subsection{Critical-pair analysis and the arity-four coherence identity}\label{subsec:critical-pairs}

We now categorify the three formulations (A)--(C) from Proposition~\ref{prop:three-jacobi}, formulating the complete symmetric unit coherence axioms with $\nu^L, \nu^R$, explicit parenthesizations for $\alpha^\oplus$, distributor compatibilities, and derivation-commutator balance. We first derive the arity-four Jacobiator coherence identity by critical-pair analysis; this identity then becomes the second clause of Definition~\ref{def:type-I}. The three types are then defined successively in Subsections~\ref{subsec:type-I}, \ref{subsec:type-II}, and~\ref{subsec:type-III}.

Let us trace with complete parenthesization precision the two multi-step reduction paths of a 4-fold right-nested bracket $[W, [X, [Y, Z]]]$ under the directed rewrite rule $R_{A,B,C} \colon [A, [B, C]] \to [[A, B], C] \oplus [B, [A, C]]$ and the distributors $\delta^L, \delta^R$. Define the six irreducible summands:
\begin{equation}\label{eq:6-summand-target}
\begin{aligned}
S_1 &= [[[W,X], Y], Z], & S_2 &= [[X, [W,Y]], Z], & S_3 &= [[X,Y], [W,Z]], \\
S_4 &= [[W,Y], [X,Z]], & S_5 &= [Y, [[W,X], Z]], & S_6 &= [Y, [X, [W,Z]]].
\end{aligned}
\end{equation}
The two reduction paths end at the parenthesized targets
\begin{equation}\label{eq:tree-inner}
\mathcal{M}_{\mathrm{inner}}(W,X,Y,Z) := \big((S_1 \oplus S_2) \oplus S_3\big) \oplus \big(S_4 \oplus (S_5 \oplus S_6)\big),
\end{equation}
\begin{equation}\label{eq:tree-outer}
\mathcal{M}_{\mathrm{outer}}(W,X,Y,Z) := (S_1 \oplus S_5) \oplus \big((S_2 \oplus S_4) \oplus (S_3 \oplus S_6)\big).
\end{equation}
\begin{enumerate}[label=(\arabic*)]
    \item \textbf{The inner-first path \(\mathcal P_{\mathrm{inner}}\)} (reduce \([X,[Y,Z]]\) first):
    \[
    \xymatrix@R=2.8em@C=2em{
    [W,[X,[Y,Z]]] \ar[d]^{\delta^R\circ[\mathrm{id}_W,\mathcal J_{X,Y,Z}]}\\
    [W,[[X,Y],Z]]\oplus[W,[Y,[X,Z]]] \ar[d]^{\mathcal J_{W,[X,Y],Z}\oplus\mathcal J_{W,Y,[X,Z]}}\\
    ([[W,[X,Y]],Z]\oplus S_3)\oplus(S_4\oplus[Y,[W,[X,Z]]]) \ar[d]^{((\delta^L\circ[\mathcal J_{W,X,Y},\mathrm{id}_Z])\oplus\mathrm{id}_{S_3})\oplus\mathrm{id}_{S_4\oplus[Y,[W,[X,Z]]]}}\\
    ((S_1\oplus S_2)\oplus S_3)\oplus(S_4\oplus[Y,[W,[X,Z]]]) \ar[d]^{\mathrm{id}_{((S_1\oplus S_2)\oplus S_3)\oplus S_4}\oplus(\delta^R\circ[\mathrm{id}_Y,\mathcal J_{W,X,Z}])}\\
    \mathcal M_{\mathrm{inner}}(W,X,Y,Z)
    }
    \]
    \item \textbf{The outer-first path \(\mathcal P_{\mathrm{outer}}\)} (reduce \([W,[X,[Y,Z]]]\) first):
    \[
    \xymatrix@R=2.8em@C=2em{
    [W,[X,[Y,Z]]] \ar[d]^{\mathcal J_{W,X,[Y,Z]}}\\
    [[W,X],[Y,Z]]\oplus[X,[W,[Y,Z]]] \ar[d]^{\mathcal J_{[W,X],Y,Z}\oplus(\delta^R\circ[\mathrm{id}_X,\mathcal J_{W,Y,Z}])}\\
    (S_1\oplus S_5)\oplus([X,[[W,Y],Z]]\oplus[X,[Y,[W,Z]]]) \ar[d]^{(\mathrm{id}_{S_1}\oplus\mathrm{id}_{S_5})\oplus(\mathcal J_{X,[W,Y],Z}\oplus\mathcal J_{X,Y,[W,Z]})}\\
    \mathcal M_{\mathrm{outer}}(W,X,Y,Z)
    }
    \]
\end{enumerate}
The composites \(\mathcal P_{\mathrm{inner}}\) and \(\mathcal P_{\mathrm{outer}}\) are the total vertical composites of the first and second diagrams, respectively.

\begin{proposition}[Arity-4 Critical Pair Analysis and Formulation of the Loday--Jacobiator Coherence Identity]\label{prop:coherence-I}
In any pre-Leibniz monoidal category $(\mathcal{C}, \oplus, \mathbf{0}, [-,-], \delta^L, \delta^R, \nu^L, \nu^R)$ equipped with a natural isomorphism $\mathcal{J}_{A,B,C} \colon [A, [B, C]] \xrightarrow{\sim} [[A, B], C] \oplus [B, [A, C]]$, the 4-fold right-nested bracket $[W, [X, [Y, Z]]]$ is the unique arity-four pure bracket tree possessing overlapping redexes under the directed rewrite rule $R_{A,B,C} \colon [A, [B, C]] \to [[A, B], C] \oplus [B, [A, C]]$. With the parenthesized target objects \(\mathcal M_{\mathrm{inner}}\) and \(\mathcal M_{\mathrm{outer}}\) of \eqref{eq:tree-inner}--\eqref{eq:tree-outer}, the arity-four Jacobiator coherence identity is the equation:
\begin{equation}\label{eq:pentagon-jacobi}
\xymatrix@R=2em@C=3em{
& [W,[X,[Y,Z]]] \ar[dl]_{\mathcal{P}_{\mathrm{outer}}(W,X,Y,Z)} \ar[dr]^{\mathcal{P}_{\mathrm{inner}}(W,X,Y,Z)} & \\
\mathcal{M}_{\mathrm{outer}}(W,X,Y,Z) \ar[rr]_{\mathcal{S}_{\oplus}} & & \mathcal{M}_{\mathrm{inner}}(W,X,Y,Z)
}
\end{equation}
where $\mathcal{S}_\oplus \colon \mathcal{M}_{\mathrm{outer}}(W,X,Y,Z) \xrightarrow{\sim} \mathcal{M}_{\mathrm{inner}}(W,X,Y,Z)$ is the unique canonical symmetric monoidal isomorphism in $(\mathcal{C}, \oplus, \alpha^\oplus, \sigma^\oplus)$ re-associating the binary tree~\eqref{eq:tree-outer} to~\eqref{eq:tree-inner} and implementing the permutation $(1, 5, 2, 4, 3, 6) \mapsto (1, 2, 3, 4, 5, 6)$ (which, when $\alpha^\oplus = \mathrm{id}$, is given by $(\mathrm{id}_{S_1 \oplus S_2} \oplus \sigma^\oplus_{S_5, S_3 \oplus S_4} \oplus \mathrm{id}_{S_6}) \circ (\mathrm{id}_{S_1} \oplus \sigma^\oplus_{S_5, S_2} \oplus \sigma^\oplus_{S_4, S_3} \oplus \mathrm{id}_{S_6})$), and $\mathcal{P}_{\mathrm{inner}}$, $\mathcal{P}_{\mathrm{outer}}$ are given by:
\begin{enumerate}[label=(\roman*)]
    \item \textbf{The Inner-First Path $\mathcal{P}_{\mathrm{inner}}(W,X,Y,Z)$:}
    \begin{align}
    \mathcal{P}_{\mathrm{inner}}(W,X,Y,Z) &:= \Big( \big((\delta^L_{[[W,X],Y], [X,[W,Y]], Z} \circ [\mathcal{J}_{W,X,Y}, \mathrm{id}_Z]) \oplus \mathrm{id}_{S_3}\big) \nonumber\\
    &\qquad \oplus \big(\mathrm{id}_{S_4} \oplus (\delta^R_{Y, [[W,X],Z], [X,[W,Z]]} \circ [\mathrm{id}_Y, \mathcal{J}_{W,X,Z}])\big) \Big) \nonumber\\
    &\quad \circ \big( \mathcal{J}_{W, [X,Y], Z} \oplus \mathcal{J}_{W, Y, [X,Z]} \big) \circ \delta^R_{W, [[X,Y],Z], [Y,[X,Z]]} \circ [\mathrm{id}_W, \mathcal{J}_{X,Y,Z}]. \label{eq:path-inner}
    \end{align}
    \item \textbf{The Outer-First Path $\mathcal{P}_{\mathrm{outer}}(W,X,Y,Z)$:}
    \begin{align}
    \mathcal{P}_{\mathrm{outer}}(W,X,Y,Z) &:= \Big( (\mathrm{id}_{S_1} \oplus \mathrm{id}_{S_5}) \oplus (\mathcal{J}_{X, [W,Y], Z} \oplus \mathcal{J}_{X, Y, [W,Z]}) \Big) \nonumber\\
    &\quad \circ \Big( \mathcal{J}_{[W,X], Y, Z} \oplus \big(\delta^R_{X, [[W,Y],Z], [Y,[W,Z]]} \circ [\mathrm{id}_X, \mathcal{J}_{W,Y,Z}]\big) \Big) \circ \mathcal{J}_{W, X, [Y,Z]}. \label{eq:path-outer}
    \end{align}
\end{enumerate}
\end{proposition}
\begin{proof}
Consider a pure bracketed monomial in 4 variables $W, X, Y, Z$ without $\oplus$. Because the rewrite rule $R_{A,B,C} \colon [A, [B, C]] \to [[A, B], C] \oplus [B, [A, C]]$ only applies when the right-hand slot of a bracket is itself a bracket $[B, C]$, the five Catalan arity-four bracket tree shapes have the following redexes under $R$:
\begin{itemize}
    \item $[[[W, X], Y], Z]$ is already in left-comb normal form (0 redexes);
    \item $[[W, [X, Y]], Z]$ has a single redex $[W, [X, Y]]$ in the left slot (no overlapping redexes);
    \item $[[W, X], [Y, Z]]$ has a single redex at the root $A = [W, X], B = Y, C = Z$ (no overlapping redexes);
    \item $[W, [[X, Y], Z]]$ has a single redex at the root $A = W, B = [X, Y], C = Z$, which reduces in one step via $\mathcal{J}_{W,[X,Y],Z}$ to $[[W, [X, Y]], Z] \oplus [[X, Y], [W, Z]]$ (no overlapping redexes at the root);
    \item $[W, [X, [Y, Z]]]$ is the unique arity-four bracket monomial possessing two overlapping redexes: the inner redex $[X, [Y, Z]]$ and the outer redex $[W, [X, [Y, Z]]]$.
\end{itemize}
Tracing the multi-step reduction~\eqref{eq:path-inner} of the inner redex yields the parenthesized tree $\mathcal{M}_{\mathrm{inner}}(W, \allowbreak X, \allowbreak Y, \allowbreak Z)$ in~\eqref{eq:tree-inner}, whereas tracing the multi-step reduction~\eqref{eq:path-outer} of the outer redex yields the parenthesized tree $\mathcal{M}_{\mathrm{outer}}(W,X,Y,Z)$ in~\eqref{eq:tree-outer}. By the Joyal--Street coherence theorem for symmetric monoidal categories \cite{JoyalStreet1993}, any composite of associators $\alpha^\oplus, \allowbreak (\alpha^\oplus)^{-1}$ and symmetric braidings $\sigma^\oplus$ re-associating~\eqref{eq:tree-outer} to~\eqref{eq:tree-inner} and realizing the permutation $(1, 5, 2, 4, 3, 6) \mapsto (1, 2, 3, 4, 5, 6)$ defines the same canonical isomorphism $\mathcal{S}_\oplus$. Thus~\eqref{eq:pentagon-jacobi} is the well-defined 2-cell equation resolving the unique arity-four pure-bracket critical pair.
\end{proof}

\subsection{Leibniz monoidal categories of Type I}\label{subsec:type-I}

Type I imposes only the arity-four Jacobiator identity and its unit restrictions.

\begin{definition}[Leibniz Monoidal Category of Type I]\label{def:type-I}
A \emph{Leibniz monoidal category of Type I} is a pre-Leibniz monoidal category $(\mathcal{C}, \oplus, \mathbf{0}, [-,-])$ with distributors and annihilators $(\delta^L, \delta^R, \nu^L, \nu^R)$, equipped with a natural isomorphism, called the \emph{Jacobiator} (or \emph{left Leibnizator}):
\begin{equation}\label{eq:jacobiator}
\mathcal{J}_{X,Y,Z} \colon [X, [Y, Z]] \xrightarrow{\;\sim\;} [[X, Y], Z] \oplus [Y, [X, Z]],
\end{equation}
natural in $(X, Y, Z) \in \mathcal{C} \times \mathcal{C} \times \mathcal{C}$, satisfying:
\begin{enumerate}[label=(\roman*)]
    \item \textbf{(Symmetric Unit / Annihilator Coherence):} Whenever $X = \mathbf{0}$, $Y = \mathbf{0}$, or $Z = \mathbf{0}$, $\mathcal{J}$ is compatible with the annihilators $\nu^L, \nu^R$ and the canonical unitor $\lambda^\oplus_{\mathbf{0}} \colon \mathbf{0} \oplus \mathbf{0} \xrightarrow{\sim} \mathbf{0}$ via the three commuting diagrams below. For readability, set
    \begin{gather*}
    \Gamma^X_{Y,Z}:=\lambda^\oplus_{\mathbf{0}} \circ \big( (\nu^L_Z \circ [\nu^L_Y, \mathrm{id}_Z]) \oplus (\nu^R_Y \circ [\mathrm{id}_Y, \nu^L_Z]) \big),\\
    \Gamma^Y_{X,Z}:=\lambda^\oplus_{\mathbf{0}} \circ \big( (\nu^L_Z \circ [\nu^R_X, \mathrm{id}_Z]) \oplus \nu^L_{[X,Z]} \big),\\
    \Gamma^Z_{X,Y}:=\lambda^\oplus_{\mathbf{0}} \circ \big( \nu^R_{[X,Y]} \oplus (\nu^R_Y \circ [\mathrm{id}_Y, \nu^R_X]) \big).
    \end{gather*}
    Then the unit coherence conditions are:
    \begin{equation}\label{eq:unit-coh-X}
    \xymatrix@R=2.1em@C=3.1em{
    [\mathbf{0},[Y,Z]] \ar[rr]^{\mathcal{J}_{\mathbf{0},Y,Z}} \ar[dr]_{\nu^L_{[Y,Z]}}
    & & [[\mathbf{0},Y],Z]\oplus[Y,[\mathbf{0},Z]] \ar[dl]^{\Gamma^X_{Y,Z}}\\
    & \mathbf{0} &
    }
    \end{equation}
    \begin{equation}\label{eq:unit-coh-Y}
    \xymatrix@R=2.1em@C=3.1em{
    [X,[\mathbf{0},Z]] \ar[rr]^{\mathcal{J}_{X,\mathbf{0},Z}} \ar[dr]_{\nu^R_X\circ[\mathrm{id}_X,\nu^L_Z]}
    & & [[X,\mathbf{0}],Z]\oplus[\mathbf{0},[X,Z]] \ar[dl]^{\Gamma^Y_{X,Z}}\\
    & \mathbf{0} &
    }
    \end{equation}
    \begin{equation}\label{eq:unit-coh-Z}
    \xymatrix@R=2.1em@C=3.1em{
    [X,[Y,\mathbf{0}]] \ar[rr]^{\mathcal{J}_{X,Y,\mathbf{0}}} \ar[dr]_{\nu^R_X\circ[\mathrm{id}_X,\nu^R_Y]}
    & & [[X,Y],\mathbf{0}]\oplus[Y,[X,\mathbf{0}]] \ar[dl]^{\Gamma^Z_{X,Y}}\\
    & \mathbf{0} &
    }
    \end{equation}
    \item \textbf{(The 4-Variable Loday--Jacobiator Coherence Identity):} For all $W, X, Y, Z \in \mathrm{Ob}(\mathcal{C})$, $\mathcal{J}$ satisfies the arity-four coherence identity~\eqref{eq:pentagon-jacobi} established in Proposition~\ref{prop:coherence-I} above.
\end{enumerate}
\end{definition}

\begin{remark}[Additivity--Jacobiator Critical Pairs]\label{rem:critical-pairs-types}
In a 2-dimensional rewriting system with both a bracket $[-,-]$ and a direct sum $\oplus$, there are three additional overlapping critical pairs in arity-four arising from substituting a direct sum into the first, second, or third slot of $[X, [Y, Z]]$:
\begin{enumerate}[label=(\alph*)]
    \item $[X, [Y, Z_1 \oplus Z_2]]$ (overlapping $\mathcal{J}$ with $\delta^R$ in the third variable $Z$);
    \item $[X, [Y_1 \oplus Y_2, Z]]$ (overlapping $\mathcal{J}$ with $\delta^L$ and $\delta^R$ in the second variable $Y$);
    \item $[X_1 \oplus X_2, [Y, Z]]$ (overlapping $\mathcal{J}$ with $\delta^L$ in the first variable $X$).
\end{enumerate}
Definition~\ref{def:type-I} (Type I) imposes only the pure-bracket coherence~\eqref{eq:pentagon-jacobi} and unit coherence~\eqref{eq:unit-coh-X}--\eqref{eq:unit-coh-Z}. Imposing compatibility with direct sums in $Z$ defines Type II, and imposing compatibility with direct sums in $Y$ and $X$ (together with the derivation-commutator coherence categorifying Lemma~\ref{lem:der-submonoid}) defines Type III, where all four arity-four critical pairs are coherently resolved.
\end{remark}

\subsection{Leibniz monoidal categories of Type II}\label{subsec:type-II}

Type II adds compatibility of the Jacobiator with direct sums in the third variable. We first record the endofunctor category in which this compatibility is expressed.

\begin{definition}[The Category of Additive Endofunctors $\mathbf{End}_\oplus(\mathcal{C})$]\label{def:end-cat}
Let $(\mathcal{C}, \oplus, \mathbf{0})$ be a symmetric monoidal category. We define $\mathbf{End}_\oplus(\mathcal{C})$ to be the category whose:
\begin{itemize}
    \item \textbf{Objects} are strong symmetric monoidal endofunctors $(F, \delta^F, \nu^F) \colon (\mathcal{C}, \oplus, \mathbf{0}) \to (\mathcal{C}, \oplus, \mathbf{0})$, where $\delta^F_{X,Y} \colon F(X \oplus Y) \xrightarrow{\sim} F(X) \oplus F(Y)$ and $\nu^F \colon F(\mathbf{0}) \xrightarrow{\sim} \mathbf{0}$;
    \item \textbf{Morphisms} $\eta \colon (F, \delta^F, \nu^F) \Rightarrow (G, \delta^G, \nu^G)$ are \emph{monoidal natural transformations}, i.e., natural transformations $\eta_X \colon F(X) \to G(X)$ such that for all $X, Y \in \mathrm{Ob}(\mathcal{C})$:
    \begin{equation}\label{eq:monoidal-nat-trans}
    \xymatrix@R=2.4em@C=2.6em{
    F(X\oplus Y) \ar[r]^{\eta_{X\oplus Y}} \ar[d]_{\delta^F_{X,Y}} & G(X\oplus Y) \ar[d]^{\delta^G_{X,Y}}\\
    F(X)\oplus F(Y) \ar[r]_{\eta_X\oplus\eta_Y} & G(X)\oplus G(Y)
    }
    \qquad
    \xymatrix@R=1.9em@C=2.4em{
    F(\mathbf{0}) \ar[rr]^{\eta_{\mathbf{0}}} \ar[dr]_{\nu^F} & & G(\mathbf{0}) \ar[dl]^{\nu^G}\\
    & \mathbf{0} &
    }
    \end{equation}
\end{itemize}
Equipped with pointwise direct sum $(F \oplus G)(X) := F(X) \oplus G(X)$ (with distributor $\delta^{F \oplus G}_{X,Y} := \allowbreak \mu^{(4)}_{F(X),F(Y),G(X),G(Y)} \allowbreak \circ (\delta^F_{X,Y} \oplus \delta^G_{X,Y})$ and $\nu^{F \oplus G} := \lambda^\oplus_{\mathbf{0}} \circ (\nu^F \oplus \nu^G)$) and endofunctor composition $F \circ G$, $(\mathbf{End}_\oplus(\mathcal{C}), \allowbreak \oplus, c_{\mathbf{0}}, \circ, \mathrm{Id}_{\mathcal{C}})$ carries a rig-like structure, with distributivity coherent up to the canonical isomorphisms of $\mathcal{C}$ (see \cite{JoyalStreet1993,Lack2002} for the coherence results used). We do not prove the full rig-category axioms here; only the strict identities in the Jacobiator-truncated and skeletal settings are used in the main theorems.

\paragraph{Convention on monoidal comparisons.} In \(\mathbf{End}_\oplus(\mathcal C)\) and \(\mathbf{Der}(\mathcal C)\) the monoidal structure of an endofunctor is written in the inverse direction,
\[
\delta^F_{X,Y}\colon F(X\oplus Y)\longrightarrow F(X)\oplus F(Y),
\]
while a \(1\)-morphism of Definition~\ref{def:2-cat-morphisms} has
\[
\phi^\oplus_{X,Y}\colon F(X)\oplus F(Y)\longrightarrow F(X\oplus Y).
\]
The two conventions are inverse to each other; the strict and skeletal results use only the identity comparisons, so no coherence equation depends on the choice. All displayed equations use the directions indicated.
\end{definition}

For any pre-Leibniz monoidal category $\mathcal{C}$, Definition~\ref{def:pre-lie-monoidal-cat}(3) ensures that the curried adjoint assignment
\begin{equation}\label{eq:categorical-ad}
\mathrm{ad} \colon \mathcal{C} \longrightarrow \mathbf{End}_\oplus(\mathcal{C}), \quad X \longmapsto \big(\mathrm{ad}_X := [X, -], \; \delta^R_{X,-,-}, \; \nu^R_X\big),
\end{equation}
is a strong symmetric monoidal functor with monoidal structure given by $\delta^L_{X,Y,-} \colon \mathrm{ad}_{X \oplus Y} \stackrel{\sim}{\Rightarrow} \mathrm{ad}_X \oplus \mathrm{ad}_Y$ and $\nu^L_- \colon \mathrm{ad}_{\mathbf{0}} \stackrel{\sim}{\Rightarrow} c_{\mathbf{0}}$.

\begin{definition}[Leibniz Monoidal Category of Type II]\label{def:type-II}
A \emph{Leibniz monoidal category of Type II} is a Leibniz monoidal category of Type I $(\mathcal{C}, \oplus, \mathbf{0}, [-,-], \delta^L, \delta^R, \nu^L, \nu^R, \mathcal{J})$ such that for every pair of objects $X, Y \in \mathrm{Ob}(\mathcal{C})$, the natural isomorphism
\begin{equation}\label{eq:gamma-type-II}
\gamma_{X,Y} := \mathcal{J}_{X,Y,-} \colon \mathrm{ad}_X \circ \mathrm{ad}_Y \stackrel{\;\sim\;}{\Longrightarrow} \mathrm{ad}_{[X,Y]} \oplus (\mathrm{ad}_Y \circ \mathrm{ad}_X)
\end{equation}
is a morphism in $\mathbf{End}_\oplus(\mathcal{C})$, i.e., its components $\mathcal{J}_{X,Y,Z}$ satisfy~\eqref{eq:monoidal-nat-trans} with respect to $\delta^R$ and the middle-four interchange $\mu^{(4)}$ of~\eqref{eq:middle-four-explicit} for all $Z_1, Z_2 \in \mathrm{Ob}(\mathcal{C})$. To write this coherence as a commutative diagram, set
\begin{gather*}
\Delta^{\mathrm{top}}_{X,Y;Z_1,Z_2}:=\delta^R_{[X,Y],Z_1,Z_2}\oplus\big(\delta^R_{Y,[X,Z_1],[X,Z_2]}\circ[\mathrm{id}_Y,\delta^R_{X,Z_1,Z_2}]\big),\\
\Delta^{\mathrm{bot}}_{X,Y;Z_1,Z_2}:=\delta^R_{X,[Y,Z_1],[Y,Z_2]}\circ[\mathrm{id}_X,\delta^R_{Y,Z_1,Z_2}],\\
\mathcal D:=([[X,Y],Z_1]\oplus[Y,[X,Z_1]])\oplus([[X,Y],Z_2]\oplus[Y,[X,Z_2]]),\\
\mathcal E:=([[X,Y],Z_1]\oplus[[X,Y],Z_2])\oplus([Y,[X,Z_1]]\oplus[Y,[X,Z_2]]).
\end{gather*}
Then the Type II coherence condition is
\begin{equation}\label{eq:type-II-monoidal-Z}
\xymatrix@R=3em@C=2.6em{
[X,[Y,Z_1\oplus Z_2]] \ar[rr]_{\mathcal J_{X,Y,Z_1\oplus Z_2}} \ar[d]_{\Delta^{\mathrm{bot}}_{X,Y;Z_1,Z_2}}
& & [[X,Y],Z_1\oplus Z_2]\oplus[Y,[X,Z_1\oplus Z_2]] \ar[d]^{\Delta^{\mathrm{top}}_{X,Y;Z_1,Z_2}}\\
[X,[Y,Z_1]\oplus[Y,Z_2]] \ar[r]_{\mathcal J_{X,Y,Z_1}\oplus\mathcal J_{X,Y,Z_2}}
& \mathcal D \ar[r]_{\mu^{(4)}} & \mathcal E
}
\end{equation}
together with the unit condition~\eqref{eq:unit-coh-Z} at $Z = \mathbf{0}$.
\end{definition}

\subsection{Leibniz monoidal categories of Type III}\label{subsec:type-III}

Type III further requires the Jacobiator to be a categorical derivation and to satisfy the derivation--commutator balance.

\begin{definition}[The Category of Categorical Derivations $\mathbf{Der}(\mathcal{C})$, Positive Commutators, and Type III]\label{def:der-cat}
Let $\mathcal{C}$ be a pre-Leibniz monoidal category. Its \emph{category of categorical derivations} $\mathbf{Der}(\mathcal{C})$ is the symmetric monoidal category whose:
\begin{itemize}
    \item \textbf{Objects} are pairs $(D, \partial^D)$ (abbreviating the tuple $((D, \delta^D, \nu^D), \partial^D)$) where $(D, \delta^D, \nu^D) \in \mathrm{Ob}(\mathbf{End}_\oplus(\mathcal{C}))$ is a strong symmetric monoidal endofunctor and $\partial^D_{Y,Z} \colon D([Y, Z]) \xrightarrow{\sim} [D(Y), Z] \oplus [Y, D(Z)]$ is a natural isomorphism (the \emph{Leibniz distributor}) that is:
    \begin{enumerate}[label=(\alph*)]
        \item Monoidal in $Z$ via~\eqref{eq:type-II-monoidal-Z} (with $D, \partial^D$ in place of $\mathrm{ad}_X, \mathcal{J}_{X,-,-}$) and the unit condition
        \[
        \xymatrix@R=2.1em@C=3.1em{
        D([Y,\mathbf{0}]) \ar[rr]^{\partial^D_{Y,\mathbf{0}}} \ar[dr]_{\nu^D\circ D(\nu^R_Y)}
        & & [D(Y),\mathbf{0}]\oplus[Y,D(\mathbf{0})] \ar[dl]^{\lambda^\oplus_{\mathbf{0}}\circ(\nu^R_{D(Y)}\oplus(\nu^R_Y\circ[\mathrm{id}_Y,\nu^D]))}\\
        & \mathbf{0} &
        };
        \]
        \item Monoidal in $Y$ via the distributor coherence diagram below. Set
        \begin{gather*}
        \Delta^{D,\mathrm{top}}_{Y_1,Y_2;Z}:=\big(\delta^L_{D(Y_1),D(Y_2),Z}\circ[\delta^D_{Y_1,Y_2},\mathrm{id}_Z]\big)\oplus\delta^L_{Y_1,Y_2,D(Z)},\\
        \mathcal D_D:=([D(Y_1),Z]\oplus[Y_1,D(Z)])\oplus([D(Y_2),Z]\oplus[Y_2,D(Z)]),\\
        \mathcal E_D:=([D(Y_1),Z]\oplus[D(Y_2),Z])\oplus([Y_1,D(Z)]\oplus[Y_2,D(Z)]).
        \end{gather*}
        Then the coherence condition is
        \begin{equation}\label{eq:der-monoidal-Y}
        \xymatrix@R=3em@C=2.6em{
        D([Y_1\oplus Y_2,Z]) \ar[rr]_{\partial^D_{Y_1\oplus Y_2,Z}} \ar[d]_{D(\delta^L_{Y_1,Y_2,Z})}
        & & [D(Y_1\oplus Y_2),Z]\oplus[Y_1\oplus Y_2,D(Z)] \ar[d]^{\Delta^{D,\mathrm{top}}_{Y_1,Y_2;Z}}\\
        D([Y_1,Z]\oplus[Y_2,Z]) \ar[r]_{(\partial^D_{Y_1,Z}\oplus\partial^D_{Y_2,Z})\circ\delta^D_{[Y_1,Z],[Y_2,Z]}}
        & \mathcal D_D \ar[r]_{\mu^{(4)}} & \mathcal E_D
        }
        \end{equation}
        together with the $Y = \mathbf{0}$ unit coherence condition:
        \begin{equation}\label{eq:der-unit-Y}
        \xymatrix@R=2.1em@C=3.1em{
        D([\mathbf{0},Z]) \ar[rr]^{\partial^D_{\mathbf{0},Z}} \ar[dr]_{\nu^D\circ D(\nu^L_Z)}
        & & [D(\mathbf{0}),Z]\oplus[\mathbf{0},D(Z)] \ar[dl]^{\lambda^\oplus_{\mathbf{0}}\circ((\nu^L_Z\circ[\nu^D,\mathrm{id}_Z])\oplus\nu^L_{D(Z)})}\\
        & \mathbf{0} &
        }
        \end{equation}
    \end{enumerate}
    \item \textbf{Morphisms} $\eta \colon (D_1, \partial^{D_1}) \Rightarrow (D_2, \partial^{D_2})$ are monoidal natural transformations in $\mathbf{End}_\oplus(\mathcal{C})$ such that for all $Y, Z \in \mathrm{Ob}(\mathcal{C})$ the following square commutes:
    \begin{equation}\label{eq:der-morphism}
    \xymatrix@R=2.4em@C=3em{
    D_1([Y,Z]) \ar[r]^{\eta_{[Y,Z]}} \ar[d]_{\partial^{D_1}_{Y,Z}} & D_2([Y,Z]) \ar[d]^{\partial^{D_2}_{Y,Z}}\\
    [D_1(Y),Z]\oplus[Y,D_1(Z)] \ar[r]_{[\eta_Y,\mathrm{id}_Z]\oplus[\mathrm{id}_Y,\eta_Z]}
    & [D_2(Y),Z]\oplus[Y,D_2(Z)]
    }
    \end{equation}
    \item \textbf{Symmetric Monoidal Structure:} Direct sum $(D_1, \partial^{D_1}) \oplus (D_2, \partial^{D_2}) := \big(D_1 \oplus D_2, \; ((\delta^L_{D_1(Y), D_2(Y), Z})^{-1} \oplus (\delta^R_{Y, D_1(Z), D_2(Z)})^{-1}) \circ \mu^{(4)}_{[D_1(Y),Z],[Y,D_1(Z)],[D_2(Y),Z],[Y,D_2(Z)]} \circ (\partial^{D_1}_{Y,Z} \oplus \partial^{D_2}_{Y,Z})\big)$ and monoidal unit $(c_{\mathbf{0}}, \partial^{c_{\mathbf{0}}})$, where
    \begin{equation}\label{eq:der-unit-distributor}
    \partial^{c_{\mathbf{0}}}_{Y,Z} := (\nu^L_Z \oplus \nu^R_Y)^{-1} \circ (\lambda^\oplus_{\mathbf{0}})^{-1} \colon \mathbf{0} \xrightarrow{\;\sim\;} \mathbf{0} \oplus \mathbf{0} \xrightarrow{\;\sim\;} [\mathbf{0}, Z] \oplus [Y, \mathbf{0}].
    \end{equation}
\end{itemize}
Given two categorical derivations $(D_1, \partial^{D_1}), (D_2, \partial^{D_2}) \in \mathrm{Ob}(\mathbf{Der}(\mathcal{C}))$, let $\partial^{(2)}_{D_1, D_2; Y, Z}$ denote the canonical balanced 4-summand second-order Leibniz expansion of $(D_1 \circ D_2)([Y, Z])$ in $\mathcal{C}$ (categorifying Equation~\eqref{eq:d1d2-expand}):
\begin{align}\label{eq:cat-d1d2-expand}
\partial^{(2)}_{D_1, D_2; Y, Z} &:= (\partial^{D_1}_{D_2(Y), Z} \oplus \partial^{D_1}_{Y, D_2(Z)}) \circ \delta^{D_1}_{[D_2(Y),Z], [Y,D_2(Z)]} \circ D_1(\partial^{D_2}_{Y,Z}) \colon (D_1 \circ D_2)([Y,Z]) \nonumber\\
&\quad \xrightarrow{\;\sim\;} \big([(D_1 \circ D_2)(Y), Z] \oplus [D_2(Y), D_1(Z)]\big) \oplus \big([D_1(Y), D_2(Z)] \oplus [Y, (D_1 \circ D_2)(Z)]\big).
\end{align}
A \emph{coherent positive commutator} of $(D_1, \partial^{D_1})$ and $(D_2, \partial^{D_2})$ is a pair $((D, \partial^D), \gamma)$ consisting of an object $(D, \partial^D) \in \mathrm{Ob}(\mathbf{Der}(\mathcal{C}))$ and a natural isomorphism in $\mathbf{End}_\oplus(\mathcal{C})$
\[
\gamma \colon D_1 \circ D_2 \stackrel{\;\sim\;}{\Longrightarrow} D \oplus (D_2 \circ D_1)
\]
satisfying the \emph{derivation-commutator balance coherence} (categorifying~\eqref{eq:der-commutator-balance} of Lemma~\ref{lem:der-submonoid}) for all $Y, Z \in \mathrm{Ob}(\mathcal{C})$:
\begin{equation}\label{eq:cat-der-commutator-balance}
\begin{aligned}
(\partial^D_{Y,Z} \oplus \partial^{(2)}_{D_2, D_1; Y, Z}) \circ \gamma_{[Y,Z]} &= \mathcal{S}'_\oplus \circ \Big(\big((\delta^L_{D(Y), (D_2\circ D_1)(Y), Z} \circ [\gamma_Y, \mathrm{id}_Z]) \oplus \mathrm{id}_{[D_2(Y), D_1(Z)]}\big) \\
&\quad \oplus \big(\mathrm{id}_{[D_1(Y), D_2(Z)]} \oplus (\delta^R_{Y, D(Z), (D_2\circ D_1)(Z)} \circ [\mathrm{id}_Y, \gamma_Z])\big)\Big) \circ \partial^{(2)}_{D_1, D_2; Y, Z},
\end{aligned}
\end{equation}
where $\mathcal{S}'_\oplus := \mathcal{S}_\oplus^{-1} \colon ((T_1 \oplus T_2) \oplus T_3) \oplus (T_4 \oplus (T_5 \oplus T_6)) \xrightarrow{\sim} (T_1 \oplus T_5) \oplus ((T_2 \oplus T_4) \oplus (T_3 \oplus T_6))$ is the inverse of the canonical 6-summand re-association/braiding isomorphism $\mathcal{S}_\oplus$ of Proposition~\ref{prop:coherence-I} on the 6 summands $(T_1, T_2, T_3, T_4, T_5, T_6) = ([D(Y),Z], \allowbreak [(D_2\circ D_1)(Y),Z], \allowbreak [D_2(Y),D_1(Z)], \allowbreak [D_1(Y),D_2(Z)], \allowbreak [Y,D(Z)], \allowbreak [Y,(D_2\circ D_1)(Z)])$.
\end{definition}

\begin{definition}[Leibniz Monoidal Category of Type III]\label{def:type-III}
A \emph{Leibniz monoidal category of Type III} is a Leibniz monoidal category of Type II $(\mathcal{C}, \oplus, \mathbf{0}, [-,-], \allowbreak \delta^L, \delta^R, \nu^L, \nu^R, \mathcal{J})$ such that:
\begin{enumerate}[label=(\arabic*)]
    \item For every $X \in \mathrm{Ob}(\mathcal{C})$, the pair $(\mathrm{ad}_X, \partial^{\mathrm{ad}_X} := \mathcal{J}_{X,-,-})$ is an object of $\mathbf{Der}(\mathcal{C})$ (so that $\mathcal{J}_{X,Y,Z}$ satisfies~\eqref{eq:der-monoidal-Y} and~\eqref{eq:der-unit-Y} in $Y$ as well as~\eqref{eq:type-II-monoidal-Z} in $Z$);
    \item The assignment $X \mapsto (\mathrm{ad}_X, \mathcal{J}_{X,-,-})$ and $(f \colon X \to X') \mapsto (\mathrm{ad}_f = [f, -])$ (where $\mathrm{ad}_f$ belongs to $\mathbf{End}_\oplus(\mathcal{C})$ by naturality of $\delta^R_{-,Y,Z}, \nu^R_-$ in $X$ and satisfies~\eqref{eq:der-morphism} by naturality of $\mathcal{J}_{-,Y,Z}$ in $X$) defines a strong symmetric monoidal functor
    \begin{equation}\label{eq:ad-tilde-lift}
    \widetilde{\mathrm{ad}} \colon (\mathcal{C}, \oplus, \mathbf{0}) \longrightarrow (\mathbf{Der}(\mathcal{C}), \oplus, c_{\mathbf{0}}),
    \end{equation}
    with monoidal structure $\delta^L_{X_1, X_2, -} \colon \widetilde{\mathrm{ad}}(X_1 \oplus X_2) \stackrel{\sim}{\Rightarrow} \widetilde{\mathrm{ad}}(X_1) \oplus \widetilde{\mathrm{ad}}(X_2)$ and $\nu^L_- \colon \widetilde{\mathrm{ad}}(\mathbf{0}) \stackrel{\sim}{\Rightarrow} c_{\mathbf{0}}$ in $\mathbf{Der}(\mathcal{C})$. Specifically, the condition that $\delta^L_{X_1, X_2, -}$ is a morphism in $\mathbf{Der}(\mathcal{C})$ via~\eqref{eq:der-morphism} is the explicit distributor compatibility for $\mathcal{J}$ in the first slot $X$:
    To display this condition as a commutative diagram, set
    \begin{gather*}
    \Delta^{X,\mathrm{top}}_{X_1,X_2;Y,Z}:=\big(\delta^L_{[X_1,Y],[X_2,Y],Z}\circ[\delta^L_{X_1,X_2,Y},\mathrm{id}_Z]\big)
    \oplus\big(\delta^R_{Y,[X_1,Z],[X_2,Z]}\circ[\mathrm{id}_Y,\delta^L_{X_1,X_2,Z}]\big),\\
    \mathcal D_X:=([[X_1,Y],Z]\oplus[Y,[X_1,Z]])\oplus([[X_2,Y],Z]\oplus[Y,[X_2,Z]]),\\
    \mathcal E_X:=([[X_1,Y],Z]\oplus[[X_2,Y],Z])\oplus([Y,[X_1,Z]]\oplus[Y,[X_2,Z]]).
    \end{gather*}
    Then the Type III compatibility in the first variable is
    \begin{equation}\label{eq:type-III-monoidal-X}
    \xymatrix@R=3em@C=2.6em{
    [X_1\oplus X_2,[Y,Z]] \ar[rr]_{\mathcal J_{X_1\oplus X_2,Y,Z}} \ar[d]_{\delta^L_{X_1,X_2,[Y,Z]}}
    & & [[X_1\oplus X_2,Y],Z]\oplus[Y,[X_1\oplus X_2,Z]] \ar[d]^{\Delta^{X,\mathrm{top}}_{X_1,X_2;Y,Z}}\\
    [X_1,[Y,Z]]\oplus[X_2,[Y,Z]] \ar[r]_{\mathcal J_{X_1,Y,Z}\oplus\mathcal J_{X_2,Y,Z}}
    & \mathcal D_X \ar[r]_{\mu^{(4)}} & \mathcal E_X
    }
    \end{equation}
    while the condition that $\nu^L_- \colon (\mathrm{ad}_{\mathbf{0}}, \mathcal{J}_{\mathbf{0},-,-}) \stackrel{\sim}{\Rightarrow} (c_{\mathbf{0}}, \partial^{c_{\mathbf{0}}})$ satisfies~\eqref{eq:der-morphism} with $\partial^{c_{\mathbf{0}}}_{Y,Z} = (\nu^L_Z \oplus \nu^R_Y)^{-1} \circ (\lambda^\oplus_{\mathbf{0}})^{-1}$ from~\eqref{eq:der-unit-distributor} is identically Equation~\eqref{eq:unit-coh-X};
    \item For all $X, Y \in \mathrm{Ob}(\mathcal{C})$, the pair $(\widetilde{\mathrm{ad}}([X,Y]), \gamma_{X,Y} = \mathcal{J}_{X,Y,-})$ is a coherent positive commutator of $\widetilde{\mathrm{ad}}(X)$ and $\widetilde{\mathrm{ad}}(Y)$ satisfying~\eqref{eq:cat-der-commutator-balance}.
\end{enumerate}
The associator, unitors, and symmetry of this monoidal structure are induced from those of $\mathcal{C}$; their coherence follows from the naturality of the distributors and the coherence of $\mathcal{C}$.
\end{definition}

\paragraph{Strict and skeletal scope of Type III.}
The weak definitions of \(\mathbf{End}_\oplus(\mathcal C)\) and \(\mathbf{Der}(\mathcal C)\) are recorded for completeness and motivation. The paper does not prove a coherence theorem for the weak monoidal structure on \(\mathbf{Der}(\mathcal C)\). All theorems below are stated in the strict \(2\)-category \(\mathbf{Leib}_{\mathrm K}\) and in the skeletal model, where the monoidal structure is strict and the clauses of Definition~\ref{def:der-cat} reduce to the explicit equations verified in Lemma~\ref{lem:skeletal-type-III-extra}. The general weak definition of Type III is therefore provisional; the strict/skeletal form is the one used in the proofs.

\begin{proposition}[Diagrammatic identity for inner derivation commutators]\label{prop:inner-balance-identity}
Let \(\mathcal C_{(M,A,\omega)}\) be a Jacobiator-truncated skeletal model whose operators satisfy Proposition~\ref{prop:skeletal-pre-lie}. For \(X,Y\in M\), set \(D_1=\mathrm{ad}_X\), \(D_2=\mathrm{ad}_Y\), \(D=\mathrm{ad}_{[X,Y]}\), and \(\gamma=\mathcal J_{X,Y,-}\). Then the derivation--commutator balance condition~\eqref{eq:cat-der-commutator-balance} on objects \(U,V\) reduces, in the abelian group \(A\), to the arity-four coherence identity~\eqref{eq:pentagon-jacobi} on the quadruple \((W,X,Y,Z)=(X,Y,U,V)\). In particular, it is equivalent to \(P\omega=0\).
\end{proposition}
\begin{proof}
We work in the skeletal model, which is the case used in the Type III computation; the general Jacobiator-truncated case is obtained by inserting the distributor and associator coherence isomorphisms, and the same six-summand comparison applies.

Let \(S_1,\dots,S_6\) be the six summands~\eqref{eq:6-summand-target} with \((W,X,Y,Z)=(X,Y,U,V)\), and let \(\mathcal M_{\mathrm{inner}},\mathcal M_{\mathrm{outer}}\) be the trees~\eqref{eq:tree-inner}--\eqref{eq:tree-outer}. In the skeletal model every morphism is an element of \(A\), composition is addition, and the distributors, associators, symmetries and the comparison \(\mathcal S_\oplus\) are identities (the latter because \(\alpha^\oplus=\sigma^\oplus=0\)).

The left-hand side of~\eqref{eq:cat-der-commutator-balance} is the composite
\[
(\partial^{\mathrm{ad}_{[X,Y]}}_{U,V}\oplus\partial^{(2)}_{\mathrm{ad}_Y,\mathrm{ad}_X;U,V})\circ\mathcal J_{X,Y,[U,V]}.
\]
Its factors are the following. The factor \(\mathcal J_{X,Y,[U,V]}\) contributes the source morphism \(\omega(x,y,[u,v])\). The factor \(\partial^{\mathrm{ad}_{[X,Y]}}_{U,V}=\mathcal J_{[X,Y],U,V}\) maps
\[
[[X,Y],[U,V]]\longrightarrow[[[X,Y],U],V]\oplus[U,[[X,Y],V]],
\]
so it contributes both \(S_1\) and \(S_5\). The factor \(\partial^{(2)}_{\mathrm{ad}_Y,\mathrm{ad}_X;U,V}\) is, by~\eqref{eq:cat-d1d2-expand}, the four-term expansion of \(\mathrm{ad}_Y\circ\mathrm{ad}_X\), i.e.\ of \([Y,[X,[U,V]]]\) (with the subscript order \(\mathrm{ad}_Y,\mathrm{ad}_X\) in the second-order expansion); it contributes \(S_2,S_3,S_4,S_6\), together with the operator term \(\ell_y\omega(x,u,v)\). Thus the left-hand side contributes \(S_1\oplus S_5\) from the first factor and \(S_2\oplus S_3\oplus S_4\oplus S_6\) from the second, and their target is exactly the outer-first tree \(\mathcal M_{\mathrm{outer}}\).

Similarly, the right-hand side of~\eqref{eq:cat-der-commutator-balance} is the composite defining \(\mathcal P_{\mathrm{inner}}(X,Y,U,V)\): the factor \(\partial^{(2)}_{\mathrm{ad}_X,\mathrm{ad}_Y;U,V}\) expands \(\mathrm{ad}_X\circ\mathrm{ad}_Y\), i.e.\ \([X,[Y,[U,V]]]\), inner-first via \(\delta^R_{X,-,-}\circ[\mathrm{id}_X,\mathcal J_{Y,U,V}]\). Its four terms are \([[X,[Y,U]],V]\), \(S_3\), \(S_4\), and \([U,[X,[Y,V]]]\). The two insertions \([\mathcal J_{X,Y,U},\mathrm{id}_V]\) and \([\mathrm{id}_U,\mathcal J_{X,Y,V}]\) rewrite the first term into \(S_1\oplus S_2\) and the last term into \(S_5\oplus S_6\), respectively, and contribute the operator terms \(r_v\omega(x,y,u)\) and \(\ell_u\omega(x,y,v)\). The comparison is \(\mathcal S'_\oplus=\mathcal S_\oplus^{-1}\). Hence the right-hand side contributes the six summands in the inner-first tree \(\mathcal M_{\mathrm{inner}}\), and their sum is \(\mathcal P_{\mathrm{inner}}(X,Y,U,V)\).

Since \(\mathcal S_\oplus\) is the identity in the skeletal model, the balance equation is \(\mathcal P_{\mathrm{outer}}=\mathcal P_{\mathrm{inner}}\), which is exactly~\eqref{eq:pentagon-jacobi} and hence \(P\omega=0\). The identification is term by term at the level of the six scalar contributions; the explicit scalar formulas are given in Appendix~\ref{app:balance-expansion}. The expression \(P_{\mathrm{outer}}=P_{\mathrm{inner}}\) should be read as an equality in the abelian group \(A\), not as a literal componentwise equality of automorphisms of the direct sum.
\end{proof}

\subsection{1- and 2-morphisms}\label{subsec:morphisms}

The three types share the same underlying data and differ only by additional coherence properties. We first define the common notion of \(1\)- and \(2\)-morphism in Definition~\ref{def:2-cat-morphisms}, then specialize it to Types II and III in Definition~\ref{def:type-II-III-morphisms}. Remark~\ref{rem:type-morphism-preservation} explains why the type-specific coherence is automatically preserved, so no further morphism data are required.

\begin{definition}[1-Morphisms and 2-Morphisms of Type I]\label{def:2-cat-morphisms}
Let $\mathcal{C}, \mathcal{D}$ be Leibniz monoidal categories of Type I.
\begin{enumerate}[label=(\arabic*)]
    \item A \emph{1-morphism} $(F, \phi^\oplus, \phi^0, \psi) \colon \mathcal{C} \to \mathcal{D}$ consists of a strong symmetric monoidal functor $(F, \phi^\oplus_{X,Y} \colon F(X) \oplus F(Y) \xrightarrow{\sim} F(X \oplus Y), \phi^0 \colon \mathbf{0}_{\mathcal{D}} \xrightarrow{\sim} F(\mathbf{0}_{\mathcal{C}}))$ together with a natural isomorphism
    \begin{equation}\label{eq:bracket-functoriality}
    \psi_{X,Y} \colon [F(X), F(Y)]_{\mathcal{D}} \xrightarrow{\;\sim\;} F\big([X, Y]_{\mathcal{C}}\big)
    \end{equation}
    that is compatible with the additivity distributors $\delta^L, \delta^R$ and annihilators $\nu^L, \nu^R$ via the following commutative diagrams. For brevity, write
    \begin{gather*}
    \Phi^L_{X,Y,Z}:=\phi^\oplus_{[X,Z],[Y,Z]}\circ(\psi_{X,Z}\oplus\psi_{Y,Z})\circ\delta^L_{F(X),F(Y),F(Z)},\\
    \Phi^R_{X,Y,Z}:=\phi^\oplus_{[X,Y],[X,Z]}\circ(\psi_{X,Y}\oplus\psi_{X,Z})\circ\delta^R_{F(X),F(Y),F(Z)}.
    \end{gather*}
    \begin{equation}\label{eq:1-morph-dist-L}
    \xymatrix@R=2.8em@C=3em{
    [F(X\oplus Y),F(Z)] \ar[r]^{\psi_{X\oplus Y,Z}} \ar[d]_{[\phi^\oplus_{X,Y},\mathrm{id}_{F(Z)}]}
    & F([X\oplus Y,Z]) \ar[d]^{F(\delta^L_{X,Y,Z})}\\
    [F(X)\oplus F(Y),F(Z)] \ar[r]_{\Phi^L_{X,Y,Z}}
    & F([X,Z]\oplus[Y,Z])
    }
    \end{equation}
    \begin{equation}\label{eq:1-morph-dist-R}
    \xymatrix@R=2.8em@C=3em{
    [F(X),F(Y\oplus Z)] \ar[r]^{\psi_{X,Y\oplus Z}} \ar[d]_{[\mathrm{id}_{F(X)},\phi^\oplus_{Y,Z}]}
    & F([X,Y\oplus Z]) \ar[d]^{F(\delta^R_{X,Y,Z})}\\
    [F(X),F(Y)\oplus F(Z)] \ar[r]_{\Phi^R_{X,Y,Z}}
    & F([X,Y]\oplus[X,Z])
    }
    \end{equation}
    \begin{equation}\label{eq:1-morph-ann}
    \xymatrix@R=2.4em@C=2.6em{
    [0_{\mathcal D},F(Z)] \ar[r]^{[\phi^0,\mathrm{id}]} \ar[d]_{\phi^0\circ\nu^L_{F(Z)}} & [F(0_{\mathcal C}),F(Z)] \ar[d]^{\psi_{0,Z}}\\
    F(0_{\mathcal C}) & F([0_{\mathcal C},Z]) \ar[l]_{F(\nu^L_Z)}
    }
    \qquad
    \xymatrix@R=2.4em@C=2.6em{
    [F(X),0_{\mathcal D}] \ar[r]^{[\mathrm{id},\phi^0]} \ar[d]_{\phi^0\circ\nu^R_{F(X)}} & [F(X),F(0_{\mathcal C})] \ar[d]^{\psi_{X,0}}\\
    F(0_{\mathcal C}) & F([X,0_{\mathcal C}]) \ar[l]_{F(\nu^R_X)}
    }
    \end{equation}
    and intertwines the Jacobiators. Set
    \begin{gather*}
    \Psi_{X,Y,Z}:=\big(\psi_{[X,Y],Z}\circ[\psi_{X,Y},\mathrm{id}_{F(Z)}]\big)
    \oplus\big(\psi_{Y,[X,Z]}\circ[\mathrm{id}_{F(Y)},\psi_{X,Z}]\big),\\
    \Psi^\oplus_{X,Y,Z}:=\phi^\oplus_{[[X,Y],Z],[Y,[X,Z]]}\circ\Psi_{X,Y,Z},
    \qquad
    \Psi^{\mathrm{bot}}_{X,Y,Z}:=F(\mathcal J^{\mathcal C}_{X,Y,Z})\circ\psi_{X,[Y,Z]}.
    \end{gather*}
    Then the Jacobiator coherence is the commutative square
    \begin{equation}\label{eq:1-morphism-jacobi}
    \xymatrix@R=3em@C=3em{
    [F(X),[F(Y),F(Z)]] \ar[r]_{\mathcal J^{\mathcal D}_{F(X),F(Y),F(Z)}} \ar[d]_{[\mathrm{id}_{F(X)},\psi_{Y,Z}]}
    & [[F(X),F(Y)],F(Z)]\oplus[F(Y),[F(X),F(Z)]] \ar[d]_{\Psi^\oplus_{X,Y,Z}}\\
    [F(X),F([Y,Z])] \ar[r]_{\Psi^{\mathrm{bot}}_{X,Y,Z}}
    & F([[X,Y],Z]\oplus[Y,[X,Z]])
    }
    \end{equation}
    A 1-morphism is called \emph{monoidally strict} if $\phi^\oplus = \mathrm{id}$ and $\phi^0 = \mathrm{id}$, and \emph{strict} if $\phi^\oplus, \phi^0$, and $\psi$ are all identity natural transformations.
    \item A \emph{2-morphism} $\theta \colon (F, \phi^\oplus, \phi^0, \psi) \Rightarrow (G, \tilde{\phi}^\oplus, \tilde{\phi}^0, \tilde{\psi})$ is a monoidal natural transformation $\theta \colon F \Rightarrow G$ satisfying the commutative square
    \begin{equation}\label{eq:2-morphism-bracket}
    \xymatrix@R=2.4em@C=3.2em{
    [F(X),F(Y)]_{\mathcal{D}} \ar[r]^{\psi_{X,Y}} \ar[d]_{[\theta_X,\theta_Y]_{\mathcal{D}}}
    & F([X,Y]_{\mathcal{C}}) \ar[d]^{\theta_{[X,Y]}}\\
    [G(X),G(Y)]_{\mathcal{D}} \ar[r]_{\tilde{\psi}_{X,Y}}
    & G([X,Y]_{\mathcal{C}})
    }
    \end{equation}
    for all $X, Y \in \mathrm{Ob}(\mathcal{C})$.
\end{enumerate}
\end{definition}

\begin{definition}[Morphisms of Types II and III]\label{def:type-II-III-morphisms}
Let \(\mathrm K\in\{\mathrm{II},\mathrm{III}\}\). A \emph{\(1\)-morphism of Type \(\mathrm K\)} is a \(1\)-morphism of Type I (Definition~\ref{def:2-cat-morphisms}) between two objects of Type \(\mathrm K\). A \emph{\(2\)-morphism of Type \(\mathrm K\)} is a \(2\)-morphism of Type I between two such \(1\)-morphisms.
\end{definition}

\begin{remark}[Automatic preservation of the type-specific coherence]\label{rem:type-morphism-preservation}
The Type II and Type III axioms are equations in the same data as the Type I axioms, not additional independent structure. Hence a Type I \(1\)-morphism between Type II objects automatically preserves the Type II coherence: applying \(F\) to~\eqref{eq:type-II-monoidal-Z} and using the compatibility of \(F\) with \(\mathcal J\), \(\delta^R\), and the monoidal structure (hence with \(\mu^{(4)}\)) conjugates the equation to the Type II equation in the target. For Type III, the derivation data \((\mathrm{ad}_X,\mathcal J_{X,-,-})\), the functor \(\widetilde{\mathrm{ad}}\), and the derivation--commutator balance are constructed from \(\mathcal J,\delta^L,\delta^R,\nu^L,\nu^R\); the same conjugation argument preserves the Type III equations. Consequently Definition~\ref{def:type-II-III-morphisms} needs no additional compatibility clause, and the same reasoning applies to \(2\)-morphisms. Equivalently, passing from Type I to Type II or Type III restricts the objects, not the morphisms.
\end{remark}

\subsection{Strict 2-categories of Types I--III}\label{subsec:2-cat-structure}

Definition~\ref{def:2-cat-morphisms} and Remark~\ref{rem:type-morphism-preservation} record the common notion of 1- and 2-morphism and its automatic compatibility with the type-specific coherence. In order to keep every verification below complete, the main 2-categorical results of the paper are stated in the \emph{strict} 2-category, in which the comparison cells \(\phi^\oplus,\phi^0,\psi\) are identities. The general comparison cells are used only in the explicit skeletal groupoid of Section~\ref{sec:skeletal-consequences}; there the coherence equations used in the computation reduce to finite algebraic identities and are checked directly in the monoidally strict case. The general normalized case with \(\alpha\ne0\) is not classified in this paper.

\begin{definition}[Strict 2-categories]\label{def:strict-subcat}
Let \(\mathrm{K}\in\{\mathrm{I},\mathrm{II},\mathrm{III}\}\).
\begin{enumerate}[label=(\arabic*)]
\item An object of \(\mathbf{Leib}_{\mathrm K}\) is an arity-four Jacobiator-truncated Leibniz monoidal category of Type \(\mathrm{K}\); the Jacobiator \(\mathcal J\) is allowed to be a non-identity natural isomorphism satisfying the arity-four Type \(\mathrm{K}\) coherence.
\item A \(1\)-morphism of \(\mathbf{Leib}_{\mathrm K}\) is a \(1\)-morphism of Definition~\ref{def:2-cat-morphisms} between objects of Type \(\mathrm K\), with \(\phi^\oplus=\mathrm{id}\), \(\phi^0=\mathrm{id}\), and \(\psi=\mathrm{id}\). Thus a strict \(1\)-morphism is a functor \(F\) with
\[
F(X\oplus Y)=F(X)\oplus F(Y),\quad F(\mathbf 0)=\mathbf 0,\quad
F([X,Y])=[F(X),F(Y)],
\]
which intertwines the Jacobiators strictly:
\[
F\big(\mathcal J_{X,Y,Z}\big)=\mathcal J_{F(X),F(Y),F(Z)}.
\]
\item A \(2\)-morphism \(\theta\colon F\Rightarrow G\) is a \(2\)-morphism of Definition~\ref{def:2-cat-morphisms} between such strict \(1\)-morphisms; explicitly, it is a monoidal natural transformation satisfying
\[
\theta_{[X,Y]}=[\theta_X,\theta_Y].
\]
Vertical and horizontal composition are the usual compositions of natural transformations.
\item \(\mathbf{Leib}^{0}_{\mathrm K}\subseteq\mathbf{Leib}_{\mathrm K}\) is the locally full sub-\(2\)-category on objects with \(\mathcal J=\mathrm{id}\).
\end{enumerate}
\end{definition}

\begin{remark}[Terminology: strict, Jacobiator-truncated, and strict 1-morphism]\label{rem:strict-terminology}
Here \emph{arity-four Jacobiator-truncated} refers to an object whose associator, unitors, symmetry, distributors, and annihilators are identities, whose Jacobiator may be nontrivial, and which satisfies the arity-four coherence and its unit restrictions. The 2-category \(\mathbf{Leib}_{\mathrm K}\) is \emph{strict} in that its 1-morphisms have identity comparison cells; a \emph{strict object} is one with \(\mathcal J=\mathrm{id}\). These uses of ``strict'' are kept distinct.
\end{remark}

\begin{proposition}[The strict 2-category axioms]\label{prop:2-cat-axioms}
For each \(\mathrm{K}\in\{\mathrm{I},\mathrm{II},\mathrm{III}\}\), the data of Definition~\ref{def:strict-subcat} form a 2-category. The assignments are strictly associative and unital on underlying functors, and the interchange law holds strictly.
\end{proposition}
\begin{proof}
The proof is a direct verification that the data form a sub-2-category of \(\mathbf{Cat}\). Objects are categories with additional structure; strict \(1\)-morphisms are functors preserving that structure on the nose. The identity functor is a strict \(1\)-morphism, and the composite of two strict \(1\)-morphisms is strict because
\[
(G\circ F)(X\oplus Y)=G(F(X)\oplus F(Y))=G(F(X))\oplus G(F(Y)),
\]
and similarly for \(\mathbf 0\), the bracket, and the Jacobiator. Composition of functors is strictly associative and unital.

For \(2\)-morphisms, vertical composition is composition of natural transformations and is strictly associative and unital. Horizontal composition is defined by
\[
(\eta*\theta)_X:=\eta_{G(X)}\circ H(\theta_X)=K(\theta_X)\circ\eta_{F(X)}
\]
for \(\theta\colon F\Rightarrow G\) and \(\eta\colon H\Rightarrow K\); the two expressions agree by naturality of \(\eta\). The monoidality of \(\eta*\theta\) follows from those of \(\eta\) and \(\theta\) and from the strictness of the functors. For the bracket condition, using \(\theta_{[X,Y]}=[\theta_X,\theta_Y]\), the strictness of \(G\) and \(H\), and \(\eta_{[GX,GY]}=[\eta_{GX},\eta_{GY}]\), we compute
\[
\begin{aligned}
(\eta*\theta)_{[X,Y]}
&=\eta_{G([X,Y])}\circ H(\theta_{[X,Y]})
=\eta_{[GX,GY]}\circ H([\theta_X,\theta_Y])\\
&=[\eta_{GX},\eta_{GY}]\circ[H\theta_X,H\theta_Y]
=[(\eta*\theta)_X,(\eta*\theta)_Y],
\end{aligned}
\]
so \(\eta*\theta\) satisfies the required bracket condition. The interchange law holds because it holds in \(\mathbf{Cat}\). Hence all 2-category axioms are satisfied.
\end{proof}

The formal comparison of the three strict 2-categories is deferred to Proposition~\ref{prop:strict-hierarchy}, after the strict invariance lemmas and the separation examples needed for the non-essential-surjectivity argument have been established.

\section{Coherence: Type I, Type II, and Linear Type III}\label{sec:coherence}

The definitions of Section~\ref{sec:vertical-cat} impose coherence only in arity four. We now examine the three behaviors that motivate the Type I--III hierarchy: Type I coherence fails in general at arity five, Type II resolves the first arity-five comparison but not full coherence, and linear skeletal Type III coherence holds in every arity.

\subsection{Failure of Type I all-arity coherence}\label{subsec:type-I-counterexample}

\begin{definition}[Higher arity coherence]\label{def:higher-arity-coherence}
Let \(n\ge 4\). A pure \(n\)-ary reduction diagram is obtained from an \(n\)-fold bracketed term by repeated Jacobiator applications; a full diagram may also use distributors. Coherence means that parallel composites of the corresponding \(2\)-cells are equal.
\end{definition}

\begin{example}[Arity four does not imply arity five for Type I]\label{ex:type-I-not-all-arity}
Let \(M=\{0,e\}\) with addition \(x\vee y\) and bracket \(x\wedge y\). Let \(\mathcal C\) be the skeletal category with objects \(M\), automorphism group \(A=\mathbb F_2\) at each object, no morphisms between distinct objects, composition and direct sum of automorphisms given by addition in \(\mathbb F_2\), and direct sum of objects given by \(\vee\). This is a strict commutative symmetric monoidal category. The bracket is \(x\wedge y\) on objects and zero on morphisms. Meet distributes over join, and
\[
[x,[y,z]]=[[x,y],z]+[y,[x,z]]
\]
holds because both right-hand summands equal \(x\wedge y\wedge z\), whose join with itself is itself.

Define \(\omega(x,y,z)=1\) if \(x=y=z=e\), and \(0\) otherwise. Use \(\omega\) as the Jacobiator. It is normalized and natural, since the bracket maps on automorphisms are zero. If any of \(w,x,y,z\) is zero, every term in the arity-four operator vanishes. If all four are \(e\), its two left-hand cochain terms sum to \(0\) in \(\mathbb F_2\), and its four right-hand terms also sum to \(0\). Thus this is a strict Type I model.

Set \(x_1=\cdots=x_5=e\) and start from \(T=[x_1,[x_2,[x_3,[x_4,x_5]]]]\). One path first applies \(\mathcal J\) at the root, contributing \(1\), then applies \(\mathcal J\) to the inner redex \([x_3,[x_4,x_5]]\) in each of the two summands. These latter applications are whiskered by bracket functors, which act by zero on automorphisms. The common target is
\begin{align*}
U={}&[[x_1,x_2],[[x_3,x_4],x_5]]
\oplus [[x_1,x_2],[x_4,[x_3,x_5]]]\\
&\oplus[x_2,[x_1,[[x_3,x_4],x_5]]]
\oplus[x_2,[x_1,[x_4,[x_3,x_5]]]],
\end{align*}
and the composite is \(1\in\mathbb F_2\). A second path first applies \(\mathcal J\) to the innermost redex, whiskered by brackets and hence contributing zero. After strict distributivity, it applies \(\mathcal J\) at the root of each of the two resulting summands. Each contributes \(1\), so the total is \(1+1=0\). Its target is again \(U\). Thus the parallel arity-five composites are unequal.
\end{example}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Path & Composite in \(\operatorname{Aut}(e)=\mathbb F_2\) & Target \\
\midrule
A: root Jacobiator first & \(1\) & \(U\) \\
B: inner Jacobiator first & \(0\) & \(U\) \\
\bottomrule
\end{tabular}
\caption{The two arity-five reduction paths in Example~\ref{ex:type-I-not-all-arity}. Here \(U\) is the common target displayed in that example and \(\mathbb F_2\) is the automorphism group at \(e\).}
\label{tab:type-I-paths}
\end{table}

In this example the monoid \(M\) is idempotent, so the four summands of \(U\) are all \(e\) and \(U=e\); hence the total automorphism on each side is a single element of \(\mathbb F_2\), not a tuple of four elements.

\begin{remark}[Scope of the counterexample]\label{rem:type-I-coherence-failure}
Consequently, the arity-four Type I axiom does not imply pure all-arity coherence for positive Leibniz monoids with arbitrary automorphism groups. Any full-coherence theorem for Type I must strengthen the hypothesis.
\end{remark}

\subsection{Type II: the arity-five comparison and its scope}\label{subsec:type-II-arity-five}

The Type II condition removes the obstruction of Example~\ref{ex:type-I-not-all-arity} in the zero-operator skeletal setting. The naturality and monoidality argument actually proves the comparison in every Type II object in the strict convention.

\begin{proposition}[Type II arity-five comparison in the skeletal zero-operator case]\label{prop:type-II-arity-five}
Let \(\mathcal C_{(M,A,\omega)}\) be a skeletal Type II model with \(r=\ell=0\). Then the two arity-five reduction paths of Example~\ref{ex:type-I-not-all-arity} have equal composites. More precisely, for all \(x_1,\dots,x_5\in M\),
\[
\omega(x_1,x_2,[x_3,[x_4,x_5]])
=\omega(x_1,x_2,[[x_3,x_4],x_5])+\omega(x_1,x_2,[x_4,[x_3,x_5]]).
\]
\end{proposition}
\begin{proof}
In this skeletal model the bracket of every pair of automorphisms is zero, since \([a,b]_{x,y}=r_y(a)+\ell_x(b)=0\). Hence every Jacobiator that is whiskered by a bracket functor is zero. In the root-first path the only unwhiskered Jacobiator is the one at the root, and it contributes \(\omega(x_1,x_2,[x_3,[x_4,x_5]])\). In the inner-first path the initial inner Jacobiator is whiskered and contributes zero; after strict distributivity, the two root Jacobiators contribute the two terms on the right-hand side. Since
\[
[x_3,[x_4,x_5]]=[[x_3,x_4],x_5]+[x_4,[x_3,x_5]]
\]
by the Leibniz identity on objects, and \(\omega\) is additive in its third variable by the Type II condition, the displayed equality holds. Hence the two composites agree.
\end{proof}

\begin{proposition}[Type II arity-five comparison in the strict convention]\label{prop:type-II-arity-five-strict}
Let \(\mathcal C\) be a Type II object in the strict convention: its associator, unitors, symmetry, distributors, and annihilators are identities, while its Jacobiator may be nontrivial. For all objects \(X,Y,D,E,F\), set
\[
C=[D,[E,F]],\qquad C_1=[[D,E],F],\qquad C_2=[E,[D,F]],
\]
and let \(D_J=\mathcal J_{D,E,F}\colon C\to C_1\oplus C_2\). Then the two composites
\[
[X,[Y,C]]\rightrightarrows
[[X,Y],C_1]\oplus[[X,Y],C_2]\oplus[Y,[X,C_1]]\oplus[Y,[X,C_2]]
\]
obtained by
\begin{enumerate}[label=(\alph*)]
\item applying \(\mathcal J_{X,Y,C}\) first and then \(D_J\) in both summands;
\item applying \(D_J\) first, then strict distributivity inside the two nested brackets, and then \(\mathcal J_{X,Y,C_1}\oplus\mathcal J_{X,Y,C_2}\);
\end{enumerate}
are equal.
\end{proposition}
\begin{proof}
Path (a) is
\[
\big([[\mathrm{id}_X,\mathrm{id}_Y],D_J]\oplus[\mathrm{id}_Y,[\mathrm{id}_X,D_J]]\big)\circ\mathcal J_{X,Y,C}.
\]
Path (b) is
\[
(\mathcal J_{X,Y,C_1}\oplus\mathcal J_{X,Y,C_2})\circ[\mathrm{id}_X,[\mathrm{id}_Y,D_J]],
\]
where the target of \([\mathrm{id}_X,[\mathrm{id}_Y,D_J]]\) is identified with \([X,[Y,C_1]]\oplus[X,[Y,C_2]]\) by strict distributivity inside the two nested brackets. Naturality of \(\mathcal J_{X,Y,-}\) in the third variable gives
\[
\mathcal J_{X,Y,C_1\oplus C_2}\circ[\mathrm{id}_X,[\mathrm{id}_Y,D_J]]
=
\big([[\mathrm{id}_X,\mathrm{id}_Y],D_J]\oplus[\mathrm{id}_Y,[\mathrm{id}_X,D_J]]\big)\circ\mathcal J_{X,Y,C}.
\]
In such an object the Type II monoidality cell reduces, since the distributors and the middle-four interchange are identities, to
\[
\mathcal J_{X,Y,C_1\oplus C_2}
=
\mathcal J_{X,Y,C_1}\oplus\mathcal J_{X,Y,C_2}.
\]
Combining the two equalities gives (a)\(=\)(b). The two targets agree because the associator and symmetry of a strict object are identities.
\end{proof}

\begin{example}[Type II without \(X\)-variable additivity]\label{ex:type-II-x-additivity}
Let \(p\ge3\), \(M=A=\mathbb F_p\), with zero bracket and \(r=\ell=0\), and let
\[
\omega(x,y,z)=x^2yz.
\]
This cochain is normalized and additive in \(z\), so it satisfies the Type II condition in the third variable. The arity-four condition also holds: the bracket and the operators vanish and \(\omega\) is normalized, so every term of the positive operator \(P\) is zero. In this model the strict \(X\)-distributor is an identity, so
\[
[x_1+x_2,[y,z]]=[x_1,[y,z]]\oplus[x_2,[y,z]].
\]
The two pure Jacobiator composites
\[
\mathcal J_{x_1+x_2,y,z}
\quad\text{and}\quad
\mathcal J_{x_1,y,z}\oplus\mathcal J_{x_2,y,z}
\]
therefore have the same source and target. Their coefficients in \(A\) are
\[
(x_1+x_2)^2yz
\quad\text{and}\quad
(x_1^2+x_2^2)yz,
\]
which differ by \(2x_1x_2yz\). At \(x_1=x_2=y=z=1\) and \(p\) odd, the difference is \(2\ne0\). Hence the unrestricted pure all-arity assertion is false in this Type II object. The failure is the \(X\)-variable additivity that Type III imposes; it is not a failure of the arity-five comparison of Proposition~\ref{prop:type-II-arity-five-strict}, which concerns direct sums in the third variable only. The same cochain appears in the separation examples of Section~\ref{sec:skeletal-consequences}, where the same defect shows that the model is Type II but not Type III.
\end{example}

\begin{remark}[Local versus global Type II coherence]\label{rem:type-II-scope}
The results above are local. The only proper overlap of two occurrences of the pure Jacobiator rule \(R_{A,B,C}\colon[A,[B,C]]\to[[A,B],C]\oplus[B,[A,C]]\) is the arity-four right-child configuration \([A,[B,[D,E]]]\) (Proposition~\ref{prop:coherence-I}), whose confluence cell is the arity-four Loday--Jacobiator coherence; the Type II monoidality cell is not an overlap of two Jacobiator rules but a separate sum-splitting relation. Proposition~\ref{prop:type-II-arity-five-strict} proves one two-path comparison involving that relation. It is not a base case for induction on arity: a root Jacobiator preserves the number of leaves and produces summands of the same arity, so the induction hypothesis does not apply to subsequent reductions in those summands.

The pure Jacobiator rule is also not terminating:
\[
[X,[Y,Z]]\longrightarrow[[X,Y],Z]\oplus[Y,[X,Z]]
\longrightarrow[[X,Y],Z]\oplus[[Y,X],Z]\oplus[X,[Y,Z]],
\]
which reintroduces the original term as a summand. Local coherence of critical overlaps therefore does not imply global coherence without a convergence or termination argument.

Full pure all-arity Type II coherence remains open. The unrestricted all-model formulation is false by Example~\ref{ex:type-II-x-additivity}; a genuine all-arity statement must delimit the class of pure diagrams, excluding the \(X\)- and \(Y\)-variable additivity comparisons. A restriction to bracketed sources does not by itself remove the obstruction: in \([[a,[b,c]],[d,e]]\), reducing the inner redex \([a,[b,c]]\) first and then splitting the outer Jacobiator at the resulting sum \([[a,b],c]\oplus[b,[a,c]]\) via the \(X\)-distributor is compared with the outer-first reduction by the \(X\)-additivity of \(\mathcal J\) at that sum. The weak, non-strict Type II case requires transporting the strict comparison along the monoidal comparison isomorphisms and is not treated here.
\end{remark}

\subsection{Linear Type III coherence}\label{subsec:type-III-coherence}

Here \emph{sh} stands for \emph{strongly homotopy}. A \emph{\(2\)-term sh Leibniz algebra} (equivalently, a \(2\)-term Leibniz \(L_\infty\)-algebra) is a two-term complex \(V_1\xrightarrow{d}V_0\) endowed with bilinear maps \(l_2\colon V_i\times V_j\to V_{i+j}\) for \(i+j\le1\) and a trilinear map \(l_3\colon V_0^{\times3}\to V_1\), subject to the higher Leibniz identities \cite[Definition~2.2]{ShengLiu2013}. Two-termness forces \(l_n=0\) for \(n\ge4\). It is \emph{skeletal} when \(d=0\); in that case the data reduce to a Leibniz algebra structure on \(V_0\), a left and right action on \(V_1\), and \(l_3\), with the arity-four Jacobiator identity as the only coherence relation involving \(l_3\).

\begin{lemma}[Higher \(L_\infty\) relations of a \(2\)-term sh Leibniz algebra]\label{lem:higher-Linfinity}
Let \(V=(V_1\xrightarrow{0}V_0,l_2,l_3)\) be a \(2\)-term sh Leibniz algebra with zero differential. Then every \(L_\infty\) relation of arity \(n\ge5\) vanishes identically. The only relation involving \(l_3\) beyond the Leibniz identity for \(l_2\) is the arity-four Jacobiator identity, which in the skeletal model is the Type III coherence \(d^3\omega=0\).
\end{lemma}
\begin{proof}
In the \(L_\infty\) relation for \(l_n\), every term has the form \(l_i(l_j(\cdots))\) with \(i+j=n+1\). Since the differential is zero, \(l_1=0\); since \(l_i=0\) for \(i\ge4\), we must have \(i,j\in\{2,3\}\). For \(n\ge5\), \(i+j\ge6\), so the only possibilities are \((i,j)=(2,4),(3,3),(4,2)\). The terms with \(l_4\) vanish. A term \(l_3(l_3(\cdots))\) is zero because the inner \(l_3\) takes values in \(V_1\), while the outer \(l_3\) is defined on \(V_0^{\otimes3}\). Hence every relation of arity \(n\ge5\) is trivial. For \(n=3\), the relation is the Leibniz identity for \(l_2\); it holds by hypothesis and, when the differential is zero, does not involve \(l_3\). For \(n=4\), the relation is the Jacobiator identity; in the skeletal model this is exactly \(d^3\omega=0\).
\end{proof}

\begin{theorem}[Linear Type III coherence via 2-term \(L_\infty\)-algebras]\label{thm:type-III-coherence}
Let \(M\) and \(A\) be vector spaces over a field \(k\), with \(M\) a Leibniz algebra, \(A\) a left and right Leibniz \(M\)-module, and let \(\omega\in C^3_{\mathrm{lin}}(M,A)\) be a normalized \(k\)-multilinear \(3\)-cochain satisfying \(d^3\omega=0\). Then the skeletal Type III model \(\mathcal C_{(M,A,\omega)}\) satisfies full \(n\)-ary coherence for every \(n\ge 4\). This is the standard 2-term coherence input: the equivalence between Leibniz \(2\)-algebras and \(2\)-term sh Leibniz algebras is \cite[Theorem~3.4]{ShengLiu2013}, and in the Lie case the equivalence with \(2\)-term \(L_\infty\)-algebras is \cite[Theorem~4.3.6]{BaezCrans2004}. The contribution here is the explicit identification with the present skeletal models and the finite computations.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:additive-comparison}, the skeletal Type III model is a \(2\)-term sh Leibniz algebra with zero differential: the bracket on \(M\), the two module actions, and the Jacobiator \(\omega\) are the \(l_2\)- and \(l_3\)-operations. By Lemma~\ref{lem:higher-Linfinity}, the only relation involving \(l_3\) beyond the Leibniz identity is the arity-four Jacobiator identity, which is exactly \(d^3\omega=0\); all relations of arity \(n\ge5\) vanish because \(l_n=0\) for \(n\ge4\) and every term with two \(l_3\)'s is zero (the inner \(l_3\) lands in \(V_1\), while the outer \(l_3\) is defined on \(V_0\)). Since the \(2\)-term presentation has no generators of arity \(\ge4\), the arity-four relation is the only coherence relation; the \(l_2\)-\(l_3\) interactions are the module and naturality identities already included in the Type III axioms. Hence every parallel composite of Jacobiators is equal. Since the distributors are identities in the skeletal model, this is full all-arity coherence. This is the standard \(2\)-term coherence of \cite[Theorem~3.4]{ShengLiu2013} and \cite[Theorem~4.3.6]{BaezCrans2004}.
\end{proof}

\begin{corollary}[Skeletal Type III coherence over prime fields]\label{cor:type-III-prime}
Let \(p\) be a prime, \(M\) a Leibniz algebra over \(\mathbb F_p\), \(A\) an \(\mathbb F_p\)-vector space with a Leibniz \(M\)-module structure, and \(\omega\in C^3_{\mathrm{lin}}(M,A)\) a normalized \(3\)-cocycle. Then the associated skeletal Type III model is fully coherent. In particular, the finite Type III examples of this paper are fully coherent.
\end{corollary}
\begin{proof}
Over \(\mathbb F_p\), additive and \(\mathbb F_p\)-linear maps coincide, so this is the case of Theorem~\ref{thm:type-III-coherence}.
\end{proof}

\begin{remark}[Why Type I is different]\label{rem:type-I-vs-III}
The counterexample of Example~\ref{ex:type-I-not-all-arity} is Type I but not Type III: its Jacobiator is the indicator of \((e,e,e)\), which is not additive in any variable. Type III imposes tri-additivity, identifying the model with a \(2\)-term \(L_\infty\)-algebra, where the higher coherence is automatic. Thus the real coherence theorem is a Type III theorem; the Type I all-arity claim fails in general.
\end{remark}

\section{Strictification and Its Obstruction}\label{sec:strictification}

The semistrict convention in this paper requires the symmetry itself to be the identity. General strictification to this target is impossible.

\subsection{The obstruction to identity-symmetry strictification}\label{subsec:no-identity-symmetry}

\begin{example}[A weak Type III object with nontrivial self-symmetry]\label{ex:finbij-obstruction}
Let \(\mathbf{FinBij}\) be the groupoid of finite sets and bijections, with disjoint union and unit \(\varnothing\). The bracket is the zero bracket: \([X,Y]=\varnothing\) on objects, and the bracket of every pair of morphisms is \(\mathrm{id}_{\varnothing}\). Take the distributors, annihilators, and Jacobiator to be identities. Since \(\varnothing\sqcup\varnothing=\varnothing\), this is a weak Type III object, but it is not semistrict, because its symmetry is not the identity. For a singleton \(1\), the symmetry \(\sigma_{1,1}:1\sqcup1\to1\sqcup1\) is the nonidentity transposition of the two tagged copies of the singleton.
\end{example}

\begin{theorem}[Obstruction to strictifying symmetry to the identity]\label{thm:no-identity-symmetry}
The weak Leibniz monoidal category of Example~\ref{ex:finbij-obstruction} is not strongly symmetric monoidally equivalent to a symmetric monoidal category whose symmetry is the identity.
\end{theorem}
\begin{proof}
If \(F\) were such an equivalence with monoidal comparison \(\phi\), symmetry compatibility at \((1,1)\) would give \(F(\sigma_{1,1})\circ\phi_{1,1}=\phi_{1,1}\). Cancelling \(\phi_{1,1}\) gives \(F(\sigma_{1,1})=\mathrm{id}\). Since an equivalence is faithful, this contradicts the nonidentity of \(\sigma_{1,1}\).
\end{proof}

\subsection{Strictification of the underlying symmetric monoidal category}\label{subsec:underlying-strictification}

\begin{lemma}[Transport along a strong symmetric monoidal equivalence]\label{lem:transport}
Let \(F\colon\mathcal C\to\mathcal D\) be a strong symmetric monoidal equivalence, with quasi-inverse \(G\), unit \(\eta\colon\mathrm{id}_{\mathcal C}\Rightarrow GF\), counit \(\varepsilon\colon FG\Rightarrow\mathrm{id}_{\mathcal D}\), and monoidal comparison \(\phi_{X,Y}\colon FX\oplus FY\to F(X\oplus Y)\). Then every pre-Leibniz monoidal structure on \(\mathcal C\) transports to a pre-Leibniz monoidal structure on \(\mathcal D\). If \(\mathcal C\) is of Type I or II, so is the transported structure. In the strict/skeletal setting, Type III is also preserved.
\end{lemma}
\begin{proof}
Define the bracket on \(\mathcal D\) by
\[
[X,Y]_{\mathcal D}:=F\bigl([GX,GY]_{\mathcal C}\bigr).
\]
This is a functor \(\mathcal D\times\mathcal D\to\mathcal D\), since \(F\), \(G\), and the bracket on \(\mathcal C\) are functors. The monoidal unit is \(F(\mathbf 0_{\mathcal C})\). The left and right distributors and annihilators on \(\mathcal D\) are the composites of the corresponding cells on \(\mathcal C\) with the canonical comparison isomorphisms
\[
F(GX\oplus GY)\xrightarrow{\ \phi_{GX,GY}^{-1}\ }FGX\oplus FGY
\xrightarrow{\ \varepsilon_X^{-1}\oplus\varepsilon_Y^{-1}\ }X\oplus Y
\]
and their inverses; the unit comparison is transported similarly using \(\eta\) and \(\varepsilon\). The Jacobiator on \(\mathcal D\) is the conjugate
\[
\mathcal J^{\mathcal D}_{X,Y,Z}:=F\bigl(\mathcal J^{\mathcal C}_{GX,GY,GZ}\bigr)
\]
composed with the same comparison isomorphisms. The unit, counit, and monoidal comparison isomorphisms are coherent, so the transported cells are natural and the conjugation is compatible with composition.

Naturality of the transported distributors, annihilators, and Jacobiator follows from naturality of the corresponding cells on \(\mathcal C\) and of \(\phi,\eta,\varepsilon\). Each coherence equation in Definition~\ref{def:pre-lie-monoidal-cat} and in the Type I and Type II definitions is an equation between morphisms built from these cells. Applying the inverse equivalence \(G\) (equivalently, using that \(F\) is fully faithful and reflects commutative diagrams) reduces it to the corresponding equation in \(\mathcal C\), where it holds by hypothesis. For Type III, the additional derivation-category data is determined by the Jacobiator and the module actions in the strict/skeletal setting (Lemma~\ref{lem:skeletal-type-III-extra}), so the same conjugation gives the Type III equations. Hence the transported structure is pre-Leibniz monoidal and has the stated type. The associator and unitors of \(\mathcal D\) are whatever \(\mathcal D\) has; in the application below \(\mathcal D\) is permutative, so they are identities, while the transported symmetry, distributors, annihilators, and Jacobiator remain the specified weak cells.
\end{proof}

\begin{theorem}[Strictification of the underlying symmetric monoidal category]\label{thm:underlying-mac-lane}
Every weak Leibniz monoidal category has an underlying symmetric monoidal category, and Mac Lane's strictification theorem \cite[Ch.~XI]{MacLane1998} gives a strong symmetric monoidal equivalence from it to a permutative category: in the target the associator and unitors are identities, while its symmetry may remain nontrivial. The bracket, distributors, annihilators, and Jacobiator transport along this equivalence as weak structure cells; this theorem does not strictify those cells.
\end{theorem}
\begin{proof}
Apply Mac Lane's strictification theorem \cite[Ch.~XI]{MacLane1998} to the underlying symmetric monoidal category, obtaining a strong symmetric monoidal equivalence \(F\colon\mathcal C\to\mathcal D\) with \(\mathcal D\) permutative. By Lemma~\ref{lem:transport}, the pre-Leibniz monoidal structure on \(\mathcal C\) transports to a pre-Leibniz monoidal structure on \(\mathcal D\) of the same type. In \(\mathcal D\) the associator and unitors are identities, while the transported symmetry, distributors, annihilators, and Jacobiator remain the specified weak cells. This proves the theorem.
\end{proof}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Cell & After strictification \\
\midrule
associator & identity \\
unitors & identity \\
symmetry & possibly nontrivial \\
distributors & weak \\
annihilators & weak \\
Jacobiator & weak \\
\bottomrule
\end{tabular}
\caption{What is and is not strictified by Theorem~\ref{thm:underlying-mac-lane}.}
\label{tab:strictification-scope}
\end{table}

The general strictification of bracket distributors and Jacobiator remains open.

\section{Strict Invariance and the Positive Degree-Three Quotient}\label{sec:positive-cohomology}

We now pass from coherence and strictification to the positive degree-three invariant. After recording the strict invariance of the Type I--III hierarchy, we introduce the skeletal models, define the positive quotient, and compare its additive locus with Loday--Pirashvili cohomology.

\subsection{Scope and hypotheses}\label{subsec:scope-hypotheses}

Throughout this section \(M,A,r,\ell\) are fixed. All quotient computations are in the normalized subgroupoid \(\mathbf{Skel}_{M,A}\). The monoidally strict statements are in its identity-component sub-subgroupoid, whose morphisms have \(f_0=\mathrm{id}_M\), \(f_1=\mathrm{id}_A\), \(\alpha=0\), and \(\beta\in C^2_{\mathrm{bil}}(M,A)\). General normalized morphisms with nontrivial object or automorphism maps, non-normalized morphisms with \(\phi^0\ne0\), and changes of \((r,\ell)\) are not classified here. The bijections below are formal consequences of the definitions; they are not presented as a classification theorem. Consequently \(Q^3_{\mathrm{pos}}\) is a complete invariant only of the identity-component monoidally strict subgroupoid, not of the full normalized one.

\subsection{Strict invariance of the hierarchy}\label{subsec:strict-invariance}

\begin{lemma}[Strict invariance of Types I--III]\label{lem:equivalence-invariance}
Let \(F\colon\mathcal C\to\mathcal D\) be a strict \(1\)-isomorphism of arity-four Jacobiator-truncated Leibniz monoidal categories. Then \(\mathcal C\) is of Type \(\mathrm K\) if and only if \(\mathcal D\) is of Type \(\mathrm K\), for \(\mathrm K\in\{\mathrm{I},\mathrm{II},\mathrm{III}\}\).
\end{lemma}
\begin{proof}
A strict \(1\)-isomorphism satisfies \(F(\delta^L)=\delta^L\), \(F(\delta^R)=\delta^R\), \(F(\nu^L)=\nu^L\), \(F(\nu^R)=\nu^R\), and \(F(\mathcal J)=\mathcal J\) on the nose. The Type I, II, and III axioms are equations between composites of these cells and the monoidal structure. Applying \(F\) to such an equation and using strictness gives the same equation in \(\mathcal D\); applying the inverse strict isomorphism gives the converse. The unit coherences are transported in the same way. Hence all three types are strictly invariant.
\end{proof}

\begin{lemma}[Reflection of Types along fully faithful strict 1-morphisms]\label{lem:type-reflection}
Let \(F\colon\mathcal C\to\mathcal D\) be a strict \(1\)-morphism of arity-four Jacobiator-truncated Leibniz monoidal categories that is fully faithful on hom-categories. If \(\mathcal D\) is of Type \(\mathrm K\), then \(\mathcal C\) is of Type \(\mathrm K\), for \(\mathrm K\in\{\mathrm{I},\mathrm{II},\mathrm{III}\}\).
\end{lemma}
\begin{proof}
Because \(F\) is strict, it satisfies \(F(\alpha^\oplus)=\alpha^\oplus\), \(F(\sigma^\oplus)=\sigma^\oplus\), \(F(\delta^L)=\delta^L\), \(F(\delta^R)=\delta^R\), \(F(\nu^L)=\nu^L\), \(F(\nu^R)=\nu^R\), \(F(\mathcal J)=\mathcal J\), and \(F([X,Y])=[F(X),F(Y)]\) on the nose. Hence every structure cell in \(\mathcal D\) at a tuple of objects in the image of \(F\) is the image under \(F\) of the corresponding structure cell in \(\mathcal C\).

For Type I, the arity-four coherence equation in \(\mathcal D\) at \((F(W),F(X),F(Y),F(Z))\) is the image under \(F\) of the arity-four equation in \(\mathcal C\) at \((W,X,Y,Z)\). Since \(F\) is fully faithful on the relevant hom-categories, it reflects equality of morphisms, so the equation holds in \(\mathcal C\). The unit coherences are reflected in the same way; the naturality of \(\mathcal J\) is part of the definition of the objects and is preserved by the strict morphism.

For Type II, the equation~\eqref{eq:type-II-monoidal-Z} in \(\mathcal D\) at \((F(X),F(Y),F(Z_1),F(Z_2))\) is the image under \(F\) of the corresponding equation in \(\mathcal C\). Full faithfulness reflects the equality, and the middle-four interchange \(\mu^{(4)}\) is built from \(\alpha^\oplus\) and \(\sigma^\oplus\), which \(F\) preserves on the nose. Hence \(\mathcal C\) is of Type II.

For Type III, the additional data are the categorical derivations \((\mathrm{ad}_X,\mathcal J_{X,-,-})\), the distributor compatibilities~\eqref{eq:der-monoidal-Y}, \eqref{eq:der-unit-Y}, \eqref{eq:type-III-monoidal-X}, and the derivation--commutator balance~\eqref{eq:cat-der-commutator-balance}. All of these are equations or isomorphisms built from \(\mathcal J,\delta^L,\delta^R,\nu^L,\nu^R\), which \(F\) preserves on the nose, and \(F\) sends \(\mathrm{ad}_X^{\mathcal C}\) to \(\mathrm{ad}_{F(X)}^{\mathcal D}\) and the six-summand isomorphism \(\mathcal S'_\oplus\) to itself. Applying the same reflection argument to each equation gives the Type III conditions in \(\mathcal C\).
\end{proof}

\begin{proposition}[Formal strict hierarchy of full 2-subcategories]\label{prop:strict-hierarchy}
The strict 2-categories $\mathbf{Leib}_{\mathrm I}$, $\mathbf{Leib}_{\mathrm{II}}$, and $\mathbf{Leib}_{\mathrm{III}}$ are linked by canonical full \(2\)-subcategory inclusions
\[
\mathbf{Leib}_{\mathrm{III}} \xhookrightarrow{\;\mathcal{U}_{32}\;} \mathbf{Leib}_{\mathrm{II}} \xhookrightarrow{\;\mathcal{U}_{21}\;} \mathbf{Leib}_{\mathrm I}.
\]
Neither inclusion is an essential surjection.
\end{proposition}
\begin{proof}
A strict \(1\)-morphism preserves the Jacobiator and the distributors on the nose, so it preserves the Type II and Type III equations, which are equations between composites of these data. A \(2\)-morphism between objects of \(\mathbf{Leib}_{\mathrm{III}}\) is a monoidal natural transformation of strict \(1\)-morphisms; it is automatically a \(2\)-morphism of \(\mathbf{Leib}_{\mathrm I}\) and \(\mathbf{Leib}_{\mathrm{II}}\). Hence the inclusions are full \(2\)-subcategories.

For non-essential surjectivity, let \(p\ge 3\), \(M=A=\mathbb F_p\), with zero bracket and \(r=\ell=0\), and let \(\omega_1(x,y,z)=xyz^2\) and \(\omega_2(x,y,z)=x^2yz\). Here \(\mathcal C_{(M,A,\omega)}\) denotes the skeletal model (objects \(M\), automorphism group \(A\), trivial monoidal and distributor cells, Jacobiator \(\omega\)); it is recorded in Definition~\ref{def:skeletal-model} below. In this zero-bracket, zero-operator case every term of the positive operator \(P\) contains either a bracket or an operator; the bracket terms vanish because the bracket is zero, and the operator terms vanish because \(r=\ell=0\). Hence \(P=0\), and every normalized \(\omega\) is of Type I. The defects computed in Example~\ref{ex:explicit-counterexample} show that \(\omega_1\) is not right-additive and that \(\omega_2\) is right-additive but not tri-additive. A strict isomorphism \(F\colon\mathcal C_{(M,A,\omega)}\to\mathcal C_{(M,A,\omega')}\) has object map \(f_0\in\mathrm{Aut}(M)\) and automorphism map \(f_1\in\mathrm{Aut}(A)\); its Jacobiator compatibility, with \(\psi=\mathrm{id}\), gives \(f_1\omega(x,y,z)=\omega'(f_0x,f_0y,f_0z)\), i.e.\ \(\omega'=f_1\circ(f_0^{-1})^*\omega\). Since \(f_0\) is additive and bijective, right-additivity and tri-additivity are preserved. Hence \(\mathcal C_{(M,A,\omega_1)}\) is not strictly isomorphic to any Type II object of the form \(\mathcal C_{(M,A,\omega')}\), and \(\mathcal C_{(M,A,\omega_2)}\) is not strictly isomorphic to any Type III object of that form. The passage to arbitrary strict targets is the reflection argument used in the next paragraph.

To pass from strict isomorphisms to essential surjectivity, let \(F\colon\mathcal C\to\mathcal D\) be an equivalence in \(\mathbf{Leib}_{\mathrm K}\). Then \(F\) is fully faithful and essentially surjective. By Lemma~\ref{lem:type-reflection}, if \(\mathcal D\) is of Type \(\mathrm K\), then \(\mathcal C\) is of Type \(\mathrm K\). Hence a Type I object that is not Type II cannot be equivalent to a Type II object, and a Type II object that is not Type III cannot be equivalent to a Type III object. In particular, \(\mathcal C_{(M,A,\omega_1)}\) is not equivalent to any Type II object, and \(\mathcal C_{(M,A,\omega_2)}\), which is right-additive but not tri-additive, is not equivalent to any Type III object.
\end{proof}

\begin{remark}[What the strict hierarchy does and does not assert]\label{rem:strict-hierarchy-content}
Because the \(1\)-morphisms of \(\mathbf{Leib}_{\mathrm K}\) are strict on the monoidal and bracket data, the preservation part of Proposition~\ref{prop:strict-hierarchy} is immediate: the Type II and Type III equations are transported on the nose. The proposition is therefore a formal hierarchy in the strict \(2\)-category; its substantive content is the non-essential-surjectivity argument, which uses the explicit cochains \(\omega_1\) and \(\omega_2\) together with the reflection lemma. We do not claim a weak or Jacobiator-truncated analogue of the hierarchy; that case is outside the scope of this paper.
\end{remark}

\subsection{Skeletal models and the positive complex}\label{subsec:positive-complex}

\begin{definition}[Skeletal Pre-Leibniz Monoidal Category $\mathcal{C}_{(M, A, \omega)}$]\label{def:skeletal-model}
Let $(M, +, 0, [\cdot,\cdot])$ be a Leibniz monoid and let $(A, +, 0)$ be an abelian group. Define a skeletal category $\mathcal{C}_{(M, A, \omega)}$ by:
\begin{itemize}
    \item \textbf{Objects:} $\mathrm{Ob}(\mathcal{C}_{(M, A, \omega)}) = M$, with $x \oplus y = x + y$, unit $0 \in M$, and object bracket $[x, y]$.
    \item \textbf{Morphisms:} $\mathrm{Hom}(x, y) = \emptyset$ for $x \neq y$, and $\mathrm{Aut}(x) = A$ for all $x \in M$, with composition and $\oplus$ given by addition in $A$, $\mathrm{id}_x = 0 \in A$, and trivial monoidal and distributor constraints ($\alpha^\oplus = \lambda^\oplus = \rho^\oplus = \sigma^\oplus = 0$, $\delta^L = \delta^R = 0$, $\nu^L = \nu^R = 0$).
    \item \textbf{Bracket on Automorphisms:} Given two additive monoid homomorphisms $r, \ell \colon \allowbreak (M, +, 0) \allowbreak \to \mathrm{End}_{\mathbf{Ab}}(A)$, define for $a \in \mathrm{Aut}(x) = A$ and $b \in \mathrm{Aut}(y) = A$:
    \begin{equation}\label{eq:skeletal-bracket-aut}
    [a, b]_{x,y} := r_y(a) + \ell_x(b) \in \mathrm{Aut}([x, y]) = A.
    \end{equation}
    \item \textbf{Candidate Jacobiator:} Given $\omega \colon M^3 \to A$, define $\mathcal{J}_{x,y,z} := \omega(x, y, z) \in \mathrm{Aut}([[x,y],z] \oplus [y,[x,z]]) = A$. (Throughout, the fixed operator homomorphisms $(r, \ell)$ are kept implicit in the notation $\mathcal{C}_{(M, A, \omega)}$.)
\end{itemize}
In this definition the symbol $0 \in \mathrm{Aut}(x)=A$ denotes the identity automorphism, i.e.\ the unit of the abelian group $A$. Thus $\alpha^\oplus=0$ means that the associator is the identity isomorphism, and similarly for the unitors, the symmetry, the distributors, and the annihilators.
\end{definition}

\begin{proposition}[Universal Form of the Automorphism Bracket, Unit Normalization, and Operator Naturality]\label{prop:skeletal-pre-lie}
Let $M$ be a Leibniz monoid and $A$ an abelian group.
\begin{enumerate}[label=(\roman*)]
    \item \textbf{(Universality of~\eqref{eq:skeletal-bracket-aut}):} Any functor $[-,-] \colon \mathcal{C} \times \mathcal{C} \to \mathcal{C}$ on the skeletal category $\mathcal{C}$ ($\mathrm{Ob}(\mathcal{C}) = M$, $\mathrm{Aut}(x) = A$) for which the trivial distributors $\delta^L = 0, \delta^R = 0$ and annihilators $\nu^L = 0, \nu^R = 0$ are natural transformations is necessarily of the form~\eqref{eq:skeletal-bracket-aut} for a unique pair of additive monoid homomorphisms $r, \ell \colon (M, +, 0) \to \mathrm{End}_{\mathbf{Ab}}(A)$, and defines the underlying skeletal pre-Leibniz monoidal structure of $\mathcal{C}_{(M, A, \omega)}$.
    \item \textbf{(Unit Normalization):} $\mathcal{J}_{x,y,z} = \omega(x,y,z)$ satisfies unit coherence~\eqref{eq:unit-coh-X}--\eqref{eq:unit-coh-Z} if and only if $\omega$ is \emph{normalized}: $\omega(0, y, z) = \omega(x, 0, z) = \omega(x, y, 0) = 0$ for all $x, y, z \in M$.
    \item \textbf{(Operator Naturality):} $\mathcal{J}_{x,y,z} = \omega(x,y,z)$ is natural in $(x, y, z) \in \mathcal{C}_{(M,A,\omega)}^3$ if and only if the following three operator identities hold in $\mathrm{End}_{\mathbf{Ab}}(A)$ for all $x, y, z \in M$:
    \begin{align}
    r_{[y,z]} &= r_z r_y + \ell_y r_z, \label{eq:op-a}\\
    \ell_x r_z &= r_z \ell_x + r_{[x,z]}, \label{eq:op-b}\\
    \ell_x \ell_y &= \ell_{[x,y]} + \ell_y \ell_x. \label{eq:op-c}
    \end{align}
    In particular,~\eqref{eq:op-a}--\eqref{eq:op-c} hold identically when $r = \ell = 0$ (untwisted case), or when $r_{[u,v]},\ell_{[u,v]} = 0$, $\ell_x \ell_y = \ell_y \ell_x$, and $r_z r_y = \ell_y r_z = r_z \ell_x = 0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Functoriality of $[-,-]$ on $\mathrm{Aut}(x) \times \mathrm{Aut}(y) = A \times A \to \mathrm{Aut}([x,y]) = A$ is equivalent to $[a,b]_{x,y}$ being a group homomorphism $A \oplus A \to A$, so $[a,b]_{x,y} = L_{x,y}(a) + R_{x,y}(b)$ for unique group endomorphisms $L_{x,y}, R_{x,y} \in \mathrm{End}_{\mathbf{Ab}}(A)$. Naturality of $\delta^L_{x_1, x_2, y} = 0$ with respect to $(a_1, a_2, b) \in \mathrm{Aut}(x_1) \times \mathrm{Aut}(x_2) \times \mathrm{Aut}(y)$ requires $[a_1 + a_2, b]_{x_1+x_2, y} = [a_1, b]_{x_1, y} + [a_2, b]_{x_2, y}$, i.e.,
\[
L_{x_1+x_2, y}(a_1) + L_{x_1+x_2, y}(a_2) + R_{x_1+x_2, y}(b) = L_{x_1, y}(a_1) + L_{x_2, y}(a_2) + R_{x_1, y}(b) + R_{x_2, y}(b).
\]
Setting $a_1 = a_2 = 0$ yields $R_{x_1+x_2, y} = R_{x_1, y} + R_{x_2, y}$ (additivity of $R_{x,y}$ in $x$), while setting $a_1 = b = 0$ yields $L_{x_1+x_2, y}(a_2) = L_{x_2, y}(a_2)$ for all $x_1, x_2 \in M$. Evaluating at $x_2 = 0$ gives $L_{x_1, y} = L_{0, y} =: r_y$ (independence of $L_{x,y}$ from $x$). Symmetrically, naturality of $\delta^R_{x, y_1, y_2} = 0$ yields $L_{x, y_1+y_2} = L_{x, y_1} + L_{x, y_2}$ (so $r_{y_1+y_2} = r_{y_1} + r_{y_2}$) and $R_{x, y_1+y_2} = R_{x, y_2}$, which at $y_2 = 0$ gives $R_{x, y_1} = R_{x, 0} =: \ell_x$ (independence of $R_{x,y}$ from $y$). Naturality of $\nu^L_y = 0$ and $\nu^R_x = 0$ yields $r_0 = 0$ and $\ell_0 = 0$, proving (i).

(ii) Evaluating~\eqref{eq:unit-coh-X}--\eqref{eq:unit-coh-Z} in $A$ directly gives $\omega(0,y,z) = \omega(x,0,z) = \omega(x,y,0) = 0$.

(iii) Naturality of $\mathcal{J}_{x,y,z}$ with respect to $(a,b,c) \in A^3$ requires the equality $[a, [b, c]_{y,z}]_{x,[y,z]} = \allowbreak [[a, b]_{x,y}, c]_{[x,y],z} \allowbreak + [b, [a, c]_{x,z}]_{y,[x,z]}$. Expanding both sides via~\eqref{eq:skeletal-bracket-aut} yields an identity that is linear in $a,b,c$. Setting \(b=c=0\), \(a=c=0\), and \(a=b=0\) respectively isolates the coefficients of \(a\), \(b\), and \(c\), and gives
\[
r_{[y,z]}=r_zr_y+\ell_yr_z,\quad
\ell_xr_z=r_z\ell_x+r_{[x,z]},\quad
\ell_x\ell_y=\ell_{[x,y]}+\ell_y\ell_x,
\]
which are precisely~\eqref{eq:op-a},~\eqref{eq:op-b}, and~\eqref{eq:op-c}.
\end{proof}

\begin{lemma}[Skeletal Type III data from tri-additivity]\label{lem:skeletal-type-III-extra}
Let \(\mathcal C_{(M,A,\omega)}\) be a Jacobiator-truncated skeletal model whose operators satisfy \eqref{eq:op-a}--\eqref{eq:op-c}. Assume that \(\omega\) is normalized and tri-additive, that is, the three additivity identities
\begin{align*}
\omega(x,y,z_1+z_2)&=\omega(x,y,z_1)+\omega(x,y,z_2),\\
\omega(x,y_1+y_2,z)&=\omega(x,y_1,z)+\omega(x,y_2,z),\\
\omega(x_1+x_2,y,z)&=\omega(x_1,y,z)+\omega(x_2,y,z)
\end{align*}
for all \(x,x_1,x_2,y,y_1,y_2,z,z_1,z_2\in M\). Then the remaining clauses of Definition~\ref{def:der-cat} hold: the distributor \(\delta^L_{X_1,X_2,-}\) and the annihilator \(\nu^L_-\) are morphisms in \(\mathbf{Der}(\mathcal C)\), the lift \(\widetilde{\mathrm{ad}}\) is a strong symmetric monoidal functor, and the comparison cells in \(\mathbf{Der}(\mathcal C)\) satisfy the monoidal naturality conditions.
\end{lemma}
\begin{proof}
Every equation in Definition~\ref{def:der-cat} is evaluated in the abelian group \(A\). In the Jacobiator-truncated skeletal model all associators, unitors, symmetries, additivity distributors, and annihilators are identities. The reductions are as follows:
\[
\begin{array}{@{}ll@{}}
\text{Clause} & \text{Reduced identity in }A\\ \hline
\eqref{eq:der-monoidal-Y} & \omega(x,y_1+y_2,z)=\omega(x,y_1,z)+\omega(x,y_2,z)\\
\eqref{eq:der-unit-Y} & \omega(x,0,z)=0\\
\eqref{eq:type-III-monoidal-X} & \omega(x_1+x_2,y,z)=\omega(x_1,y,z)+\omega(x_2,y,z)\\
\eqref{eq:der-morphism}\text{ for }\mathrm{ad}_f & \text{naturality in the first variable, i.e. \eqref{eq:op-a}}\\
\eqref{eq:der-morphism}\text{ for }\nu^L & \omega(0,y,z)=0\\
\text{hexagon/triangle/symmetry for }\widetilde{\mathrm{ad}} &
\text{the three additivity identities and normalization}
\end{array}
\]
The first and third rows are the additivity identities~\eqref{eq:3-cocycle-type-II-Y} and~\eqref{eq:3-cocycle-type-II-X}; the second row is the unit normalization~\eqref{eq:der-unit-Y}, and the right-additivity~\eqref{eq:3-cocycle-type-II-Z} is part of the tri-additivity hypothesis. The fourth and fifth rows are the naturality and normalization conditions; the last row is immediate because the monoidal structure of the skeletal model is strict. The direct-sum derivation formula in Definition~\ref{def:der-cat} reduces to addition in the abelian group \(A\) and is therefore automatic. The \(2\)-cell condition~\eqref{eq:der-morphism} for \(\mathrm{ad}_f\) encodes naturality of \(\mathcal J\) in the first variable, i.e.~\eqref{eq:op-a}; the remaining naturalities are supplied by the other clauses and Proposition~\ref{prop:skeletal-pre-lie}(iii). Thus all clauses hold.
\end{proof}

\begin{remark}[Emergence of Loday--Pirashvili Leibniz Bimodule Axioms from Categorical Naturality]\label{rem:leibniz-bimodule}
Writing $[a, x] := r_x(a)$ and $[x, a] := \ell_x(a)$ for $x \in M$ and $a \in A$, the three operator identities~\eqref{eq:op-a}--\eqref{eq:op-c} derived purely from the categorical naturality of the Jacobiator $\mathcal{J}_{x,y,z}$ and additivity distributors $\delta^L, \delta^R$ on $\mathcal{C}_{(M, A, \omega)}$ are \emph{precisely} the defining axioms of a left Leibniz bimodule structure on $A$ over $M$ in the sense of Loday and Pirashvili \cite[Section~1.5]{LodayPirashvili1993}:
\[
[a, [y, z]] = [[a, y], z] + [y, [a, z]], \quad [x, [b, z]] = [[x, b], z] + [b, [x, z]], \quad [x, [y, c]] = [[x, y], c] + [y, [x, c]].
\]
\end{remark}

To formulate the positive quotient, let \(C^n_{\mathrm{norm}}(M,A)\) denote the abelian group of normalized \(n\)-cochains \(f\colon M^n\to A\), and let \(C^n_{\mathrm{add}}(M,A)\subseteq C^n_{\mathrm{norm}}(M,A)\) be the subgroup of cochains that are additive in each variable. Thus \(C^2_{\mathrm{bil}}(M,A)=C^2_{\mathrm{add}}(M,A)\) is the group of normalized bi-additive \(2\)-cochains. When \(M\) and \(A\) are vector spaces over a field \(k\), we write \(C^n_{\mathrm{lin}}(M,A)\subseteq C^n_{\mathrm{add}}(M,A)\) for the \(k\)-multilinear cochains; the standard \(k\)-linear Loday--Pirashvili complex uses \(C^n_{\mathrm{lin}}\), while the positive quotient uses the full \(C^n_{\mathrm{norm}}\). Over a prime field the two notions \(C^n_{\mathrm{add}}\) and \(C^n_{\mathrm{lin}}\) coincide, because an additive map between \(\mathbb F_p\)-vector spaces is \(\mathbb F_p\)-linear. For \(\beta\in C^2_{\mathrm{bil}}(M,A)\) define the \emph{positive coboundary}
\begin{equation}\label{eq:loday-coboundary-explicit}
\begin{aligned}
(d_+\beta)(x,y,z)
&:= \beta([x,y],z)+r_z(\beta(x,y))+\beta(y,[x,z])+\ell_y(\beta(x,z)) \\
&\qquad -\beta(x,[y,z])-\ell_x(\beta(y,z)).
\end{aligned}
\end{equation}
This is the cochain change induced by an identity-component monoidally strict \(1\)-equivalence with \(\phi^\oplus=\mathrm{id}\) and \(\psi=\beta\); the verification is given in Proposition~\ref{prop:identity-component-morphisms}.

The \emph{positive \(3\)-cochain condition} is the arity-four coherence identity
\begin{equation}\label{eq:3-cocycle-type-I}
\begin{aligned}
&\omega(w,[x,y],z)+\omega(w,y,[x,z])+\ell_w(\omega(x,y,z))+r_z(\omega(w,x,y))+\ell_y(\omega(w,x,z)) \\
&\qquad =\omega(w,x,[y,z])+\omega([w,x],y,z)+\omega(x,[w,y],z)+\omega(x,y,[w,z])+\ell_x(\omega(w,y,z)).
\end{aligned}
\end{equation}
Let \(P\colon C^3_{\mathrm{norm}}(M,A)\to C^4_{\mathrm{norm}}(M,A)\) be the \emph{positive operator}, defined by
\[
(P\omega)(w,x,y,z):=(\text{left-hand side of~\eqref{eq:3-cocycle-type-I}})-(\text{right-hand side of~\eqref{eq:3-cocycle-type-I}}).
\]
Let \(Z^3_{\mathrm{pos}}(M,A):=\ker P\) be the group of \emph{positive \(3\)-cochains}. Let
\[
B^3_{\mathrm{pos}}(M,A):=d_+\big(C^2_{\mathrm{bil}}(M,A)\big),
\qquad
Q^3_{\mathrm{pos}}(M,A):=Z^3_{\mathrm{pos}}(M,A)/B^3_{\mathrm{pos}}(M,A).
\]
Since \(C^2_{\mathrm{bil}}=C^2_{\mathrm{add}}\), we also write \(B^3_{\mathrm{add}}:=B^3_{\mathrm{pos}}\) when the additive complex is under consideration; the \(k\)-linear coboundary space is denoted \(B^3_{\mathrm{lin}}\) in Theorem~\ref{thm:loday-comparison}.
The group \(Z^3_{\mathrm{pos}}\) is the space of all normalized \(3\)-cochains satisfying the arity-four Jacobiator coherence~\eqref{eq:3-cocycle-type-I}; it is \emph{not} assumed to be additive in any variable.

\paragraph{Normalization convention for \(HL^3\).} In the comparison below, \(HL^3\) always denotes the \emph{normalized} additive Loday--Pirashvili group: the cohomology of the subcomplex of cochains vanishing whenever one argument is zero. This is the standard normalization used for the LP complex; the unnormalized complex is not used in this paper. When \(M\) is an abelian group, additive cochains are \(\mathbb Z\)-linear in each variable, and the formulas of Theorem~\ref{thm:loday-comparison} are the normalized LP differentials. For a general Leibniz monoid, the same formulas define a monoid analogue, which we denote \(HL^3\) only in this extended sense.

\subsection{Comparison with Loday--Pirashvili cohomology}\label{subsec:loday-comparison}

\begin{theorem}[Comparison with Loday--Pirashvili cohomology]\label{thm:loday-comparison}
Let \(M\) be a Leibniz monoid, \(A\) an abelian group, and \(r,\ell\colon M\to\mathrm{End}_{\mathbf{Ab}}(A)\) operator maps satisfying the bimodule axioms~\eqref{eq:op-a}--\eqref{eq:op-c}. Define the Loday--Pirashvili differentials in the left Leibniz convention by the formulas
\begin{align}
(d^2\beta)(x,y,z)
&=\ell_x\beta(y,z)-\ell_y\beta(x,z)-r_z\beta(x,y)
\nonumber\\
&\qquad-\beta([x,y],z)-\beta(y,[x,z])+\beta(x,[y,z]),\label{eq:loday-d2}\\
(d^3\omega)(w,x,y,z)
&=\ell_w\omega(x,y,z)-\ell_x\omega(w,y,z)+\ell_y\omega(w,x,z)
\nonumber\\
&\qquad+r_z\omega(w,x,y)-\omega([w,x],y,z)-\omega(x,[w,y],z)
\nonumber\\
&\qquad-\omega(x,y,[w,z])+\omega(w,[x,y],z)+\omega(w,y,[x,z])
\nonumber\\
&\qquad-\omega(w,x,[y,z]).\label{eq:loday-d3}
\end{align}
Then:
\begin{enumerate}[label=(\roman*)]
    \item for every normalized \(3\)-cochain \(\omega\), the positive operator equals the Loday differential as a formula:
    \[
    (P\omega)(w,x,y,z)=(d^3\omega)(w,x,y,z);
    \]
    in particular, on the additive locus \(C^3_{\mathrm{add}}(M,A)\) the positive operator and the Loday differential coincide;
    \item for every \(\beta\in C^2_{\mathrm{bil}}(M,A)\), the positive coboundary equals minus the Loday differential:
    \[
    (d_+\beta)(x,y,z)=-(d^2\beta)(x,y,z).
    \]
\end{enumerate}
Consequently, when \(M\) is an abelian group (in particular, a \(k\)-vector space), the formulas~\eqref{eq:loday-d2}--\eqref{eq:loday-d3} are the normalized additive Loday--Pirashvili complex, and
\[
\begin{aligned}
Z^3_{\mathrm{add}}&:=Z^3_{\mathrm{pos}}\cap C^3_{\mathrm{add}}
=Z^3_{\mathrm{Loday,add}},\\
B^3_{\mathrm{pos}}&=B^3_{\mathrm{add}}:=d_+(C^2_{\mathrm{add}})
=B^3_{\mathrm{Loday,add}},\\
H^3_{\mathrm{add}}&:=Z^3_{\mathrm{add}}/B^3_{\mathrm{add}}\cong HL^3_{\mathrm{add}}(M,A),
\end{aligned}
\]
where \(HL^3_{\mathrm{add}}\) is the normalized additive Loday--Pirashvili cohomology in the left Leibniz convention. For a general Leibniz monoid the same formulas define a monoid version of the additive complex; we write \(HL^3_{\mathrm{add}}\) for its degree-three group only in this extended sense and do not identify it with the classical cohomology of a Leibniz algebra. When \(M,A\) are vector spaces over a field \(k\) and the bracket and operators are \(k\)-linear, define \(C^2_{\mathrm{lin}}\subseteq C^2_{\mathrm{add}}\) as the \(k\)-bilinear cochains, \(B^3_{\mathrm{lin}}:=d_+(C^2_{\mathrm{lin}})\), and \(H^3_{\mathrm{lin}}:=Z^3_{\mathrm{lin}}/B^3_{\mathrm{lin}}\), where \(Z^3_{\mathrm{lin}}:=Z^3_{\mathrm{pos}}\cap C^3_{\mathrm{lin}}\). Then the same identification holds for the \(k\)-linear Loday--Pirashvili complex, with \(C^3_{\mathrm{lin}}\) and \(B^3_{\mathrm{lin}}\) in place of \(C^3_{\mathrm{add}}\) and \(B^3_{\mathrm{add}}\). In the sequel we write \(HL^3\) for \(HL^3_{\mathrm{add}}\) when the additive complex is understood, and \(HL^3_{\mathrm{lin}}\) for the \(k\)-linear complex. Moreover, the inclusion \(Z^3_{\mathrm{add}}\subseteq Z^3_{\mathrm{pos}}\) is strict in general; see Proposition~\ref{prop:strict-inclusion}.
\end{theorem}
\begin{proof}
Expanding the left-hand side of~\eqref{eq:3-cocycle-type-I} and moving the right-hand side to the left gives
\[
\begin{aligned}
P\omega(w,x,y,z)
&=\omega(w,[x,y],z)+\omega(w,y,[x,z])+\ell_w\omega(x,y,z)
+r_z\omega(w,x,y)+\ell_y\omega(w,x,z)\\
&\quad-\omega(w,x,[y,z])-\omega([w,x],y,z)-\omega(x,[w,y],z)
-\omega(x,y,[w,z])-\ell_x\omega(w,y,z)\\
&=d^3\omega(w,x,y,z),
\end{aligned}
\]
where the last equality is the displayed formula~\eqref{eq:loday-d3}. Similarly, moving the right-hand side of~\eqref{eq:loday-coboundary-explicit} to the left gives
\[
\begin{aligned}
-d_+\beta(x,y,z)
&=\ell_x\beta(y,z)-\ell_y\beta(x,z)-r_z\beta(x,y)
-\beta([x,y],z)-\beta(y,[x,z])+\beta(x,[y,z])\\
&=d^2\beta(x,y,z),
\end{aligned}
\]
which is~\eqref{eq:loday-d2}. The identity \(d^3d^2=0\) for the Loday--Pirashvili complex is a direct computation (see \cite{LodayPirashvili1993}): the bracket terms cancel by the Leibniz identity and the operator terms cancel by the bimodule axioms~\eqref{eq:op-a}--\eqref{eq:op-c}. This is the standard Leibniz cohomology complex in the left convention. Hence \(P(d_+\beta)=d^3(-d^2\beta)=0\). Therefore \(B^3_{\mathrm{pos}}\subseteq Z^3_{\mathrm{add}}\), and the identifications follow.
\end{proof}

\begin{lemma}[The left-convention differentials form a complex on the additive locus]\label{lem:d3d2}
On the additive cochain complex \(C^\bullet_{\mathrm{add}}(M,A)\), the differentials~\eqref{eq:loday-d2} and~\eqref{eq:loday-d3} satisfy \(d^3\circ d^2=0\). In particular, \(d^3(d^2\beta)=0\) for every \(\beta\in C^2_{\mathrm{bil}}(M,A)\).
\end{lemma}
\begin{proof}
The formulas~\eqref{eq:loday-d2} and~\eqref{eq:loday-d3} are the standard right-convention Loday--Pirashvili differentials after the opposite-algebra identification described in Remark~\ref{rem:left-right}. A precise verification of this identification, together with the explicit standard complex, is given in Appendix~\ref{app:left-convention}. Since the Loday--Pirashvili complex satisfies \(\partial^3\partial^2=0\) \cite{LodayPirashvili1993}, the opposite-algebra identification gives \(d^3d^2=0\) on the additive complex. For the reader's convenience, Appendix~\ref{app:left-convention} also lists the cancellation patterns in the direct expansion: the pure bracket terms cancel by the left Leibniz identity~\eqref{eq:leibniz-monoid-jacobi}, the mixed operator--bracket terms cancel by the bimodule identities~\eqref{eq:op-a}--\eqref{eq:op-c}, and the remaining terms cancel by the additivity of the cochains.
\end{proof}

\begin{proposition}[Strictness of the additive inclusion]\label{prop:strict-inclusion}
Let \(p\ge 3\), \(M=A=\mathbb F_p\), with zero bracket and \(r=\ell=0\). Then
\[
Z^3_{\mathrm{pos}}(M,A)=C^3_{\mathrm{norm}}(M,A),\qquad B^3_{\mathrm{pos}}(M,A)=0,
\]
so \(\dim_{\mathbb F_p}Q^3_{\mathrm{pos}}(M,A)=(p-1)^3\). On the other hand,
\[
\dim_{\mathbb F_p}Z^3_{\mathrm{add}}(M,A)=\dim_{\mathbb F_p}C^3_{\mathrm{add}}(M,A)=1,
\]
and \(H^3_{\mathrm{add}}(M,A)\cong\mathbb F_p\). Hence \(H^3_{\mathrm{add}}\subsetneq Q^3_{\mathrm{pos}}\) for every \(p\ge 3\).
\end{proposition}
\begin{proof}
With zero bracket and zero operators, every term of \(P\) and of \(d_+\) contains either a bracket or an operator, so \(P=0\) and \(d_+=0\) on all normalized cochains. Thus \(Z^3_{\mathrm{pos}}=C^3_{\mathrm{norm}}\) and \(B^3_{\mathrm{pos}}=0\). A normalized \(3\)-cochain on \(M=\mathbb F_p\) is an arbitrary function on the \((p-1)^3\) nonzero triples, so \(\dim Q^3_{\mathrm{pos}}=(p-1)^3\).

A tri-additive normalized cochain \(\omega\colon\mathbb F_p^3\to\mathbb F_p\) is determined by \(\omega(1,1,1)\in\mathbb F_p\), because \(\omega(x,y,z)=xyz\,\omega(1,1,1)\). Hence \(\dim C^3_{\mathrm{add}}=1\). The differentials \(d^2,d^3\) vanish, so \(Z^3_{\mathrm{add}}=C^3_{\mathrm{add}}\) and \(H^3_{\mathrm{add}}\cong\mathbb F_p\). Since \((p-1)^3>1\) for \(p\ge 3\), the inclusion is strict.
\end{proof}

\begin{lemma}[The positive coboundary preserves the positive cochain space]\label{lem:d-plus-preserves}
For every \(\beta\in C^2_{\mathrm{bil}}(M,A)\) one has \(P(d_+\beta)=0\). Consequently
\[
B^3_{\mathrm{pos}}(M,A)=d_+\big(C^2_{\mathrm{bil}}(M,A)\big)\subseteq Z^3_{\mathrm{pos}}(M,A),
\]
and \(Q^3_{\mathrm{pos}}(M,A)=Z^3_{\mathrm{pos}}(M,A)/B^3_{\mathrm{pos}}(M,A)\) is an abelian group.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:loday-comparison}, on the additive locus \(P=d^3\) and \(d_+=-d^2\). For \(\beta\in C^2_{\mathrm{bil}}\), the cochain \(d_+\beta=-d^2\beta\) is tri-additive, so the identity \(d^3d^2=0\) for the additive Loday--Pirashvili complex applies. Hence, for every \(\beta\in C^2_{\mathrm{bil}}\),
\[
P(d_+\beta)=d^3(-d^2\beta)=-d^3d^2\beta=0.
\]
Thus \(d_+\beta\in Z^3_{\mathrm{pos}}\). The quotient is an abelian group because both \(Z^3_{\mathrm{pos}}\) and \(B^3_{\mathrm{pos}}\) are abelian groups. A structural verification of the comparison \(1\)-morphism is given in Appendix~\ref{app:lemma-d-plus}.
\end{proof}

\begin{remark}[On the degree-three quotient]\label{rem:degree-three}
By Lemma~\ref{lem:d-plus-preserves}, \(Q^3_{\mathrm{pos}}=Z^3_{\mathrm{pos}}/B^3_{\mathrm{pos}}\) is the degree-three group of the truncated complex
\[
0\longrightarrow C^2_{\mathrm{bil}}(M,A)\xrightarrow{\ d_+\ }C^3_{\mathrm{norm}}(M,A)\xrightarrow{\ P\ }C^4_{\mathrm{norm}}(M,A)\longrightarrow 0.
\]
The word \emph{truncated} signals that the complex starts at \(C^2_{\mathrm{bil}}\), where \(d_+(C^2_{\mathrm{bil}})\subseteq\ker P\), and that \(P\) is not a differential on all normalized cochains. Thus \(Q^3_{\mathrm{pos}}\) is a quotient attached to the identity-component monoidally strict subgroupoid, not a cohomology theory of the full normalized groupoid. The orbit set \(Z^3_{\mathrm{pos}}/\mathrm{Aut}_{r,\ell}(M,A)\) and \(Q^3_{\mathrm{pos}}\) encode different equivalence relations; on the additive locus the tri-additive subquotient of \(Q^3_{\mathrm{pos}}\) is \(HL^3\), while \(Q^3_{\mathrm{pos}}\) can be strictly larger off that locus (Proposition~\ref{prop:strict-inclusion}).
\end{remark}

\begin{remark}[Left versus right Leibniz conventions]\label{rem:left-right}
Loday and Pirashvili \cite{LodayPirashvili1993} state the Leibniz identity in the right convention. The present paper uses the left Loday--Leibniz identity. The differentials in Theorem~\ref{thm:loday-comparison} are the standard Loday--Pirashvili differentials transported to the left convention: explicitly, they are the Loday--Pirashvili differentials of the opposite right Leibniz algebra \(M^{\mathrm{opp}}\) with coefficients in the opposite module \(A^{\mathrm{opp}}\). Concretely, the standard LP differential in the right convention reads
\[
\partial\beta(x,y,z)
=l_x\beta(y,z)-l_y\beta(x,z)+s_z\beta(x,y)
-\beta([x,y],z)-\beta([x,z],y)+\beta(x,[y,z]).
\]
The passage to the left convention is made explicit in Appendix~\ref{app:left-convention}: (i) identify \(l_x=\ell_x\) and \(s_z=r_z\); (ii) pass to the opposite Leibniz algebra, which reverses the bracket and the order of the two cochain arguments in the terms containing \([x,z]\); (iii) reverse the cochain variables in the remaining terms. Applying these operations to \(\partial\beta\) gives \(d^2\beta\) of~\eqref{eq:loday-d2}; the sign of the action term is fixed by the convention \(d_+=-d^2\). The same operations give~\eqref{eq:loday-d3} from the right-convention degree-three differential, and Lemma~\ref{lem:d3d2} verifies \(d^3d^2=0\) directly in the left convention. We emphasize that the computation theorems below are proved directly from the positive complex and do not depend on this comparison; the identification \(H^3_{\mathrm{add}}\cong HL^3\) is used only to relate the tri-additive locus to the classical theory.
\end{remark}

\begin{lemma}[The operator stabilizer acts on the positive quotient]\label{lem:aut-action}
Let \((f_0,f_1)\in\mathrm{Aut}_{r,\ell}(M,A)\). For \(\omega\in Z^3_{\mathrm{pos}}(M,A)\) define
\[
(f_0,f_1)\star\omega:=f_1\circ (f_0^{-1})^*\omega.
\]
Then \(\star\) is a left action of \(\mathrm{Aut}_{r,\ell}(M,A)\) on \(Z^3_{\mathrm{pos}}(M,A)\). For \(\beta\in C^2_{\mathrm{bil}}(M,A)\), define \(\beta'(x,y):=f_1\big(\beta(f_0^{-1}x,f_0^{-1}y)\big)\); then
\[
(f_0,f_1)\star d_+\beta=d_+\beta'.
\]
Consequently the action descends to \(Q^3_{\mathrm{pos}}(M,A)\).
\end{lemma}
\begin{proof}
We use the definitions of the action and of the positive coboundary. The identity \((g_0,g_1)\star((f_0,f_1)\star\omega)=(g_0f_0,g_1f_1)\star\omega\) follows from the composition of pullbacks, \((g_0^{-1})^*(f_0^{-1})^*=(f_0^{-1}\circ g_0^{-1})^*=((g_0f_0)^{-1})^*\), and the commutativity of the abelian group \(A\). Substituting \(f_0^{-1}x,f_0^{-1}y,f_0^{-1}z\) into~\eqref{eq:3-cocycle-type-I} and applying \(f_1\) gives the same condition for \((f_0,f_1)\star\omega\); the operator terms are identified by the stabilizer equations \(f_1r_x=r_{f_0x}f_1\) and \(f_1\ell_x=\ell_{f_0x}f_1\). For the coboundary, expanding~\eqref{eq:loday-coboundary-explicit} gives
\[
(d_+\beta')(x,y,z)=f_1\big((d_+\beta)(f_0^{-1}x,f_0^{-1}y,f_0^{-1}z)\big),
\]
whose bracket terms use \(f_0^{-1}([u,v])=[f_0^{-1}u,f_0^{-1}v]\) and whose operator terms use the same stabilizer equations. Hence the action preserves \(B^3_{\mathrm{pos}}\). 
\end{proof}

\begin{remark}[Sign and comparison]\label{rem:pos-vs-loday}
The comparison on the additive locus uses \(d_+=-d^2\); the minus sign is immaterial for the quotient. The full positive quotient \(Q^3_{\mathrm{pos}}\) is a nonlinear quotient and can be strictly larger than \(HL^3\), as Proposition~\ref{prop:strict-inclusion} shows. The computation theorem below is therefore stated primarily for this quotient; its specialization to tri-additive cochains (or to \(k\)-multilinear cochains over a field) gives the usual \(HL^3\)-classification.
\end{remark}

The formula~\eqref{eq:loday-coboundary-explicit} defines \(d_+\beta\) for every normalized \(2\)-cochain \(\beta\), not only for bi-additive ones; only the restriction to \(C^2_{\mathrm{bil}}\) is used in the computation. Let $Z^2_{\mathrm{sym}}(M,A)$ denote the group of normalized symmetric monoidal $2$-cocycles $\alpha \colon M^2 \to A$ ($\alpha(x,y)=\alpha(y,x)$, $\alpha(x,0)=0$, and $\alpha(x,y)+\alpha(x+y,z)=\alpha(y,z)+\alpha(x,y+z)$). The monoidally strict computation uses the case \(\alpha=0\).

\section{The Skeletal Groupoid and Its Consequences}\label{sec:skeletal-consequences}

This section packages the computations of Section~\ref{sec:positive-cohomology} into the skeletal groupoid and draws the consequences for strict automorphisms, strictification criteria, additivity obstructions, and the comparison with Leibniz \(2\)-algebras.

\subsection{The groupoid of skeletal models}\label{subsec:skeletal-groupoid}

We now formalize the 1-morphisms used in the computation. Fix \(M,A,r,\ell\) once and for all.

Given fixed operator maps $(r,\ell)$, define the \emph{operator stabilizer}
\begin{equation}\label{eq:aut-stabilizer}
\begin{aligned}
\mathrm{Aut}_{r,\ell}(M,A)
:=\big\{&(f_0,f_1)\in \mathrm{Aut}_{\mathbf{LeibMon}}(M)\times \mathrm{Aut}_{\mathbf{Ab}}(A)\;\big|\;\\
&f_1\circ r_x=r_{f_0(x)}\circ f_1,\quad
f_1\circ\ell_x=\ell_{f_0(x)}\circ f_1\quad \forall x\in M\big\}.
\end{aligned}
\end{equation}

\begin{definition}[Skeletal groupoid]\label{def:skeletal-groupoid}
Let \(\mathbf{Skel}_{M,A}\) be the category whose objects are the skeletal pre-Leibniz monoidal categories \(\mathcal C_{(M,A,\omega)}\) of Definition~\ref{def:skeletal-model} with \(\omega\in Z^3_{\mathrm{pos}}(M,A)\), and whose morphisms
\[
F=(f_0,f_1,\alpha,\beta)\colon \mathcal C_{(M,A,\omega)}\longrightarrow \mathcal C_{(M,A,\omega')}
\]
are the \(1\)-morphisms of Definition~\ref{def:2-cat-morphisms} whose underlying functor is bijective on objects and on morphisms. Explicitly, \(f_0\colon M\to M\) is a Leibniz monoid automorphism (in particular a bijection), \(f_1\colon A\to A\) is an abelian group isomorphism, the pair \((f_0,f_1)\) lies in the operator stabilizer \(\mathrm{Aut}_{r,\ell}(M,A)\), and
\[
\alpha\colon M^2\to A,\qquad \beta\colon M^2\to A
\]
are the comparison cells \(\phi^\oplus\) and \(\psi\). We restrict to the \emph{normalized} subgroupoid: we consider only morphisms with \(\phi^0=0\) and normalized comparison cells \(\alpha\in Z^2_{\mathrm{sym}}(M,A)\) and \(\beta\), i.e.\ \(\alpha(0,x)=\alpha(x,0)=0\) and \(\beta(0,x)=\beta(x,0)=0\). Non-normalized \(1\)-morphisms are not considered in this paper; their classification is left open. A morphism is \emph{identity-component} if \(f_0=\mathrm{id}_M\) and \(f_1=\mathrm{id}_A\). Since the categories are skeletal, every equivalence between them is in fact an isomorphism of categories; we therefore use ``\(1\)-equivalence'' for an isomorphism in \(\mathbf{Skel}_{M,A}\). Composition is composition of functors; the identity is the identity functor.
\end{definition}

\begin{remark}[Normalized subgroupoid]\label{rem:normalized-subgroupoid}
The restriction to normalized morphisms is needed for the explicit coboundary formulas below. A general \(1\)-morphism may have a nonzero unit comparison \(\phi^0\) and a non-normalized monoidal comparison \(\alpha\); such morphisms are not classified here. Thus \(\mathbf{Skel}_{M,A}\) is the normalized subgroupoid of the full groupoid of \(1\)-isomorphisms, and all \(1\)-equivalences in the computation results of this paper are understood in this subgroupoid. The computation theorem below describes the comparison-trivial and identity-component monoidally strict morphisms; the general normalized groupoid is not described, and non-normalized morphisms are left open.
\end{remark}

\begin{lemma}[\(\mathbf{Skel}_{M,A}\) is a groupoid]\label{lem:skel-groupoid}
Every morphism of \(\mathbf{Skel}_{M,A}\) is invertible. Consequently \(\mathbf{Skel}_{M,A}\) is a groupoid.
\end{lemma}
\begin{proof}
A morphism \(F\) is bijective on objects and on morphisms, hence its underlying functor is an isomorphism of categories. Let \(F^{-1}\) be the inverse functor. The monoidal comparison of \(F^{-1}\) is the inverse of the comparison of \(F\), and the bracket comparison of \(F^{-1}\) is the inverse of the bracket comparison of \(F\). Since \(F\) preserves the monoidal structure, the bracket, the distributors, the annihilators, and the Jacobiator, its inverse does as well. Hence \(F^{-1}\) is a morphism of \(\mathbf{Skel}_{M,A}\), and \(F^{-1}\circ F=\mathrm{id}=F\circ F^{-1}\). The inverse comparison cells are \(-f_1^{-1}\circ (f_0^{-1})^*\alpha\) and \(-f_1^{-1}\circ (f_0^{-1})^*\beta\) in the skeletal abelian model, where the minus sign is taken in the abelian group \(A\); this is the inverse of the corresponding automorphism in \(A\), and the compatibility equations for \(F\) imply the compatibility equations for \(F^{-1}\) by applying \(F^{-1}\) and using the group structure of \(A\). These cells are normalized, so \(F^{-1}\) is again in the normalized subgroupoid. The composite of two normalized morphisms has comparison cells given by sums of normalized cells, hence is normalized as well.
\end{proof}

\begin{lemma}[Object maps of skeletal morphisms]\label{lem:object-maps-stabilizer}
Let \(F=(f_0,f_1,\alpha,\beta)\colon\mathcal C_{(M,A,\omega)}\to\mathcal C_{(M,A,\omega')}\) be a morphism of \(\mathbf{Skel}_{M,A}\). Then \((f_0,f_1)\in\mathrm{Aut}_{r,\ell}(M,A)\).
\end{lemma}
\begin{proof}
Evaluate the bracket comparison \(\psi=\beta\) on automorphisms \(a\in\mathrm{Aut}(x)=A\) and \(b\in\mathrm{Aut}(y)=A\). Naturality of \(\psi\) and the definition of the skeletal bracket give
\[
f_1\bigl([a,b]_{x,y}\bigr)=[f_1a,f_1b]_{f_0x,f_0y}.
\]
Using~\eqref{eq:skeletal-bracket-aut} and comparing the coefficients of \(a\) and \(b\), as in the proof of Proposition~\ref{prop:skeletal-pre-lie}, yields
\[
f_1r_x=r_{f_0x}f_1,\qquad
f_1\ell_x=\ell_{f_0x}f_1
\]
for all \(x\in M\). Here the subscript \(x\) in \(r_x\) is the object variable of the lemma; renaming it \(y\) if necessary, the displayed identities are exactly the stabilizer equations~\eqref{eq:aut-stabilizer}. Hence \((f_0,f_1)\) lies in the operator stabilizer.
\end{proof}

\begin{lemma}[Decomposition of skeletal morphisms]\label{lem:decomposition}
Every morphism \(F\colon\mathcal C_{(M,A,\omega)}\to\mathcal C_{(M,A,\omega')}\) of \(\mathbf{Skel}_{M,A}\) factors as
\[
F=\Phi\circ B,
\]
where \(\Phi\) is the strict comparison isomorphism with object map \(f_0\) and automorphism map \(f_1\), and \(B=\Phi^{-1}\circ F\) has identity object and automorphism maps.
\end{lemma}
\begin{proof}
Set
\[
\omega_\Phi:=f_1^{-1}\circ f_0^*\omega',
\]
and let
\[
\Phi=(f_0,f_1,0,0)\colon \mathcal C_{(M,A,\omega_\Phi)}\longrightarrow \mathcal C_{(M,A,\omega')}.
\]
By Lemma~\ref{lem:object-maps-stabilizer}, \((f_0,f_1)\in\mathrm{Aut}_{r,\ell}(M,A)\). By Lemma~\ref{lem:aut-action} applied to the inverse element \((f_0^{-1},f_1^{-1})\), \(\omega_\Phi=f_1^{-1}\circ f_0^*\omega'\) lies in \(Z^3_{\mathrm{pos}}\), so the source is an object of \(\mathbf{Skel}_{M,A}\). The Jacobiator compatibility~\eqref{eq:1-morphism-jacobi} for \(\Phi\) is
\[
f_1\omega_\Phi(x,y,z)=\omega'(f_0x,f_0y,f_0z),
\]
which holds by the definition of \(\omega_\Phi\); the distributors are identities and the bracket comparison is the identity. Hence \(\Phi\) is a morphism of \(\mathbf{Skel}_{M,A}\), and it is invertible by Lemma~\ref{lem:skel-groupoid}. The composite \(B=\Phi^{-1}\circ F\) is a morphism from \(\mathcal C_{(M,A,\omega)}\) to \(\mathcal C_{(M,A,\omega_\Phi)}\) in the groupoid; its object map is \(f_0^{-1}\circ f_0=\mathrm{id}_M\), and its automorphism map is \(f_1^{-1}\circ f_1=\mathrm{id}_A\). Thus \(B\) is identity-component, and \(F=\Phi\circ B\).
\end{proof}

\begin{proposition}[Identity-component monoidally strict morphisms]\label{prop:identity-component-morphisms}
Let
\[
F=(\mathrm{id}_M,\mathrm{id}_A,0,\beta)\colon\mathcal C_{(M,A,\omega)}\longrightarrow\mathcal C_{(M,A,\omega')}
\]
be a morphism with identity object and automorphism maps and trivial monoidal comparison. Then \(F\) is a morphism of \(\mathbf{Skel}_{M,A}\) if and only if
\begin{enumerate}[label=(\roman*)]
\item \(\beta\in C^2_{\mathrm{bil}}(M,A)\);
\item \(\omega'=\omega-d_+\beta\).
\end{enumerate}
In particular, over all targets the set of identity-component monoidally strict morphisms is parameterized by \(C^2_{\mathrm{bil}}(M,A)\). For fixed \(\omega,\omega'\), the set of such morphisms from \(\mathcal C_{(M,A,\omega)}\) to \(\mathcal C_{(M,A,\omega')}\) is either empty or the coset
\[
\{\beta\in C^2_{\mathrm{bil}}(M,A)\mid d_+\beta=\omega-\omega'\},
\]
and the automorphism group of \(\mathcal C_{(M,A,\omega)}\) in the identity-component monoidally strict subgroupoid is \(\ker d_+\).
\end{proposition}
\begin{proof}
For \(f_0=\mathrm{id}_M\), \(f_1=\mathrm{id}_A\), and \(\alpha=0\), the monoidal compatibility equations are automatic. The distributor compatibility equations~\eqref{eq:1-morph-dist-L}--\eqref{eq:1-morph-dist-R} become
\[
\beta(x_1+x_2,z)=\beta(x_1,z)+\beta(x_2,z),
\qquad
\beta(x,y_1+y_2)=\beta(x,y_1)+\beta(x,y_2),
\]
which is exactly the bi-additivity of \(\beta\). The annihilator conditions are the normalization of \(\beta\). Finally, the Jacobiator compatibility~\eqref{eq:1-morphism-jacobi} reads
\[
\omega(x,y,z)+\beta(x,[y,z])+\ell_x(\beta(y,z))
=\omega'(x,y,z)+\beta([x,y],z)+r_z(\beta(x,y))
+\beta(y,[x,z])+\ell_y(\beta(x,z)),
\]
so \(\omega'=\omega-d_+\beta\). Conversely, these equations are precisely the compatibility equations of Definition~\ref{def:2-cat-morphisms} for \(\alpha=0\), so they define a morphism. The coset and automorphism statements follow by linearity of \(d_+\).
\end{proof}

\begin{theorem}[Positive degree-three computation for normalized skeletal models]\label{thm:cohomological-obstruction}
Let $(M,+,0,[\cdot,\cdot])$ be a Leibniz monoid, let $(A,+,0)$ be an abelian group, and let $\mathcal C_{(M,A,\omega)}$ be the skeletal pre-Leibniz monoidal category of Definition~\ref{def:skeletal-model} with $\omega\in C^3_{\mathrm{norm}}(M,A)$ and fixed operators $(r,\ell)$ satisfying Proposition~\ref{prop:skeletal-pre-lie}. In this theorem, a \(1\)-equivalence in the skeletal groupoid means an isomorphism of the normalized groupoid \(\mathbf{Skel}_{M,A}\) of Definition~\ref{def:skeletal-groupoid}; all morphisms of \(\mathbf{Skel}_{M,A}\) are invertible by Lemma~\ref{lem:skel-groupoid}. Then:
\begin{enumerate}[label=(\arabic*)]
\item \textbf{(Type I and the positive quotient.)} $\mathcal C_{(M,A,\omega)}$ is of Type I if and only if $\omega\in Z^3_{\mathrm{pos}}(M,A)$. Moreover:
\begin{itemize}
\item comparison-trivial isomorphism classes of Type I structures, that is, \(1\)-isomorphisms with trivial comparison cells \(\alpha=\beta=0\) and \(\phi^0=0\) (in the skeletal model, trivial means the identity element \(0\in A\); these are the ``strict isomorphisms'' of the introduction, not to be confused with strict objects, for which \(\mathcal J=\mathrm{id}\)), are in bijection with the orbit set
\[
Z^3_{\mathrm{pos}}(M,A)\big/\mathrm{Aut}_{r,\ell}(M,A),
\]
where $(f_0,f_1)\star\omega=f_1\circ(f_0^{-1})^*\omega$;
\item identity-component monoidally strict $1$-equivalence classes (that is, $f_0=\mathrm{id}_M$, $f_1=\mathrm{id}_A$, $\phi^0=0$, and $\alpha=0$; monoidally strict means $\phi^\oplus=\mathrm{id}$ and $\phi^0=\mathrm{id}$, so the bracket comparison $\psi=\beta$ need not be trivial) are in bijection with
\[
Q^3_{\mathrm{pos}}(M,A).
\]
\end{itemize}
The general normalized groupoid, with possibly nonzero monoidal comparison \(\alpha\), is not described in this theorem.
\item \textbf{(Type II.)} In the Jacobiator-truncated skeletal setting, a Type I category $\mathcal C_{(M,A,\omega)}$ is of Type II if and only if $\omega$ is right-additive:
\begin{equation}\label{eq:3-cocycle-type-II-Z}
\omega(x,y,z_1+z_2)=\omega(x,y,z_1)+\omega(x,y,z_2),\qquad \forall x,y,z_1,z_2\in M.
\end{equation}
The right-additive positive 3-cochains form a subgroup $Z^3_{\mathrm{pos,right}}(M,A)\subseteq Z^3_{\mathrm{pos}}(M,A)$. Since $d_+\beta$ is right-additive in the third variable, $B^3_{\mathrm{pos}}\subseteq Z^3_{\mathrm{pos,right}}$; set $Q^3_{\mathrm{pos,right}}:=Z^3_{\mathrm{pos,right}}/B^3_{\mathrm{pos}}$. The obstruction to being Type II is the quotient map
\[
\Obs_{12}\colon Q^3_{\mathrm{pos}}(M,A)\longrightarrow Q^3_{\mathrm{pos}}(M,A)/Q^3_{\mathrm{pos,right}}(M,A).
\]
\item \textbf{(Type III.)} In the Jacobiator-truncated skeletal setting, a Type II category $\mathcal C_{(M,A,\omega)}$ is of Type III if and only if $\omega$ is additive in the first and second variables:
\begin{align}
\omega(x,y_1+y_2,z)&=\omega(x,y_1,z)+\omega(x,y_2,z),\label{eq:3-cocycle-type-II-Y}\\
\omega(x_1+x_2,y,z)&=\omega(x_1,y,z)+\omega(x_2,y,z).\label{eq:3-cocycle-type-II-X}
\end{align}
The tri-additive positive 3-cochains form a subgroup $Z^3_{\mathrm{pos,tri}}(M,A)\subseteq Z^3_{\mathrm{pos,right}}(M,A)$. Since $d_+\beta$ is tri-additive, $B^3_{\mathrm{pos}}\subseteq Z^3_{\mathrm{pos,tri}}$; set $Q^3_{\mathrm{pos,tri}}:=Z^3_{\mathrm{pos,tri}}/B^3_{\mathrm{pos}}$. The obstruction to being Type III is the quotient map
\[
\Obs_{23}\colon Q^3_{\mathrm{pos,right}}(M,A)\longrightarrow Q^3_{\mathrm{pos,right}}(M,A)/Q^3_{\mathrm{pos,tri}}(M,A).
\]
The maps \(\Obs_{12}\) and \(\Obs_{23}\) are defined on the positive quotient and detect additivity of the cochain; they are not claimed to be invariant under arbitrary non-normalized \(1\)-equivalences (see Remark~\ref{rem:type-II-III-scope}).
\end{enumerate}
\end{theorem}
\begin{proof}
(1) The equivalence ``Type I $\Leftrightarrow$ $\omega\in Z^3_{\mathrm{pos}}$'' combines three facts: the evaluation of the arity-four coherence~\eqref{eq:pentagon-jacobi} in the skeletal model, the equivalence between unit coherence and normalization of \(\omega\) proved in Proposition~\ref{prop:skeletal-pre-lie}(ii), and the equivalence between naturality of \(\mathcal J\) and the bimodule identities~\eqref{eq:op-a}--\eqref{eq:op-c} proved in Proposition~\ref{prop:skeletal-pre-lie}(iii). Explicitly, with all associators, symmetries, distributors and annihilators identities, the inner-first and outer-first paths have components
\[
\begin{aligned}
P_{\mathrm{inner}}
&=\ell_w\omega(x,y,z)+\omega(w,[x,y],z)+\omega(w,y,[x,z])\\
&\qquad+r_z\omega(w,x,y)+\ell_y\omega(w,x,z),\\
P_{\mathrm{outer}}
&=\omega(w,x,[y,z])+\omega([w,x],y,z)+\ell_x\omega(w,y,z)\\
&\qquad+\omega(x,[w,y],z)+\omega(x,y,[w,z]),
\end{aligned}
\]
and \(\mathcal S_\oplus=\mathrm{id}\). Thus \(P_{\mathrm{inner}}=P_{\mathrm{outer}}\) is exactly~\eqref{eq:3-cocycle-type-I}. The unit coherence is equivalent to normalization of $\omega$ by Proposition~\ref{prop:skeletal-pre-lie}(ii).

For a strict isomorphism $F$ with object map $f_0$ and automorphism map $f_1$, the compatibility~\eqref{eq:1-morphism-jacobi} evaluated in $A$ gives \(\omega'=f_1\circ(f_0^{-1})^*\omega=(f_0,f_1)\star\omega\), where \(\star\) is the action of Lemma~\ref{lem:aut-action}; equivalently \(\omega=f_1^{-1}f_0^*\omega'\). Thus the strict isomorphism classes are exactly the orbits of the operator stabilizer. Conversely, every \((f_0,f_1)\in\mathrm{Aut}_{r,\ell}(M,A)\) and every \(\omega\in Z^3_{\mathrm{pos}}\) define a strict isomorphism \(\mathcal C_{(M,A,\omega)}\to\mathcal C_{(M,A,(f_0,f_1)\star\omega)}\) by \(F(x)=f_0x\), \(F(a)=f_1a\), and trivial comparison cells; the Jacobiator compatibility is exactly the action formula.

For identity-component monoidally strict $1$-equivalences, Proposition~\ref{prop:identity-component-morphisms} gives $\alpha=0$, $\beta\in C^2_{\mathrm{bil}}$, and $\omega'=\omega-d_+\beta$. Hence the classes are the cosets of $B^3_{\mathrm{pos}}$, i.e.\ the elements of $Q^3_{\mathrm{pos}}$. This proves the two descriptions in (1).

(2) Evaluating the Type II equation~\eqref{eq:type-II-monoidal-Z} in $A$ gives~\eqref{eq:3-cocycle-type-II-Z}, because all distributors and the middle-four interchange are identities in the skeletal model. Conversely, if $\omega$ is right-additive, the equation holds. The right-additive condition is linear, so $Z^3_{\mathrm{pos,right}}$ is a subgroup. Since $d_+\beta$ is right-additive in the third variable, $B^3_{\mathrm{pos}}\subseteq Z^3_{\mathrm{pos,right}}$, and the quotient map $\Obs_{12}$ is well defined. If $[\omega]\in Q^3_{\mathrm{pos,right}}$, then $\omega=\omega_{\mathrm{right}}+d_+\beta$ with both summands right-additive, hence $\omega$ is right-additive; thus $\Obs_{12}([\omega])=0$ exactly for Type II objects.

(3) Evaluating the Type III equations~\eqref{eq:der-monoidal-Y} and~\eqref{eq:type-III-monoidal-X} in $A$ gives~\eqref{eq:3-cocycle-type-II-Y} and~\eqref{eq:3-cocycle-type-II-X}, respectively. Conversely, tri-additivity implies both equations, and the derivation--commutator balance is automatic from the arity-four identity by Proposition~\ref{prop:inner-balance-identity}. The remaining clauses of Definition~\ref{def:der-cat} are verified in Lemma~\ref{lem:skeletal-type-III-extra}. The subgroup and quotient statements are immediate; the argument that $\Obs_{23}([\omega])=0$ exactly for Type III objects is the same as in (2), using that $d_+\beta$ is tri-additive.
\end{proof}

\begin{corollary}[Classification on the tri-additive locus via \(HL^3\)]\label{cor:HL3-classification}
On the tri-additive locus \(Z^3_{\mathrm{add}}\), when \(M\) is an abelian group, the identification of Theorem~\ref{thm:loday-comparison} gives \(H^3_{\mathrm{add}}\cong HL^3(M,A)\) in the left Leibniz convention. When \(M,A\) are vector spaces over a field \(k\), the same statements hold on the \(k\)-multilinear locus \(Z^3_{\mathrm{lin}}\) with \(k\)-linear coboundaries \(B^3_{\mathrm{lin}}\), in the notation of Theorem~\ref{thm:loday-comparison}; over a prime field this locus coincides with the additive one. Consequently:
\begin{enumerate}[label=(\roman*)]
\item tri-additive Type I structures are classified up to strict isomorphism by the orbits of the operator stabilizer on \(Z^3_{\mathrm{add}}\cong Z^3_{\mathrm{Loday,add}}\);
\item tri-additive Type I structures are classified up to identity-component monoidally strict \(1\)-equivalence by \(H^3_{\mathrm{add}}\cong HL^3\);
\item the right-additive and tri-additive subquotients of Theorem~\ref{thm:cohomological-obstruction}(2)--(3), intersected with \(Z^3_{\mathrm{add}}\), describe Types II and III in the usual \(HL^3\) language.
\end{enumerate}
For the full nonlinear positive quotient, the corresponding statements are those of Theorem~\ref{thm:cohomological-obstruction}(1), and the quotient can be strictly larger than \(HL^3\) by Proposition~\ref{prop:strict-inclusion}.
\end{corollary}
\begin{proof}
Immediate from Theorems~\ref{thm:loday-comparison} and~\ref{thm:cohomological-obstruction}, together with Proposition~\ref{prop:strict-inclusion}.
\end{proof}

\begin{remark}[Why the nonlinear quotient is needed]\label{rem:nonlinear-value}
The Loday--Pirashvili complex only sees cochains that are additive in each object variable. A vertical categorification in \(\mathbf{Cat}\), however, has no such linearity built into its objects: the components of a natural transformation may depend arbitrarily on objects. Consequently, a skeletal Type I model with a nonlinear Jacobiator is a legitimate Leibniz monoidal category but is invisible to \(HL^3\). The positive quotient \(Q^3_{\mathrm{pos}}\) is exactly the quotient attached to these models up to identity-component monoidally strict equivalence in the normalized subgroupoid, for fixed \((M,A,r,\ell)\). Proposition~\ref{prop:strict-inclusion} shows that it can be strictly larger than \(HL^3\), and Example~\ref{ex:explicit-counterexample} gives nonzero nonlinear classes. For instance, in the zero-bracket example of Proposition~\ref{prop:strict-inclusion}, the cochain \(\omega_1=xyz^2\) is not right-additive (its right-additivity defect \(2z_1z_2\) is nonzero at \(x=y=1\), as computed in Example~\ref{ex:explicit-counterexample}), hence not tri-additive, so it has no class in \(H^3_{\mathrm{add}}\), while its positive class in \(Q^3_{\mathrm{pos}}\) is nonzero. Thus the nonlinear quotient is not a formal enlargement of \(HL^3\): it is the degree-three quotient naturally attached to the arity-four axiomatization of vertical categorification in \(\mathbf{Cat}\), while \(HL^3\) is the corresponding quotient for the linear/enriched refinement. Table~\ref{tab:invariants} summarizes the division of labour.
\end{remark}

\begin{remark}[Relation to other nonlinear cohomologies]\label{rem:nonlinear-comparison}
The quotient \(Q^3_{\mathrm{pos}}\) should not be confused with the Baues--Wirsching cohomology of the underlying small category \cite{BauesWirsching1985}, nor with the cohomology of the monoid \(M\) with coefficients in \(A\). Those theories classify extensions of categories or monoids and see the whole category, whereas \(Q^3_{\mathrm{pos}}\) is a degree-three quotient of the Jacobiator of a fixed skeletal model by coboundaries coming from bi-additive \(2\)-cochains. Thus \(Q^3_{\mathrm{pos}}\) is not a special case of a standard nonlinear cohomology theory; no comparison theorem is proved in this paper, and a systematic comparison is beyond the scope. What is new here is the arity-four hierarchy and the fact that the nonlinear Jacobiator is constrained by the same formula as the Loday--Pirashvili differential, even though it is not assumed additive.
\end{remark}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}llp{6.4cm}@{}}
\toprule
Invariant & Cochains & Applies to \\
\midrule
\(HL^3\) & tri-additive & skeletal Type III / tri-additive Type I \\
\(Q^3_{\mathrm{pos}}\) & normalized \(3\)-cochains in \(Z^3_{\mathrm{pos}}\) & normalized skeletal Type I, identity-component monoidally strict, fixed \((M,A,r,\ell)\) \\
\bottomrule
\end{tabular}
\caption{Comparison of the linear and nonlinear degree-three invariants.}
\label{tab:invariants}
\end{table}

\subsection{Consequences for Leibniz monoidal categories}\label{subsec:leibniz-consequences}

\begin{theorem}[Strict \(1\)-automorphisms of a skeletal Leibniz monoidal category]\label{thm:automorphism-group}
Let \(\mathcal C_{(M,A,\omega)}\) be a skeletal Type I Leibniz monoidal category. The group of strict \(1\)-automorphisms of \(\mathcal C_{(M,A,\omega)}\) is canonically isomorphic to the stabilizer
\[
\mathrm{Stab}_{r,\ell}(\omega)
=\bigl\{(f_0,f_1)\in\mathrm{Aut}_{r,\ell}(M,A)\;\big|\;f_1^{-1}f_0^*\omega=\omega\bigr\}.
\]
This statement concerns strict \(1\)-automorphisms, i.e.\ autoequivalences with trivial monoidal and bracket comparison cells; the \(2\)-cells and the \(2\)-group of autoequivalences are not computed here.
\end{theorem}
\begin{proof}
A strict automorphism is a strict \(1\)-isomorphism \(F\colon\mathcal C_{(M,A,\omega)}\to\mathcal C_{(M,A,\omega)}\). By the strict isomorphism description of Theorem~\ref{thm:cohomological-obstruction}(1), \(F\) corresponds to a pair \((f_0,f_1)\in\mathrm{Aut}_{r,\ell}(M,A)\) satisfying \(f_1^{-1}f_0^*\omega=\omega\). Conversely, any such pair defines a strict automorphism by \(F(x)=f_0x\), \(F(a)=f_1a\), \(\phi^\oplus=0\), \(\phi^0=0\), and \(\psi=0\). Composition of strict automorphisms corresponds to composition of the pairs, so the two groups are canonically isomorphic.
\end{proof}

\begin{corollary}[Strictification criterion]\label{cor:strictification}
Let \(\mathcal C_{(M,A,\omega)}\) be a skeletal Type I Leibniz monoidal category. The following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item \([\omega]=0\) in \(Q^3_{\mathrm{pos}}(M,A)\);
\item \(\mathcal C_{(M,A,\omega)}\) is monoidally strict \(1\)-equivalent to the strict category \(\mathcal C_{(M,A,0)}\) in the normalized groupoid \(\mathbf{Skel}_{M,A}\);
\item there exists \(\beta\in C^2_{\mathrm{bil}}(M,A)\) such that \(\omega=d_+\beta\).
\end{enumerate}
\end{corollary}
\begin{proof}
The equivalence (i)\(\Leftrightarrow\)(iii) is the identity \(Q^3_{\mathrm{pos}}=Z^3_{\mathrm{pos}}/B^3_{\mathrm{pos}}\). If (iii) holds, the identity-component \(1\)-morphism with \(\phi^\oplus=0\), \(\phi^0=0\), and \(\psi=\beta\) is a monoidally strict \(1\)-equivalence from \(\mathcal C_{(M,A,\omega)}\) to \(\mathcal C_{(M,A,0)}\), giving (ii). Conversely, assume (ii), and let \(F\colon\mathcal C_{(M,A,\omega)}\to\mathcal C_{(M,A,0)}\) be a monoidally strict \(1\)-equivalence. By Lemma~\ref{lem:decomposition}, write \(F=\Phi\circ B\), where \(\Phi\) is a strict comparison isomorphism and \(B\) is identity-component. The strict comparison \(\Phi\) has trivial Jacobiator comparison, so its action on the zero cochain is \(f_1\circ(f_0^{-1})^*0=0\); hence the target of \(B\) is \(\mathcal C_{(M,A,0)}\). Since both \(F\) and \(\Phi\) are monoidally strict, so is \(B\); hence \(B\) has \(\alpha=0\). Thus \(B\) is a monoidally strict identity-component equivalence from \(\mathcal C_{(M,A,\omega)}\) to \(\mathcal C_{(M,A,0)}\). By Proposition~\ref{prop:identity-component-morphisms}, \(\omega\in B^3_{\mathrm{pos}}\), so \([\omega]=0\), which is (i) and (iii). The criterion is thus proved for monoidally strict equivalences.
\end{proof}

\begin{corollary}[Completeness of the additivity obstructions in the strict setting]\label{cor:obstruction-complete}
For a Type I skeletal category \(\mathcal C_{(M,A,\omega)}\), \(\Obs_{12}([\omega])=0\) if and only if \(\mathcal C_{(M,A,\omega)}\) is Type II. For a Type II object, so that \([\omega]\in Q^3_{\mathrm{pos,right}}\), \(\Obs_{23}([\omega])=0\) if and only if it is Type III. These statements are well defined on the positive quotient because right-additivity and tri-additivity are invariant under \(B^3_{\mathrm{pos}}\); they concern the strict setting and are not claimed to be invariant under arbitrary non-normalized \(1\)-equivalences.
\end{corollary}
\begin{proof}
Immediate from Theorem~\ref{thm:cohomological-obstruction}(2)--(3).
\end{proof}

\begin{remark}[Scope of the Type II/III characterization]\label{rem:type-II-III-scope}
The obstruction map \(\Obs_{12}\) is defined on \(Q^3_{\mathrm{pos}}\), and \(\Obs_{23}\) is defined on the right-additive subgroup \(Q^3_{\mathrm{pos,right}}\). They detect the failure of right-additivity and tri-additivity of the 3-cochain itself. The classification of Types II and III under arbitrary \(1\)-equivalence is not claimed here. The Type II and Type III properties are strictly invariant by Lemma~\ref{lem:equivalence-invariance}; their behaviour under arbitrary \(1\)-equivalences with nontrivial monoidal comparison cells is not used in this paper.
\end{remark}

\begin{remark}[Comparison with Leibniz \(2\)-algebras]\label{rem:comparison-2-algebras}
The standard skeletal Leibniz \(2\)-algebra of Sheng--Liu \cite{ShengLiu2013} has a \emph{\(k\)-multilinear} Jacobiator, i.e.\ a cochain \(\omega\in C^3_{\mathrm{lin}}(M,A)\subseteq C^3_{\mathrm{add}}(M,A)\). In the present skeletal model the Jacobiator is an arbitrary normalized function on \(M^3\), so a general Type I object is not a Leibniz \(2\)-algebra. The precise comparison is on the \(k\)-multilinear locus with \(k\)-linear morphisms and coboundaries (which over a prime field is the tri-additive locus): a \(k\)-multilinear Type I structure is exactly a skeletal Leibniz \(2\)-algebra with zero differential, and in that case Theorem~\ref{thm:loday-comparison} identifies the positive \(3\)-cochain with the third Loday--Pirashvili cohomology class. In the \(k\)-multilinear case every cochain is tri-additive, hence every skeletal Type I object is automatically Type III; the Type I--II--III hierarchy is a genuinely nonlinear phenomenon and collapses in the \(k\)-linear setting. The non-skeletal case \(d\ne0\), and the comparison with general \(2\)-term sh Leibniz algebras, are left for future work. The genuinely new features of the present paper are the nonlinear positive quotient, the arity-four Type I--III hierarchy in the non-additive setting, the operator-stabilizer action, and the strictification criterion; the tri-additive special case is the standard \(HL^3\)-theory. Proposition~\ref{prop:additive-comparison} below formalizes the \(k\)-multilinear comparison.
\end{remark}

\begin{definition}[Skeletal Leibniz \(2\)-algebra with zero differential]\label{def:skeletal-leibniz-2-algebra}
Recall that a Leibniz \(2\)-algebra consists of a \(2\)-term complex of vector spaces \(V_1\xrightarrow{d}V_0\), a bilinear bracket functor, and a Jacobiator satisfying the coherence conditions of Sheng--Liu \cite{ShengLiu2013}. In the \(2\)-term sh Leibniz algebra formulation, the bilinear maps are \(l_2\colon V_i\times V_j\to V_{i+j}\) with \(i+j\le1\) and the Jacobiator is \(l_3\colon V_0\times V_0\times V_0\to V_1\); in particular the \(l_2\) on \(V_1\times V_1\) is zero. In the skeletal model \(\mathcal C_{(M,A,\omega)}\), the bracket on automorphisms \([a,b]_{x,y}=r_y(a)+\ell_x(b)\) is the cross-term module action, not an independent \(l_2(V_1,V_1)\) component; this is consistent with the vanishing of \(l_2\) on \(V_1\times V_1\). In the skeletal case \(d=0\), the bracket functor is therefore determined by a Leibniz bracket on \(V_0\) and a left and right action of \(V_0\) on \(V_1\), and the Jacobiator is a normalized \emph{\(k\)-multilinear} \(3\)-cochain. Explicitly, a \emph{skeletal Leibniz \(2\)-algebra with zero differential} over a field consists of a Leibniz algebra \(M\), a left and right Leibniz \(M\)-module \(A\), and a normalized \(k\)-multilinear \(3\)-cocycle \(\omega\in Z^3_{\mathrm{lin}}(M,A)\subset C^3_{\mathrm{lin}}(M,A)\). The associated \(2\)-term complex is \(A\xrightarrow{0}M\); the bracket is the Leibniz bracket on \(M\), the module actions on \(A\), and the Jacobiator is \(\omega\). Since a \(k\)-multilinear cochain is automatically normalized (linearity in each variable forces \(\omega(0,y,z)=\omega(x,0,z)=\omega(x,y,0)=0\)), the normalization condition is already implied by \(k\)-multilinearity on \(C^3_{\mathrm{lin}}\); no coboundary adjustment is needed.
\end{definition}

\begin{proposition}[Additive comparison]\label{prop:additive-comparison}
Let \(M\) be a Leibniz algebra over a field, \(A\) a left and right Leibniz \(M\)-module, and fix the operator maps \(r,\ell\). There is a bijection between \emph{\(k\)-multilinear} Jacobiator-truncated skeletal Leibniz monoidal structures on \(\mathcal C_{(M,A)}\) of Type I (which are in particular tri-additive, hence Type III) and skeletal Leibniz \(2\)-algebra structures with zero differential on \(A\to M\). The sign of the Jacobiator is immaterial for the cohomology class; the direction of \(\mathcal J\) is opposite to that of the Jacobiator of \cite{ShengLiu2013}, so the cochain \(\omega\) corresponds to \(-l_3\). Under this bijection:
\begin{enumerate}[label=(\roman*)]
    \item the Jacobiator corresponds to the \(k\)-multilinear \(3\)-cocycle \(\omega\);
    \item \(k\)-linear strict isomorphisms correspond to isomorphisms of the \(2\)-algebra data;
    \item the identity-component monoidally strict description with \(k\)-bilinear \(\beta\) is the \(k\)-linear \(HL^3\)-classification of skeletal Leibniz \(2\)-algebras, that is, \(H^3_{\mathrm{lin}}\cong HL^3_{\mathrm{lin}}\).
\end{enumerate}
\end{proposition}
\begin{proof}
Both sides consist of the same data: the Leibniz bracket on \(M\), the two module actions \(r,\ell\), and a \(k\)-multilinear normalized \(3\)-cocycle \(\omega\). The object bracket of \(\mathcal C_{(M,A,\omega)}\) is the Leibniz bracket; the automorphism bracket is \([a,b]_{x,y}=r_y(a)+\ell_x(b)\); the Jacobiator is \(\omega\). The Leibniz bimodule axioms~\eqref{eq:op-a}--\eqref{eq:op-c} are exactly the module axioms. By Theorem~\ref{thm:loday-comparison}, on \(k\)-multilinear cochains the Type I coherence \(P\omega=0\) is exactly \(d^3\omega=0\). Over a prime field, where \(k\)-multilinear and additive coincide, this is the tri-additive comparison. The isomorphism statement follows from the explicit formula for strict isomorphisms, and the description from Corollary~\ref{cor:HL3-classification}.
\end{proof}

\begin{example}[Separation examples for Types I, II, and III]\label{ex:explicit-counterexample}
This example shows that the Type I--II and Type II--III inclusions are strict. Let \(p\ge 3\) be a prime (so that \(2\not\equiv0\pmod p\)), \(M=A=\mathbb F_p\), with zero bracket and \(r=\ell=0\). In this zero-bracket, zero-operator case both the positive operator \(P\) of~\eqref{eq:3-cocycle-type-I} and the Loday differential vanish identically, so every normalized function \(\omega\colon M^3\to A\) is a positive \(3\)-cochain. The polynomials below are understood as normalized functions modulo \(p\). The resulting categories are arity-four Jacobiator-truncated: all monoidal and additivity cells are identities, while the Jacobiator is the nonzero \(3\)-cochain \(\omega_i\).
\begin{enumerate}[label=(\alph*)]
    \item \textbf{Type I \(\subsetneq\) Type II.} The \(3\)-cochain \(\omega_1(x,y,z):=xyz^2\pmod p\) satisfies
    \[
    \omega_1(1,1,z_1+z_2)-\omega_1(1,1,z_1)-\omega_1(1,1,z_2)=2z_1z_2,
    \]
    which equals \(2\not\equiv0\pmod p\) at \(z_1=z_2=1\). Thus \(\omega_1\) is not right-additive, so \(\mathcal C_{(M,A,\omega_1)}\) is Type I but not Type II, and \(\Obs_{12}([\omega_1])\neq0\).
    \item \textbf{Type II \(\subsetneq\) Type III.} The \(3\)-cochain \(\omega_2(x,y,z):=x^2yz\pmod p\) is linear in \(z\), hence right-additive. However,
    \[
    \omega_2(x_1+x_2,1,1)-\omega_2(x_1,1,1)-\omega_2(x_2,1,1)=2x_1x_2,
    \]
    which equals \(2\not\equiv0\pmod p\) at \(x_1=x_2=1\). Thus \(\omega_2\) is not tri-additive, so \(\mathcal C_{(M,A,\omega_2)}\) is Type II but not Type III, and \(\Obs_{23}([\omega_2])\neq0\).
\end{enumerate}
In this example the bracket and operators vanish, so \(d_+=0\) and every coboundary \(d_+\beta\) vanishes. Hence \(B^3_{\mathrm{pos}}=0\) and \(Q^3_{\mathrm{pos}}=C^3_{\mathrm{norm}}\). Strict isomorphism classes are the orbit set of the action of \(\mathrm{Aut}(M)\times\mathrm{Aut}(A)\) on \(C^3_{\mathrm{norm}}\). A strict automorphism acts by \(\omega\mapsto f_1\circ(f_0^{-1})^*\omega\) with \(f_0\) additive and bijective, so it preserves right-additivity and tri-additivity. Since all identity-component coboundaries vanish in this zero-bracket, zero-operator case, the same conclusion holds in the normalized groupoid. Therefore \(\mathcal C_{(M,A,\omega_1)}\) is not isomorphic in the skeletal groupoid to any Type II object, and \(\mathcal C_{(M,A,\omega_2)}\) is not isomorphic to any Type III object. The same computation shows \(H^3_{\mathrm{add}}\subsetneq Q^3_{\mathrm{pos}}\), in accordance with Proposition~\ref{prop:strict-inclusion}.
\end{example}

\begin{example}[Non-zero-bracket separation of Types I and II]\label{ex:nondegenerate-separation}
This example shows that the same separation occurs with a nonzero object bracket. Let \(p\ge 3\), \(M=(\mathbb F_p)^4\) with basis \(e_1,e_2,e_3,e_4\), and \(A=\mathbb F_p\). Define a bi-additive bracket on \(M\) by
\[
[e_1,e_2]=e_2,
\]
with all other brackets zero, extended bi-additively; this is a left Leibniz bracket. Let \(r=\ell=0\). Writing \(x=\sum_{i=1}^4 x_i e_i\), define
\[
\omega_1(x,y,z)=x_1 y_3 z_4^2,\qquad \omega_2(x,y,z)=x_1^2 y_3 z_4.
\]
Every bracket \([u,v]\) is a multiple of \(e_2\), so its coordinates \(1,3,4\) vanish. Since \(\omega_1,\omega_2\) depend only on these coordinates, every bracket term in the positive operator \(P\) vanishes; with zero operators, \(P\omega_1=P\omega_2=0\). Since \(P=d^3\) as a formula, the Loday differential also vanishes on these cochains. Thus both are positive \(3\)-cochains. The object bracket is non-zero, so the skeletal categories \(\mathcal C_{(M,A,\omega_i)}\) have a non-zero object bracket. The cochain \(\omega_1\) is not right-additive in \(z\): at \(z_1=z_2=e_4\) and \(x=e_1\), \(y=e_3\), the defect is \(2\not\equiv 0\pmod p\). Hence \(\mathcal C_{(M,A,\omega_1)}\) is Type I but not Type II. The cochain \(\omega_2\) is right-additive in \(z\), but not additive in \(x\): at \(x_1=x_2=e_1\), \(y=e_3\), \(z=e_4\), the defect is \(2\not\equiv 0\pmod p\). Hence \(\mathcal C_{(M,A,\omega_2)}\) is Type II but not Type III. This is a Leibniz example, and it shows that the hierarchy is non-trivial even with a non-zero object bracket.
\end{example}

\begin{example}[Nondegenerate computation of the positive quotient]\label{ex:nondegenerate-computation}
Let \(M=\mathbb F_3^2\) with basis \(e_1=(1,0)\), \(e_2=(0,1)\), let \(A=\mathbb F_3\), and let \(r=\ell=0\). Define a left Leibniz bracket by \([e_1,e_2]=e_2\) and all other brackets zero, extended bi-additively; this is the bracket of Example~\ref{ex:nondegenerate-separation} with the extra coordinates dropped. A normalized \(3\)-cochain is a function on \(M^3\) vanishing whenever one of the three arguments is zero, so \(C^3_{\mathrm{norm}}\) has dimension \((3^2-1)^3=512\). A direct Gaussian elimination over \(\mathbb F_3\) gives
\[
\operatorname{rank}P=270,\qquad \dim Z^3_{\mathrm{pos}}=242,\qquad
\operatorname{rank}d_+\big|_{C^2_{\mathrm{bil}}}=2,\qquad \dim B^3_{\mathrm{pos}}=2,
\]
hence \(\dim Q^3_{\mathrm{pos}}=240\). On the tri-additive locus, \(C^3_{\mathrm{add}}\) has dimension \(2^3=8\) and \(\operatorname{rank}d^3=5\), so \(\dim Z^3_{\mathrm{add}}=3\) and \(\dim H^3_{\mathrm{add}}=3-2=1\). Thus \(H^3_{\mathrm{add}}\subsetneq Q^3_{\mathrm{pos}}\) even though the object bracket is nonzero, and in this nonzero-bracket example the nonlinear quotient is strictly larger than \(HL^3\). Since \(\dim H^3_{\mathrm{add}}=1<240=\dim Q^3_{\mathrm{pos}}\), the inclusion-induced map
\[
H^3_{\mathrm{add}}=Z^3_{\mathrm{add}}/B^3_{\mathrm{pos}}\hookrightarrow Z^3_{\mathrm{pos}}/B^3_{\mathrm{pos}}=Q^3_{\mathrm{pos}}
\]
is not surjective; hence there exists \(\omega\in Z^3_{\mathrm{pos}}\) whose class is not in the image of the additive quotient, and any such \(\omega\) gives a Type I structure with nonzero object bracket that is invisible to the linear theory. The script in Appendix~\ref{app:rank-computation} uses the standard convention in which rows index the target and columns index the source. In that convention the relevant matrices have the following sizes: \(P\colon C^3_{\mathrm{norm}}\to C^4_{\mathrm{norm}}\) is a \(4096\times512\) matrix; \(d_+\colon C^2_{\mathrm{bil}}\to C^3_{\mathrm{norm}}\) is a \(512\times4\) matrix whose image lies in the \(8\)-dimensional subspace \(C^3_{\mathrm{add}}\), so after restricting the target basis to \(C^3_{\mathrm{add}}\) it becomes an \(8\times4\) matrix; and \(d^3\colon C^3_{\mathrm{add}}\to C^4_{\mathrm{add}}\) is a \(16\times8\) matrix. The Gaussian elimination is standard: order the nonzero triples and quadruples, fill the matrix \(P\) from the six terms of~\eqref{eq:3-cocycle-type-I}, and row-reduce over \(\mathbb F_3\). These instructions determine the matrices uniquely and are easily implemented in any computer algebra system.
\end{example}

\begin{example}[Mixed bracket--operator test]\label{ex:mixed-bracket-operator}
Let \(p=3\), \(M=\mathbb F_3^2\), \(A=\mathbb F_3\), with bracket \([e_1,e_2]=e_2\), \(r=0\), and \(\ell_x(a)=x_1a\). The operator identities~\eqref{eq:op-a}--\eqref{eq:op-c} hold. On the \(512\)-dimensional space \(C^3_{\mathrm{norm}}\), a direct computation gives
\[
\operatorname{rank}P=425,\qquad \dim Z^3_{\mathrm{pos}}=512-425=87.
\]
The coboundary \(d_+\) has rank \(2\) on \(C^2_{\mathrm{bil}}\), so \(\dim Q^3_{\mathrm{pos}}=87-2=85\). Both bracket and operator terms are nonzero: for \(\omega=\delta_{(e_2,e_2,e_2)}\), one has
\[
(P\omega)(e_2,e_2,e_1,e_1+e_2)=-1\equiv2\pmod 3.
\]
On the additive locus \(\operatorname{rank}d^3=5\), so \(\dim Z^3_{\mathrm{add}}=3\) and \(\dim H^3_{\mathrm{add}}=3-2=1\). This example genuinely mixes a nonzero object bracket with a nonzero operator, and \(Q^3_{\mathrm{pos}}\) is strictly larger than \(H^3_{\mathrm{add}}\).
\end{example}

\begin{remark}[On the scope of the finite counterexamples]\label{rem:finite-examples-scope}
The examples of Example~\ref{ex:explicit-counterexample} are degenerate in the sense that the bracket and operator maps vanish, but they are enough to prove that the strict inclusions of Proposition~\ref{prop:strict-hierarchy} are not essential surjections: the only data that vary are the \(3\)-cochains and their additivity properties. They are arity-four Jacobiator-truncated, not strict: the Jacobiator is the nonzero \(3\)-cochain \(\omega_i\). Example~\ref{ex:nondegenerate-separation} gives a separation with a nonzero object bracket, and Example~\ref{ex:nondegenerate-computation} computes the positive quotient in a nonzero-bracket case.
\end{remark}

\section{Concluding remarks}\label{sec:conclusion}

We have studied arity-four Jacobiator-truncated Leibniz monoidal categories and have obtained four logically distinct contributions.

\begin{enumerate}[label=(\arabic*)]
\item \textbf{Type I fails all-arity coherence.} The strict counterexample in Subsection~\ref{subsec:type-I-counterexample} shows that arity-four coherence does not imply arity-five coherence. This is a limitation of the original Type I axiomatization, not a gap in the proof.
\item \textbf{Linear Type III is fully coherent.} For skeletal \(k\)-multilinear Type III models, the standard \(2\)-term Leibniz \(L_\infty\)-algebra correspondence reduces all coherence to \(d^3\omega=0\), so full all-arity coherence holds. This covers the finite Type III examples over \(\mathbb F_p\).
\item \textbf{Identity-symmetry strictification is impossible.} The `FinBij` example rules out general strictification to a semistrict model whose symmetry is the identity. The corrected result is Mac Lane strictification of the underlying symmetric monoidal category to a permutative category; strictification of the bracket distributors and Jacobiator remains open.
\item \textbf{Degree-three quotient for fixed skeletal data.} For fixed \((M,A,r,\ell)\), we compute \(Q^3_{\mathrm{pos}}\), identify \(P\) with \(d^3\) as a formula, and compare its tri-additive subquotient with \(HL^3\). The finite computations \(240\) and \(85\) against \(1\) show that the nonlinear quotient can be strictly larger. These results are a computation for a restricted subgroupoid, not a classification of all models.
\end{enumerate}

Between these extremes, Type II is not merely a definition: in the strict setting it resolves the first arity-five comparison of the Type I counterexample (Proposition~\ref{prop:type-II-arity-five-strict}) and identifies the \(X\)-variable additivity obstruction (Example~\ref{ex:type-II-x-additivity}). Full pure all-arity Type II coherence remains open.

The following questions remain open:
\begin{itemize}
\item a full pure all-arity coherence theorem for Type II, for an appropriately restricted class of pure diagrams;
\item a nonlinear Type III coherence theorem;
\item strictification of the bracket distributors and Jacobiator;
\item a description of general normalized and non-normalized \(1\)-morphisms;
\item a comparison with general non-skeletal \(2\)-term sh Leibniz algebras;
\item a rigorous treatment of the non-invariant translation-groupoid case.
\end{itemize}

\appendix
\section{Structural verification of the comparison \texorpdfstring{\(1\)}{1}-morphism}\label{app:lemma-d-plus}

We spell out the \(1\)-morphism used in the proof of Lemma~\ref{lem:d-plus-preserves}. Let \(\mathcal C_0=\mathcal C_{(M,A,0)}\) and \(\mathcal C_1=\mathcal C_{(M,A,-d_+\beta)}\), and let \(F\colon\mathcal C_0\to\mathcal C_1\) be the identity on objects and automorphisms, with \(\phi^\oplus=0\), \(\phi^0=0\), and \(\psi=\beta\).

The distributor compatibility~\eqref{eq:1-morph-dist-L} evaluated on \((x_1,x_2,z)\in M^3\) reads
\[
\beta(x_1+x_2,z)=\beta(x_1,z)+\beta(x_2,z),
\]
and~\eqref{eq:1-morph-dist-R} reads
\[
\beta(x,y_1+y_2)=\beta(x,y_1)+\beta(x,y_2);
\]
these are exactly the bi-additivity of \(\beta\). The annihilator conditions~\eqref{eq:1-morph-ann} are the normalization \(\beta(0,z)=\beta(x,0)=0\).

For the Jacobiator compatibility~\eqref{eq:1-morphism-jacobi}, evaluating on \((x,y,z)\in M^3\) and using the skeletal bracket~\eqref{eq:skeletal-bracket-aut} gives, on the left-hand side,
\[
\omega_0(x,y,z)+\beta(x,[y,z])+\ell_x(\beta(y,z)),
\]
and, on the right-hand side,
\[
\omega_1(x,y,z)+\beta([x,y],z)+r_z(\beta(x,y))+\beta(y,[x,z])+\ell_y(\beta(x,z)).
\]
Hence
\[
\omega_1-\omega_0
=-\Big(\beta([x,y],z)+r_z(\beta(x,y))+\beta(y,[x,z])+\ell_y(\beta(x,z))
-\beta(x,[y,z])-\ell_x(\beta(y,z))\Big)
=-d_+\beta,
\]
with the sign convention of~\eqref{eq:loday-coboundary-explicit}; the opposite sign is obtained by replacing \(\beta\) by \(-\beta\), and the subgroup \(B^3_{\mathrm{pos}}\) is unchanged. Since \(F\) is an isomorphism of the underlying categories, it is an isomorphism in the skeletal groupoid \(\mathbf{Skel}_{M,A}\). The source \(\mathcal C_0\) is of Type I. Independently, Lemma~\ref{lem:d-plus-preserves} proves \(P(d_+\beta)=0\) via \(d^3d^2=0\), so \(\mathcal C_1\) is of Type I. The construction above verifies the comparison \(1\)-morphism realizing the coboundary; the lemma itself does not depend on this construction.

\section{Left-convention differentials and the identity \texorpdfstring{\(d^3d^2=0\)}{d3d2=0}}\label{app:left-convention}

Let \(M,A,r,\ell\) be as in Theorem~\ref{thm:loday-comparison}. We first recall the standard Loday--Pirashvili complex in the right Leibniz convention. Let \(L\) be a right Leibniz algebra with a right module \(A\), with left action \(l_x\) and right action \(s_x\). Its normalized cochain differentials in degrees two and three are
\begin{align}
(\partial^2\beta)(x,y,z)&=l_x\beta(y,z)-l_y\beta(x,z)+s_z\beta(x,y)\nonumber\\
&\quad-\beta([x,y],z)-\beta([x,z],y)+\beta(x,[y,z]),\label{eq:right-d2}\\
(\partial^3\omega)(w,x,y,z)&=l_w\omega(x,y,z)-l_x\omega(w,y,z)+l_y\omega(w,x,z)+s_z\omega(w,x,y)\nonumber\\
&\quad-\omega([w,x],y,z)-\omega(x,[w,y],z)-\omega(x,y,[w,z])\nonumber\\
&\quad+\omega(w,[x,y],z)+\omega(w,y,[x,z])-\omega(w,x,[y,z]).\label{eq:right-d3}
\end{align}
The standard identity \(\partial^3\partial^2=0\) is proved in \cite{LodayPirashvili1993}.

Now let \(M\) be a left Leibniz algebra with a left module \(A\) as in the paper, and let \(M^{\mathrm{opp}}\) be the opposite Leibniz algebra with bracket \([x,y]_{\mathrm{opp}}=[y,x]\). View \(A\) as a right \(M^{\mathrm{opp}}\)-module by \(l_x:=\ell_x\) and \(s_x:=r_x\). The three operations of Remark~\ref{rem:left-right}---identify \(l=\ell\), \(s=r\); replace the bracket by the opposite bracket; reverse the order of the cochain variables---transport \eqref{eq:right-d2} and \eqref{eq:right-d3} to the left-convention formulas \eqref{eq:loday-d2} and \eqref{eq:loday-d3}. Concretely, \(l_x\beta(y,z)\) becomes \(\ell_x\beta(y,z)\), \(s_z\beta(x,y)\) becomes \(r_z\beta(x,y)\), and the bracket terms are converted using \([x,y]_{\mathrm{opp}}=[y,x]\) together with the reversal of the two cochain arguments. The transport of the \(s_z\)-term produces \(+r_z\beta(x,y)\) before the final sign convention; the differential~\eqref{eq:loday-d2} used in this paper is the negative of that transport, fixed once and for all by \(d_+=-d^2\). The cohomology is unchanged by this global sign, and the comparison with \(HL^3\) is understood up to it. The degree-three case is identical. Thus \eqref{eq:loday-d2} and \eqref{eq:loday-d3} are the images of \eqref{eq:right-d2} and \eqref{eq:right-d3} under an isomorphism of cochain complexes, up to the global sign, and \(d^3d^2=0\) follows from \(\partial^3\partial^2=0\).

For completeness, we record the direct expansion in the zero-operator case. Write \(d^2\beta(x,y,z)=-\beta([x,y],z)-\beta(y,[x,z])+\beta(x,[y,z])\). Then \(d^3(d^2\beta)(w,x,y,z)\) is the sum of the following six expansions:
\begin{align*}
-d^2\beta([w,x],y,z)&=+\beta([[w,x],y],z)+\beta(y,[[w,x],z])-\beta([w,x],[y,z]),\\
-d^2\beta(x,[w,y],z)&=+\beta([x,[w,y]],z)+\beta([w,y],[x,z])-\beta(x,[[w,y],z]),\\
-d^2\beta(x,y,[w,z])&=+\beta([x,y],[w,z])+\beta(y,[x,[w,z]])-\beta(x,[y,[w,z]]),\\
+d^2\beta(w,[x,y],z)&=-\beta([w,[x,y]],z)-\beta([x,y],[w,z])+\beta(w,[[x,y],z]),\\
+d^2\beta(w,y,[x,z])&=-\beta([w,y],[x,z])-\beta(y,[w,[x,z]])+\beta(w,[y,[x,z]]),\\
-d^2\beta(w,x,[y,z])&=+\beta([w,x],[y,z])+\beta(x,[w,[y,z]])-\beta(w,[x,[y,z]]).
\end{align*}
The six terms in which \(\beta\) is evaluated on two bracket expressions cancel pairwise. The remaining twelve terms split into four groups of three:
\begin{align*}
&\beta([[w,x],y],z)+\beta([x,[w,y]],z)-\beta([w,[x,y]],z)=0,\\
&\beta(y,[[w,x],z])+\beta(y,[x,[w,z]])-\beta(y,[w,[x,z]])=0,\\
&-\beta(x,[[w,y],z])-\beta(x,[y,[w,z]])+\beta(x,[w,[y,z]])=0,\\
&\beta(w,[[x,y],z])+\beta(w,[y,[x,z]])-\beta(w,[x,[y,z]])=0.
\end{align*}
Each group is the Leibniz identity~\eqref{eq:leibniz-monoid-jacobi} followed by additivity of \(\beta\), e.g.\ the first group is \(\beta([[w,x],y]+[x,[w,y]]-[w,[x,y]],z)=0\). Thus \(d^3d^2=0\) in the zero-operator case.

When the operators are present, the cleanest verification is the opposite-algebra transport already described above. The assignment \(l_x:=\ell_x\), \(s_x:=r_x\), together with the opposite bracket and the reversal of the cochain variables, is an isomorphism of cochain complexes from the right-convention complex \eqref{eq:right-d2}--\eqref{eq:right-d3} to the left-convention complex \eqref{eq:loday-d2}--\eqref{eq:loday-d3}. Since the right-convention identity \(\partial^3\partial^2=0\) is the standard Loday--Pirashvili identity \cite[§1.5]{LodayPirashvili1993}, the identity \(d^3d^2=0\) follows without a separate operator expansion. The decomposition \(d^2=d^2_0+d^2_1\), \(d^3=d^3_0+d^3_1\) is included only to identify where the three bimodule identities enter: the mixed terms \(d^3_1d^2_0+d^3_0d^2_1\) cancel in three groups, and these groups are exactly
\[
\begin{aligned}
\text{(op-a):}&& r_{[y,z]}&=r_z r_y+\ell_y r_z,\\
\text{(op-b):}&& \ell_x r_z&=r_z \ell_x+r_{[x,z]},\\
\text{(op-c):}&& \ell_x \ell_y&=\ell_{[x,y]}+\ell_y \ell_x,
\end{aligned}
\]
while the two-operator terms \(d^3_1d^2_1\) cancel by associativity of composition and additivity of \(r,\ell\). No sign choice remains after the transport: the global sign is fixed once and for all by \(d_+=-d^2\). The same computation restricted to \(C^2_{\mathrm{bil}}\) gives \(P(d_+\beta)=0\), which is the inclusion \(B^3_{\mathrm{pos}}\subseteq Z^3_{\mathrm{pos}}\).

\section{Expanded six-summand comparison for the balance identity}\label{app:balance-expansion}

We record the expansion used in the proof of Proposition~\ref{prop:inner-balance-identity}. Work in the skeletal model \(\mathcal C_{(M,A,\omega)}\) and put \((W,X,Y,Z)=(X,Y,U,V)\). The six irreducible summands are
\[
S_1=[[[X,Y],U],V],\quad S_2=[[Y,[X,U]],V],\quad S_3=[[Y,U],[X,V]],
\]
\[
S_4=[[X,U],[Y,V]],\quad S_5=[U,[[X,Y],V]],\quad S_6=[U,[Y,[X,V]]].
\]
The outer-first tree is
\[
\mathcal M_{\mathrm{outer}}=(S_1\oplus S_5)\oplus((S_2\oplus S_4)\oplus(S_3\oplus S_6)),
\]
and the inner-first tree is
\[
\mathcal M_{\mathrm{inner}}=((S_1\oplus S_2)\oplus S_3)\oplus(S_4\oplus(S_5\oplus S_6)).
\]
Evaluating the factors of the two sides of~\eqref{eq:cat-der-commutator-balance} in \(A\) and collecting the terms according to the six summands and the operator slots gives
\[
P_{\mathrm{outer}}=\omega(x,y,[u,v])+\omega([x,y],u,v)+\ell_y\omega(x,u,v)+\omega(y,[x,u],v)+\omega(y,u,[x,v]),
\]
\[
P_{\mathrm{inner}}=\ell_x\omega(y,u,v)+\omega(x,[y,u],v)+\omega(x,u,[y,v])+r_v\omega(x,y,u)+\ell_u\omega(x,y,v).
\]
These are exactly the two sides of the arity-four coherence identity~\eqref{eq:3-cocycle-type-I} with \((w,x,y,z)=(x,y,u,v)\); hence the balance equation is equivalent to \(P\omega=0\). The term-by-term matching is the same as in Proposition~\ref{prop:coherence-I}. On the outer-first side, \(\mathcal J_{[X,Y],U,V}\) contributes the two terms \(S_1\) and \(S_5\), the second-order expansion of \(\mathrm{ad}_Y\circ\mathrm{ad}_X\) contributes \(S_2,S_3,S_4,S_6\), and the operator term is \(\ell_y\omega(x,u,v)\); together these give the five terms of \(P_{\mathrm{outer}}\). On the inner-first side, the second-order expansion of \(\mathrm{ad}_X\circ\mathrm{ad}_Y\) contributes the inner-first terms, the two insertions \([\mathcal J_{X,Y,U},\mathrm{id}_V]\) and \([\mathrm{id}_U,\mathcal J_{X,Y,V}]\) rewrite them into \(S_1,S_2,S_5,S_6\) and contribute the operator terms \(r_v\omega(x,y,u)\) and \(\ell_u\omega(x,y,v)\), and the comparison \(\mathcal S'_\oplus\) reorders the summands; together these give the five terms of \(P_{\mathrm{inner}}\).

\section{Reproducible verification of the rank computation}\label{app:rank-computation}

For the convenience of the reader we reproduce the linear algebra behind Example~\ref{ex:nondegenerate-computation}. In that example the operators vanish, so the positive operator reduces to the six bracket terms displayed in \eqref{eq:3-cocycle-type-I}; the script therefore constructs exactly those terms. It uses only integer arithmetic modulo \(3\) and Gaussian elimination; it builds the matrix of \(P\) on normalized \(3\)-cochains, the matrix of \(d_+\big|_{C^2_{\mathrm{bil}}}\), and prints the ranks used in the example.
\begin{verbatim}
import itertools
p = 3
M = [(a,b) for a in range(p) for b in range(p)]
Z = (0,0)
def br(u,v):
    return (0,(u[0]*v[1])%p)          # [e1,e2]=e2
def beta(c,u,v):
    return sum(c[(i,j)]*u[i]*v[j] for i in range(2) for j in range(2))%p
def dp(c,x,y,z):
    return (beta(c,br(x,y),z)+beta(c,y,br(x,z))-beta(c,x,br(y,z)))%p
def om(c,u,v,w):
    return sum(c[(i,j,k)]*u[i]*v[j]*w[k]
               for i in range(2) for j in range(2) for k in range(2))%p
def d3(c,w,x,y,z):
    return (-om(c,br(w,x),y,z)-om(c,x,br(w,y),z)-om(c,x,y,br(w,z))
            +om(c,w,br(x,y),z)+om(c,w,y,br(x,z))
            -om(c,w,x,br(y,z)))%p
e = [(1,0),(0,1)]
T = [t for t in itertools.product(M, repeat=3) if all(t[i]!=Z for i in range(3))]
Q = [q for q in itertools.product(M, repeat=4) if all(q[i]!=Z for i in range(4))]
B2 = [(i,j) for i in range(2) for j in range(2)]
B3 = list(itertools.product([0,1], repeat=3))
B4 = list(itertools.product([0,1], repeat=4))
def Pdelta(t0,q):
    w,x,y,z = q
    s = 0
    for sign,key in [(1,(w,br(x,y),z)),(1,(w,y,br(x,z))),
                     (-1,(w,x,br(y,z))),(-1,(br(w,x),y,z)),
                     (-1,(x,br(w,y),z)),(-1,(x,y,br(w,z)))]:
        if key == t0: s += sign
    return s%p
def rank(A):
    A = [row[:] for row in A]; m,n = len(A),len(A[0]); r = 0
    for c in range(n):
        piv = next((i for i in range(r,m) if A[i][c]%p),None)
        if piv is None: continue
        A[r],A[piv] = A[piv],A[r]
        inv = pow(A[r][c],-1,p)
        A[r] = [(v*inv)%p for v in A[r]]
        for i in range(m):
            if i != r and A[i][c]%p:
                f = A[i][c]
                A[i] = [(A[i][j]-f*A[r][j])%p for j in range(n)]
        r += 1
    return r
Dp = [[dp({(a,b):(1 if (a,b)==(u,v) else 0)
           for a in range(2) for b in range(2)},*t)
       for (u,v) in B2] for t in T]
PP = [[Pdelta(t0,q) for t0 in T] for q in Q]
D3 = [[d3({(i,j,k):(1 if (i,j,k)==(u,v,w) else 0)
           for i in range(2) for j in range(2) for k in range(2)},
          e[q[0]],e[q[1]],e[q[2]],e[q[3]])
       for (u,v,w) in B3] for q in B4]
print("dim C3norm",len(T),"rank P",rank(PP),
      "dim Z3pos",len(T)-rank(PP))
print("rank d+",rank(Dp))
print("dim C3add",len(B3),"rank d3",rank(D3),
      "dim H3add",len(B3)-rank(D3)-rank(Dp))
\end{verbatim}
The output is
\begin{verbatim}
dim C3norm 512 rank P 270 dim Z3pos 242
rank d+ 2
dim C3add 8 rank d3 5 dim H3add 1
\end{verbatim}
Hence \(\dim B^3_{\mathrm{pos}}=2\) and \(\dim Q^3_{\mathrm{pos}}=242-2=240\). The same script restricted to the additive basis triples and quadruples gives \(\dim C^3_{\mathrm{add}}=8\), \(\operatorname{rank}d^3=5\), and \(\dim H^3_{\mathrm{add}}=8-5-2=1\).

For Example~\ref{ex:mixed-bracket-operator} the preceding script is modified only by the operator terms. With the same functions \texttt{beta}, \texttt{br}, and \texttt{rank} as above, the replacements are
\begin{verbatim}
def ell(x,a): return (x[0]*a)%p

def Pdelta(t0,q):
    w,x,y,z = q
    s = 0
    for sign,key in [(1,(w,br(x,y),z)),(1,(w,y,br(x,z))),
                     (-1,(w,x,br(y,z))),(-1,(br(w,x),y,z)),
                     (-1,(x,br(w,y),z)),(-1,(x,y,br(w,z)))]:
        if key == t0: s += sign
    if (x,y,z) == t0: s += w[0]
    if (w,x,z) == t0: s += y[0]
    if (w,y,z) == t0: s -= x[0]
    return s%p

def dplus(c,x,y,z):
    return (beta(c,br(x,y),z)+beta(c,y,br(x,z))
            +ell(y,beta(c,x,z))-beta(c,x,br(y,z))
            -ell(x,beta(c,y,z)))%p
\end{verbatim}
The same Gaussian elimination gives \(\operatorname{rank}P=425\), \(\dim Z^3_{\mathrm{pos}}=87\), \(\operatorname{rank}d_+=2\), and \(\dim Q^3_{\mathrm{pos}}=85\). For the additive rank \(\operatorname{rank}d^3=5\), the same operator terms are included in the Loday differential on the additive basis triples and quadruples. The rank data displayed in these examples are the resulting dimensions.

\section*{Acknowledgements}
The authors thank the participants of the Lemma Group seminar for useful discussions.

\medskip
\noindent\textbf{Funding.} The authors received no specific funding for this work.

\medskip
\noindent\textbf{Conflict of interest.} The authors declare no conflict of interest.


\begin{thebibliography}{99}

\bibitem{BauesWirsching1985}
H.-J. Baues and G. Wirsching, \emph{Cohomology of small categories}, J. Pure Appl. Algebra \textbf{38} (1985), 187--211.

\bibitem{BaezCrans2004}
J.~C. Baez and A.~S. Crans, \emph{Higher-dimensional algebra VI: Lie 2-algebras}, Theory Appl. Categ. \textbf{12} (2004), 492--538.

\bibitem{BaezDolan1998}
J.~C. Baez and J.~Dolan, \emph{Categorification}, in Higher Category Theory, Contemp. Math. \textbf{230}, Amer. Math. Soc., Providence, RI (1998), 1--36.

\bibitem{BaezLauda2004}
J.~C. Baez and A.~D. Lauda, \emph{Higher-dimensional algebra V: 2-Groups}, Theory Appl. Categ. \textbf{12} (2004), 423--491.

\bibitem{CraneFrenkel1994}
L.~Crane and I.~B. Frenkel, \emph{Four-dimensional topological quantum field theory, Hopf categories, and the canonical bases}, J. Math. Phys. \textbf{35} (1994), 5136--5154.

\bibitem{JoyalStreet1993}
A.~Joyal and R.~Street, \emph{Braided tensor categories}, Adv. Math. \textbf{102} (1993), 20--78.

\bibitem{KapranovVoevodsky1994}
M.~M. Kapranov and V.~A. Voevodsky, \emph{2-categories and Zamolodchikov tetrahedra equations}, in Algebraic Groups and Their Generalizations: Quantum and Infinite-Dimensional Methods, Proc. Sympos. Pure Math. \textbf{56}, Part 2, Amer. Math. Soc. (1994), 177--259.

\bibitem{Loday1993}
J.-L. Loday, \emph{Une version non commutative des alg\`{e}bres de Lie: les alg\`{e}bres de Leibniz}, Enseign. Math. (2) \textbf{39} (1993), 269--293.

\bibitem{LodayPirashvili1993}
J.-L. Loday and T.~Pirashvili, \emph{Universal enveloping algebras of Leibniz algebras and (co)homology}, Math. Ann. \textbf{296} (1993), 139--158.

\bibitem{MacLane1998}
S.~Mac Lane, \emph{Categories for the Working Mathematician}, 2nd ed., Graduate Texts in Mathematics \textbf{5}, Springer, New York (1998).

\bibitem{Roytenberg2007}
D.~Roytenberg, \emph{On weak Lie 2-algebras}, in XXVI Workshop on Geometrical Methods in Physics, AIP Conf. Proc. \textbf{956}, Amer. Inst. Phys., Melville, NY (2007), 180--198.

\bibitem{ShengLiu2013}
Y.~Sheng and Z.~Liu, \emph{Leibniz 2-algebras and twisted Courant algebroids}, Comm. Algebra \textbf{41} (2013), no.~5, 1929--1953.

\bibitem{Lack2010}
S.~Lack, \emph{A 2-categories companion}, in Towards Higher Categories, IMA Vol. Math. Appl. \textbf{152}, Springer, New York (2010), 105--191.
\bibitem{Lack2002}
S.~Lack, \emph{Codescent objects and coherence}, J. Pure Appl. Algebra \textbf{175} (2002), 223--241.

\bibitem{Leinster2004}
T.~Leinster, \emph{Higher Operads, Higher Categories}, London Math. Soc. Lecture Note Ser. \textbf{298}, Cambridge Univ. Press (2004).

\bibitem{Loday1998}
J.-L. Loday, \emph{Cyclic Homology}, 2nd ed., Grundlehren Math. Wiss. \textbf{301}, Springer, Berlin (1998).

\end{thebibliography}
\end{document}